\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{mathpazo.sty}{\usepackage{mathpazo}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,tabularx,array,microtype,needspace,multicol,longtable}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The complex Gaussian S-inequality and multiaffine Laplace transforms},pdfauthor={Eren Ercan}}
\graphicspath{{./}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\cx}{\preceq_{\mathrm{cx}}}
\title{The complex Gaussian $S$-inequality\\and multiaffine Laplace transforms}
\author{Eren Ercan\\\small\href{mailto:eren321@gmail.com}{eren321@gmail.com}}
\date{15 December 2026}

\begin{document}
\lefthyphenmin=2\relax
\righthyphenmin=3\relax
\maketitle
\begin{abstract}
Among closed convex sets in $\C^n$ invariant under a common phase and
of prescribed Gaussian measure, a complex cylinder has the smallest
Gaussian measure after every dilation by $t>1$. This resolves the
convex complex $S$-conjecture at every measure. Equality at one such
dilation characterizes cylinders at nontrivial measure. We prove a
more general statement for random vectors with reciprocal multiaffine
Laplace transforms. The negative logarithm of the tail of any positive
weighted maximum, divided by its argument, is nondecreasing. A positive
inverse for a differential operator gives a formula for the deficit.

Let $R$ be the norm of a continuous Banach-valued complex multilinear
map on $k$ independent centered proper complex Gaussian inputs,
nonzero on the product of their supports. For every
$p>-2$, $p\ne0$, the mean-normalized power $R^p$ is dominated in
convex order by the corresponding power of a product of $k$
independent Rayleigh variables. The centered logarithms satisfy the
same comparison. In particular, $\Var(\log R)\le k\pi^2/24$, with
equality precisely for a fixed vector times a product of linear
functionals on the Gaussian supports. The deficit bounds the squared
$L^2$ error in approximating $\log R$ by a sum of logarithms of
seminorms, with a constant independent of $k$ and the dimensions.

For Gaussian matrices we prove sharp noncentral Gamma comparisons
under a distributional Laplacian lower bound, including all weighted
nuclear seminorms. We determine the optimal inverse powers for matrix
superharmonicity of every right-invariant seminorm and the maximal
chi parameters for Gaussian nuclear norms.
\end{abstract}

\section*{The cylinder comparison}
Let $Z$ be standard complex Gaussian in $\C^n$, with density
$\pi^{-n}e^{-\|z\|_2^2}$. A set $K$ is circled if $e^{i\theta}K=K$ for
every real $\theta$. For every closed convex circled set,
\[
 \boxed{\quad \Prob(Z\notin tK)\le\Prob(Z\notin K)^{t^2}
                   \qquad(t\ge1).\quad}
\]
For $K=\{z:|z_1|\le a\}$, the left side equals $e^{-a^2t^2}$.
The reversed bound holds for $0<t\le1$. The real $S$-inequality of
Lata\l a and Oleszkiewicz \cite{LO99} gives the analogous extremal
property for real strips. Tkocz \cite[Theorem~1 and Corollary~1]{Tkocz11}
proved the complex comparison in a restricted range of measures.
Nayar and Tkocz \cite{NT13} proved it for complete Reinhardt sets,
which include the balls of unconditional complex norms.
Theorem~\ref{eighth:gd:full-complex-s} answers the question of
\cite{Tkocz11} for every closed convex circled set.

The central difficulty appears already for the intersection of
finitely many cylinders. Their defining linear forms can have
arbitrary correlations. For the vector $Y$ of those forms,
\[
 \E\exp\!\left(-\sum_i u_i|Y_i|^2\right)
 =\frac{1}{\det(I+\Sigma\diag u)},\qquad \Sigma=\E YY^*.
\]
The determinant is affine in each $u_i$. Replacing each $u_i$ by
differentiation in the corresponding squared threshold gives an
operator whose inverse is convolution with a probability law.
The same multiaffinity makes every higher chain-rule term in the
equation for the dilation deficit nonnegative
(Proposition~\ref{eighth:gd:positive-deficit}).

Consider independent centered proper complex Gaussian inputs in a
continuous complex multilinear map nonzero on their joint support. Write $L=\log\|T(Z_1,\ldots,Z_k)\|$. For independent standard
proper complex Gaussian scalars $G_j$, we prove
\[
 L-\E L\cx\sum_{j=1}^k(\log|G_j|-\E\log|G_j|).
\]
Here $U\cx V$ means $\E\phi(U)\le\E\phi(V)$ for every convex test
for which the expectations exist. The proof for powers writes a normalized conditional mean
as a probability mixture of normalized sections in the remaining
variables, which also works for inverse moments. Equality for a strictly convex test of finite reference
expectation forces the map to factor as a product of linear forms times a fixed vector, and the logarithmic variance deficit
controls the interaction terms in its orthogonal decomposition
(Theorems~\ref{ninth:gd:multilinear} and~\ref{gd:log-stability}).

\medskip
\begin{multicols}{2}
\small\setlength{\parskip}{1pt}
\tableofcontents
\end{multicols}
\clearpage
\section*{Table of results}
\addcontentsline{toc}{section}{Table of results}
\renewcommand{\arraystretch}{1.17}
\begingroup
\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.245\textwidth}>{\raggedright\arraybackslash}p{.49\textwidth}>{\raggedright\arraybackslash}p{.21\textwidth}@{}}
\toprule
Input or hypotheses & Conclusion & Statement and proof\\
\midrule
\endfirsthead
\toprule
Input or hypotheses & Conclusion & Statement and proof\\
\midrule
\endhead
Every closed convex circled set; every centered proper Gaussian covariance & Full complex $S$-inequality; at nontrivial measure, equality at a nontrivial dilation characterizes complex cylinders on Gaussian support & \hyperref[eighth:gd:full-complex-s]{Theorem~\ref*{eighth:gd:full-complex-s}}; \hyperref[eighth:gd:full-s-equality]{Proposition~\ref*{eighth:gd:full-s-equality}}\\
Every probability law with reciprocal multiaffine Laplace transform & Weighted-maximum IFRA; no density, smoothness or infinite-divisibility hypothesis & \hyperref[eighth:gd:reciprocal-law]{Theorem~\ref*{eighth:gd:reciprocal-law}}\\
Density smooth to finite faces with reciprocal multiaffine transform & Dilation deficit equals convolution of its density with an explicit nonnegative partition sum & \hyperref[eighth:gd:positive-deficit]{Proposition~\ref*{eighth:gd:positive-deficit}}\\
Centered proper Gaussian norm $R$ with $\Prob(R>0)>0$, including separable complex Banach norms & Rayleigh moment comparisons; normalized square below $\operatorname{Exp}(1)$ in convex order; powers and logarithms & \hyperref[eighth:gd:universal-norm-orders]{Corollary~\ref*{eighth:gd:universal-norm-orders}}\\
Quasiconvex functions with closed convex circled sublevels; arbitrary proper covariance & Sharp strong hypercontractivity at scale $\sqrt{p/q}$, with no smoothness assumption & \hyperref[ninth:gd:strong-hypercontractivity]{Theorem~\ref*{ninth:gd:strong-hypercontractivity}}\\
Independent Gaussian blocks; convex circled sections & Strong hypercontractivity and full $S$-comparison for possibly nonconvex sets & \hyperref[ninth:gd:separate-sections]{Theorem~\ref*{ninth:gd:separate-sections}}\\
Banach-valued complex multilinear map of $k$ independent Gaussian inputs & Sharp tail exponent $2/k$, moment ratios and convex order for all powers $p>-2$ and logarithms, with equality characterization & \hyperref[ninth:gd:multilinear]{Theorem~\ref*{ninth:gd:multilinear}}\\
Same map, $L=\log R$ with output norm $R$, $D=k\pi^2/24-\Var L$ & $D\ge0$. A sum of logarithms of frozen seminorms plus a constant approximates $L$ with squared $L^2$ error at most $3D$ & \hyperref[gd:log-stability]{Theorem~\ref*{gd:log-stability}}\\
Independent real and proper complex Gaussian inputs, $r$ real and $s$ complex & Power and logarithmic convex orders against the scalar product law, with sharp log variance $(3r+s)\pi^2/24$ & \hyperref[gd:mixed-blocks]{Corollary~\ref*{gd:mixed-blocks}}\\
Right-invariant seminorm; $\Delta N^2\ge2\delta kL^2$; arbitrary rows and deterministic mean & Sharp noncentral Gamma convex-order envelope and mean-matched Gamma$(\delta k/2)$ comparison & \hyperref[thirteenth:gd:heat-gradient-gamma]{Theorem~\ref*{thirteenth:gd:heat-gradient-gamma}}\\
Every weighted nuclear seminorm; equal-length orbital suprema; common Laplacian lower bounds & All-row comparison, positive quadratic-sum and supremum closure, with explicit trace and Ky Fan tests & \hyperref[thirteenth:gd:all-weighted-nuclear]{Corollaries~\ref*{thirteenth:gd:all-weighted-nuclear}, \ref*{thirteenth:gd:common-floor-suprema}}\\
Smooth convex right-invariant functions; any row dimension & Sharp control of Hessian norm by the radial curvature and the invariant supporting nuclear norm & \hyperref[thirteenth:gd:invariant-convex-hessian]{Lemma~\ref*{thirteenth:gd:invariant-convex-hessian}}\\
Two unequal row weights, already in the proved complex two-row star class & Universal pointwise heat-gradient extension fails; exact finite negative gap and asymptotic order-$k$ obstruction & \hyperref[thirteenth:gd:universal-heat-obstruction]{Proposition~\ref*{thirteenth:gd:universal-heat-obstruction}}\\

Every nonzero right-invariant seminorm; arbitrary row dimension, mean and common row covariance; $\delta k>2$ & Matrix superharmonicity of $N^{-p}$ for the sharp range $0<p\le\delta k-2$; complex $k\ge2$, real $k\ge3$ & \hyperref[tenth:gd:all-row-superharmonicity]{Theorem~\ref*{tenth:gd:all-row-superharmonicity}}\\
All seminorms in that class; continuous nonnegative radial profiles & Complete profile criterion; predictable Gaussian covariance and sharp eventual hitting probability & \hyperref[tenth:gd:superharmonic-profiles]{Theorem~\ref*{tenth:gd:superharmonic-profiles}}; \hyperref[tenth:gd:adaptive-superharmonicity]{Corollary~\ref*{tenth:gd:adaptive-superharmonicity}}\\
Centered Gaussian input; right-invariant seminorm nonzero on its support; every $k\ge1$ & $\operatorname{Var}(N^2)\le(2/\delta)L^2\E N^2\le2(\E N^2)^2/(\delta k)$, where $L$ is the covariance-pullback Lipschitz constant; exact rank-one equality in the final bound & \hyperref[tenth:gd:all-row-variance]{Theorem~\ref*{tenth:gd:all-row-variance}}\\
Complex regularized inverse-power prior, $k\ge2$; positive definite row covariance & Posterior mean has risk at most $k\Sigma$ in Hermitian matrix order, for every mean & \hyperref[tenth:gd:all-norm-matrix-risk]{Corollary~\ref*{tenth:gd:all-norm-matrix-risk}}\\
Gaussian norm squares; also two-row right-$U(k)$-invariant norms for every $k$ & Mean/Lipschitz gamma envelope fails; finite 65-form stop-loss certificate; mixed power-Poincar\'e bridge fails & \hyperref[tenth:gd:gamma-envelope-obstruction]{Theorem~\ref*{tenth:gd:gamma-envelope-obstruction}}; \hyperref[tenth:gd:finite-gamma-obstruction]{Theorem~\ref*{tenth:gd:finite-gamma-obstruction}}; \hyperref[tenth:gd:mixed-poincare-obstruction]{Proposition~\ref*{tenth:gd:mixed-poincare-obstruction}}\\
Lorentz Riesz law; $\beta=(d-1)/2$ or $\beta\ge d/2$; arbitrary positive tilt & Sharp Gamma comparison for every finite cone-monotone sublinear functional and every convex cone-lower set & \hyperref[ninth:gd:lorentz-comparison]{Theorems~\ref*{ninth:gd:lorentz-comparison}, \ref*{ninth:gd:lorentz-interior}}; \hyperref[ninth:gd:lorentz-convex-lower]{Corollary~\ref*{ninth:gd:lorentz-convex-lower}}\\
Five-coordinate Lorentz simplex at shape $3/2$ & Gamma comparison although $P^{-1}$ is not a probability transform & \hyperref[ninth:gd:lorentz-no-unit-shape]{Proposition~\ref*{ninth:gd:lorentz-no-unit-shape}}\\
Every right-unitarily invariant Gaussian seminorm; $k$ independent columns and row covariance of rank at most two & Sharp $\chi_{2k}$ comparison, all moments $p>-2k$, and all power and logarithmic convex orders & \hyperref[ninth:gd:all-two-row-norms]{Corollary~\ref*{ninth:gd:all-two-row-norms}}\\
Positive laws with positive continuous densities; $Y\le_*X$ & $\tau_Y(T(x))\le(\E Y/\E X)T'(x)\tau_X(x)$; closure of linear Stein bounds; exact gamma deficit, weighted Poincar\'e inequality and one-point rigidity & \hyperref[eleventh:gd:star-stein]{Theorem~\ref*{eleventh:gd:star-stein}}; \hyperref[eleventh:gd:gamma-stein]{Corollaries~\ref*{eleventh:gd:gamma-stein}, \ref*{eleventh:gd:stein-poincare}}\\
Nonnegative law with mean $\mu$ and Stein kernel $0\le\tau_Y(Y)\le\theta Y$ & Mean-matched $\operatorname{Gamma}(\mu/\theta,\theta)$ convex comparison; exact nonnegative semigroup deficit for smooth convex Lipschitz tests & \hyperref[eleventh:gd:gamma-stein-convex]{Proposition~\ref*{eleventh:gd:gamma-stein-convex}}\\
Compact suprema of $2\times2$ quantum fidelity functions & Gamma comparison at precisely the admissible shapes $\beta=1$ or $\beta\ge3/2$; nuclear counterexample for $1<\beta<3/2$ & \hyperref[ninth:gd:wishart-fidelity]{Theorem~\ref*{ninth:gd:wishart-fidelity}}; \hyperref[ninth:gd:nuclear-fractional-obstruction]{Proposition~\ref*{ninth:gd:nuclear-fractional-obstruction}}\\
Both $P^{-1}$ and $P^{-\beta}$ are probability transforms; $0<\beta\le1$ & Weighted-maximum comparison with the sharp exponent $\beta$; no density hypothesis & \hyperref[eighth:gd:subunit-shape]{Theorem~\ref*{eighth:gd:subunit-shape}}\\
Every proper complex Gaussian mean and positive definite covariance & Sharp matrix inequality for polydisc derivatives and completely alternating tests & \hyperref[eighth:gd:boundary-matrix]{Theorem~\ref*{eighth:gd:boundary-matrix}}; \hyperref[eighth:gd:cone-matrix-derivative]{Theorem~\ref*{eighth:gd:cone-matrix-derivative}}\\
Every circled convex body and complex ellipsoid & Sharp Gaussian lower bound under Firey $L_2$ addition; arbitrary mean and positive definite covariance & \hyperref[eighth:gd:firey-addition]{Theorem~\ref*{eighth:gd:firey-addition}}\\
Every centered proper Gaussian covariance $\Sigma\succeq0$, diagonal $R\succeq\Sigma$ & Independent marked determinantal completion to product exponentials; covariance cancellation & \hyperref[eighth:gd:continuous-completion]{Theorem~\ref*{eighth:gd:continuous-completion}}\\
Arbitrary nonnegative law satisfying weighted-maximum dilation & Equivalent completely alternating entropy; independent homogeneous aggregation with sharp exponents & \hyperref[eighth:gd:cone-entropy]{Theorem~\ref*{eighth:gd:cone-entropy}}; \hyperref[eighth:gd:aggregation]{Theorem~\ref*{eighth:gd:aggregation}}\\
Every positive semidefinite determinant count law & Calibrated face matrix bound; independent geometric completion; positive pair energies and threshold-two lattice comparison & \hyperref[eighth:gd:face-matrix]{Theorem~\ref*{eighth:gd:face-matrix}}; \hyperref[eighth:gd:discrete-completion]{Proposition~\ref*{eighth:gd:discrete-completion}}; \hyperref[eighth:gd:threshold-two]{Theorem~\ref*{eighth:gd:threshold-two}}\\
Invariant Borel weak-majorization downsets, including nonconvex sets & Complex $S$-comparison and sharp entropy for increasing invariant functions & \hyperref[thm:sets]{Theorem~\ref*{thm:sets}}; \hyperref[thm:entropy]{Theorem~\ref*{thm:entropy}}\\
Real or complex rectangular Gaussian nuclear norm & Maximal chi parameter $ab-a(a+1)/2+1$ or $2ab-a^2+1$; all corresponding powers & \hyperref[thm:nuclear]{Theorem~\ref*{thm:nuclear}}; \hyperref[sec:nuclear-proof]{Sections~\ref*{sec:nuclear-proof}--\ref*{sec:sharpness}}\\
Beta-Laguerre singular values; least bidiagonal gamma shape $\kappa\ge1$ & Comparison with $\chi_{2\kappa}/\sqrt2$, moments for $p>-2\kappa$ and gamma convex order & \hyperref[thm:laguerre]{Theorem~\ref*{thm:laguerre}}\\
Families of invariant norms on the same matrices & One unconditional representation preserves their joint Gaussian law and Frobenius energy & \hyperref[thm:representation]{Theorem~\ref*{thm:representation}}\\
Centered proper complex Gaussian vector, allowing singular covariance & Full multivariate IFRA holds precisely for independent rank-one covariance blocks & \hyperref[thm:mifra-gaussian-classification]{Theorem~\ref*{thm:mifra-gaussian-classification}}\\
\bottomrule
\end{longtable}
\endgroup

\section[The full complex S-inequality]{Reciprocal multiaffine Laplace transforms and the full complex $S$-inequality}
\label{eighth:gd:full-s-section}

\begin{theorem}[Reciprocal multiaffine Laplace transforms]
\label{eighth:gd:reciprocal-law}
Let $X$ be a random vector in $[0,\infty)^m$ whose Laplace transform is
\[
 \E e^{-t\cdot X}=\frac1{P(t)},\qquad t_i\ge0,
\]
where $P$ is a polynomial of degree at most one in each variable.
For every positive vector $b$, put
\[
 Q(s)=\Prob(\exists i:X_i>sb_i),\qquad s>0.
\]
Then
\begin{equation}
 Q(ts)\le Q(s)^t\quad(t\ge1),\qquad
 Q(ts)\ge Q(s)^t\quad(0<t\le1).
 \label{eighth:gd:reciprocal-tail}
\end{equation}
No density or smoothness assumption on the law is required.
\end{theorem}

Thus $-\log Q(s)/s$ is nondecreasing, the property called \emph{increasing failure rate average} (IFRA).

These are the shape-one multivariate gamma distributions associated
with a multiaffine polynomial, in the terminology of
Bernardoff \cite[Section~2]{eighthBernardoff}. The displayed Laplace
transform fixes the meaning of that class.

The theorem concerns probability laws with the stated transform; the
existence of such a law is a substantive hypothesis. Its polynomial
coefficients, however, are automatically nonnegative. Indeed $P(0)=1$
and $P(t)>0$ on the nonnegative orthant. For a subset $S$, set the other
variables to zero, let all variables in $S$ equal $T$, and divide by
$T^{|S|}$ as $T\to\infty$. This shows that the coefficient $c_S$ is
nonnegative. We therefore write
\[
 P(t)=\sum_{S\subseteq[m]}c_St^S,
 \qquad c_\varnothing=1,\qquad c_S\ge0.
\]

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{positive-multiaffine-volterra.pdf}
\caption{The proof in two variables. Here $p(a)=\Prob(X\le a)$,
$q=1-p$, $D=\sum_i a_i\partial_i$, and $U=Dp+q\log q$.
The rectangle contains the integration points $0\le x\le a$.
Its heat map shows the positive integrand for two independent unit
exponential coordinates. The brown edges mark the zero face values
of $U$. Multiaffinity removes all face terms when $L=P(\partial)$
acts on the zero extension of $U$. Since the density $g$ has transform
$1/P$, the identity $LU=J\ge0$ gives $U=g*J\ge0$.
Formula~\eqref{eighth:gd:deficit-source} gives the nonnegative source
in every dimension.}
\label{fig:eighth:gd:positive-volterra}
\end{figure}

\begin{lemma}[Positive causal inverse]
\label{eighth:gd:causal-inverse}
Suppose a density $g$ on the positive orthant has Laplace transform
$1/P$, and put
\[
 L=P(\partial)=I+\sum_{S\ne\varnothing}c_S\partial_S,
 \qquad \partial_S=\prod_{i\in S}\partial_{a_i}.
\]
If $u$ is smooth up to the finite coordinate faces and vanishes on each
of them, then
\begin{equation}
 u(a)=\int_{[0,a]}g(a-x)(Lu)(x)\,dx.
 \label{eighth:gd:causal-inverse-formula}
\end{equation}
In particular, $Lu\ge0$ implies $u\ge0$. The identity is local on each bounded rectangle, so no growth
assumption at infinity is needed.
\end{lemma}

\begin{proof}
Extend $u$ and $g$ by zero outside the positive orthant. Each derivative
in $L$ differentiates a coordinate at most once. Since the trace of $u$
on every coordinate face is zero, all tangential derivatives of that
trace are zero, so no boundary distribution appears. Thus
$L\widetilde u=\widetilde{Lu}$. The Laplace identity gives
$L\widetilde g=\delta_0$. Convolution of distributions supported in
the positive orthant is defined locally, since addition is proper on
their supports over compact sets. Consequently
\[
 \widetilde g*(L\widetilde u)
   =(L\widetilde g)*\widetilde u
   =\delta_0*\widetilde u=\widetilde u.
\]
This proves \eqref{eighth:gd:causal-inverse-formula}. Equivalently, when
ordinary Laplace transforms are available, the zero face traces give
$P(t)\widehat u(t)=\widehat{Lu}(t)$, and multiplication by
$\widehat g=1/P$ gives the same convolution formula.
\end{proof}

\begin{proposition}[Positive dilation-deficit formula]
\label{eighth:gd:positive-deficit}
Suppose the law in Theorem~\ref{eighth:gd:reciprocal-law} has a density
$g$ that is $C^\infty$ up to every finite coordinate face. Let
\[
 p(a)=\Prob(X_i\le a_i\text{ for all }i),\qquad q(a)=1-p(a),
 \qquad D=\sum_i a_i\partial_{a_i}.
\]
Assume $0<q(a)<1$ at positive finite thresholds. For nonempty $S$, write
$p_S=\partial_Sp$, and let $\Pi(S)$ denote the set partitions of $S$.
Define
\begin{align}
 J(a)={}&\sum_{S\ne\varnothing}(|S|-1)c_Sp_S(a)
 \nonumber\\
 &+\sum_{S\subseteq[m]}c_S
   \sum_{\substack{\pi\in\Pi(S)\\|\pi|\ge2}}
   (|\pi|-2)!\,q(a)^{1-|\pi|}\prod_{B\in\pi}p_B(a).
 \label{eighth:gd:deficit-source}
\end{align}
Then $J\ge0$ and
\begin{equation}
 Dp(a)+q(a)\log q(a)
   =\int_{[0,a]}g(a-x)J(x)\,dx\ge0.
 \label{eighth:gd:positive-deficit-formula}
\end{equation}
\end{proposition}

\begin{proof}
Every distinct-coordinate cumulative derivative is nonnegative:
$p_S\ge0$. It is a density in the coordinates of $S$, integrated over
lower intervals in the remaining coordinates. The cumulative
distribution satisfies $p=g*\mathbf1_{\mathbb R_+^m}$, so
\begin{equation}
 Lp=1,\qquad Lq=0,
 \qquad q=\sum_{S\ne\varnothing}c_Sp_S
 \label{eighth:gd:cdf-equation}
\end{equation}
in the open orthant.

For $f(x)=x\log x$, the distinct-coordinate chain rule is
\[
 \partial_S f(q)
   =\sum_{\pi\in\Pi(S)}f^{(|\pi|)}(q)\prod_{B\in\pi}q_B.
\]
Here $f'(x)=1+\log x$ and
$f^{(r)}(x)=(-1)^r(r-2)!x^{1-r}$ for $r\ge2$. Since $q_B=-p_B$,
every term with at least two blocks is nonnegative. Denote their sum,
weighted by $c_S$, by $R$. Then
\begin{align*}
 L(q\log q)
 &=q\log q+(1+\log q)\sum_{S\ne\varnothing}c_Sq_S+R\\
 &=-q+R.
\end{align*}
The commutator $\partial_SD=D\partial_S+|S|\partial_S$ and $Lp=1$
give
\[
 L(Dp)=\sum_{S\ne\varnothing}|S|c_Sp_S.
\]
Thus, for $U=Dp+q\log q$, equation \eqref{eighth:gd:cdf-equation}
implies $LU=J\ge0$ with $J$ as in \eqref{eighth:gd:deficit-source}.

On a face $a_i=0$, $p$ and its tangential derivatives vanish. The normal
derivative in $Dp$ is multiplied by $a_i=0$, and $q\log q=1\log1=0$.
Hence $U$ vanishes on every coordinate face. Apply
Lemma~\ref{eighth:gd:causal-inverse} to obtain
\eqref{eighth:gd:positive-deficit-formula}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{eighth:gd:reciprocal-law}]
For a law satisfying the regularity assumptions above, put $Q(s)=q(sb)$.
Proposition~\ref{eighth:gd:positive-deficit} gives
\[
 -sQ'(s)+Q(s)\log Q(s)\ge0.
\]
Consequently
\begin{equation}
 \frac d{ds}\frac{-\log Q(s)}s
 =\frac{-sQ'(s)+Q(s)\log Q(s)}{s^2Q(s)}\ge0,
 \label{eighth:gd:ray-derivative}
\end{equation}
and integration proves \eqref{eighth:gd:reciprocal-tail}.

For a general law, let $g_i$ be independent standard proper complex
Gaussian scalars, independent of $X$, and set
\[
 Y_i^\varepsilon=|\sqrt{X_i}+\sqrt\varepsilon\,g_i|^2.
\]
The conditional Laplace transform is
\[
 \E(e^{-t_iY_i^\varepsilon}\mid X)
 =\frac1{1+\varepsilon t_i}
       \exp\left(-\frac{X_it_i}{1+\varepsilon t_i}\right).
\]
It follows that $Y^\varepsilon$ has reciprocal multiaffine transform
$1/P_\varepsilon$, where
\begin{align}
 P_\varepsilon(t)
 &=\prod_i(1+\varepsilon t_i)
       P\left(\left(\frac{t_i}{1+\varepsilon t_i}\right)_{i=1}^m\right)
 \nonumber\\
 &=\sum_S c_St^S\prod_{i\notin S}(1+\varepsilon t_i).
 \label{eighth:gd:polynomial-regularization}
\end{align}
All its coefficients are nonnegative, and its full coefficient is at
least $\varepsilon^m$.

Conditional on $X_i=x$, the density is
\[
 k_\varepsilon(y\mid x)
 =\varepsilon^{-1}e^{-(x+y)/\varepsilon}
       \sum_{n=0}^{\infty}\frac{(xy/\varepsilon^2)^n}{(n!)^2}.
\]
The Bessel series is entire in $y$. On compact complex sets in $y$, the
bound
\[
 -x/\varepsilon+2\sqrt{|y|x}/\varepsilon
 \le-x/(2\varepsilon)+2|y|/\varepsilon
\]
and Cauchy estimates justify integration of every derivative over the
law of $X$. Thus the mixture of the product kernels has a strictly
positive density analytic up to all finite orthant faces. Its cumulative
distribution satisfies the assumptions of
Proposition~\ref{eighth:gd:positive-deficit}, and hence
\eqref{eighth:gd:reciprocal-tail}.

In the displayed coupling $Y^\varepsilon\to X$ almost surely.
The marginal transform of $X_i$ is $(1+c_{\{i\}}t_i)^{-1}$, so $X_i$
is exponential with that mean or identically zero. Every positive
threshold is therefore a continuity point of the weighted maximum.
Pass to the limit to prove \eqref{eighth:gd:reciprocal-tail} for $X$.
The identically zero vector is immediate.
\end{proof}

A complex Gaussian vector is \emph{proper} if its centered
pseudo-covariance vanishes. In this section it is also centered.
The standard law $\gamma_n$ has density
$\pi^{-n}e^{-\lVert z\rVert_2^2}$ on $\mathbb C^n$.
A set is \emph{circled} if $e^{i\theta}K=K$ for every real $\theta$.
The next theorem proves the convex complex $S$-conjecture discussed
in \cite{Tkocz11,NT13}; its proof uses only the determinant transform
and approximation by complex supporting cylinders.

\begin{theorem}[Full complex Gaussian $S$-inequality]
\label{eighth:gd:full-complex-s}
Every closed convex circled set $K\subset\mathbb C^n$ supports the
complex Gaussian $S$-inequality. If the cylinder
$P=\{z:|z_1|\le r\}$ satisfies $\gamma_n(K)=\gamma_n(P)$, then
\begin{equation}
 \gamma_n(tK)\ge\gamma_n(tP)\quad(t\ge1),\qquad
 \gamma_n(tK)\le\gamma_n(tP)\quad(0<t\le1).
 \label{eighth:gd:full-complex-s-formula}
\end{equation}
Equivalently, if $R$ is any continuous seminorm of a centered proper
complex Gaussian vector, then
$Q(s)=\Prob(R^2>s)$ satisfies
\eqref{eighth:gd:reciprocal-tail}. The norm of a centered proper Gaussian random
vector in a separable complex Banach space satisfies the same comparison.
\end{theorem}

\begin{proof}
For a centered proper complex Gaussian vector $Z$ of arbitrary covariance
$\Sigma\succeq0$,
\[
 \E e^{-\sum_i t_i|Z_i|^2}
 =\frac1{\det(I+\Sigma\diag t)}.
\]
The denominator is multiaffine, with coefficients
$c_S=\det\Sigma_S\ge0$. Theorem~\ref{eighth:gd:reciprocal-law}
therefore applies to every positive weighted maximum of the squared
moduli, including singular covariance.

A closed convex circled set of nontrivial standard Gaussian measure
contains zero in its interior and is the unit ball of a continuous
complex seminorm. It can be represented as a countable intersection
\[
 K=\bigcap_{j\ge1}\{z:|\ell_j(z)|\le1\}
\]
of complex supporting cylinders. Apply the preceding maximum comparison
to successive finite families of the proper Gaussian variables
$\ell_j(G)$, and pass to the increasing limit of the strict outside
events. This gives the comparison for the gauge of $K$. A complex scalar
Gaussian has exponential squared modulus, which converts the squared
scale parameter to the dilation parameter $t^2$ and proves
\eqref{eighth:gd:full-complex-s-formula}. Zero or full Gaussian measure
gives the limiting cases directly.

The argument also works for every nonempty closed convex circled set
in a separable complex Banach space. By Hahn--Banach separation and
phase invariance, every outside point lies in the open complement
of a supporting cylinder containing the set. These open complements
cover the outside, and separability gives a countable subcover.
The finite-family argument and monotone convergence therefore apply
even when the set has empty interior. This includes the sublevel
sets of continuous complex seminorms.
\end{proof}

\begin{proposition}[Finite-dimensional equality]
\label{eighth:gd:full-s-equality}
For a seminorm $R$ of a centered proper finite-dimensional complex
Gaussian vector with $\Prob(R>0)>0$, remove its
kernel on the Gaussian support and let $r$ be the resulting complex
dimension. The scale comparison is strict at every nontrivial dilation
if $r\ge2$. If $r=1$, it is an identity. In the set formulation with
nontrivial Gaussian measure, equality at a dilation other than one
therefore characterizes complex cylinders.
\end{proposition}

\begin{proof}
On the quotient by the kernel, the seminorm is a norm with bounded unit
ball. Gaussian integration over this fixed ball gives a real analytic
small-ball function
\[
 F(s)=\Prob(R^2\le s)=A s^r+O(s^{r+1}),\qquad A>0.
\]
Its dilation deficit is nonnegative by
Theorem~\ref{eighth:gd:full-complex-s}, is real analytic for $s>0$, and
satisfies
\[
 sF'(s)+(1-F(s))\log(1-F(s))
 =(r-1)A s^r+O(s^{r+1}).
\]
For $r\ge2$ it is not identically zero, so its integral in
\eqref{eighth:gd:ray-derivative} is strictly positive on every nonempty
interval. For $r=1$, a complex norm is a multiple of the modulus and the
Rayleigh comparison is an identity.
\end{proof}

For positive definite covariance of dimension $m\ge2$, strictness also
follows directly from \eqref{eighth:gd:deficit-source}: any two-element
subset contributes $\det\Sigma_S\,p_S>0$ throughout the positive
orthant. The theorem on all complex Gaussian seminorms makes the
Rayleigh moment, convex-order, logarithmic, and exponential comparisons
proved earlier available without an invariance or covariance restriction.
The larger nuclear-norm chi comparator remains a stronger result for
that particular norm.

\subsection{All norm moments and independent gamma sums}

\begin{corollary}[Universal norm comparisons]
\label{eighth:gd:universal-norm-orders}
Let $R$ be a continuous complex seminorm of a centered proper
finite-dimensional complex Gaussian vector, or the norm of a centered
proper Gaussian vector in a separable complex Banach space. Suppose
$\Prob(R>0)>0$. For
$p>-2$, define
\[
 c_p=\left(\frac{\E R^p}{\Gamma(1+p/2)}\right)^{1/p}\quad(p\ne0),
 \qquad c_0=\exp(\E\log R+\gamma_{\mathrm E}/2).
\]
If $\xi$ has tail $\Prob(\xi>r)=e^{-r^2}$, then $c_p$ is
nonincreasing on $(-2,\infty)$ and
\[
 R^p\cx(c_p\xi)^p\quad(p>-2,\ p\ne0),
 \qquad \log R\cx\log(c_0\xi).
\]
In particular, for $0<p<q$,
\[
 (\E R^q)^{1/q}
 \le\frac{\Gamma(1+q/2)^{1/q}}{\Gamma(1+p/2)^{1/p}}
          (\E R^p)^{1/p},
\]
and
\[
 \frac{R^2}{\E R^2}\cx\operatorname{Exp}(1),\qquad
 \E\exp\left(\theta\frac{R^2}{\E R^2}\right)
       \le\frac1{1-\theta}\quad(\theta<1).
\]
All convex tests are permitted, with extended expectations. The constants
are attained by a one-dimensional complex Gaussian modulus.
\end{corollary}

\begin{proof}
Theorem~\ref{eighth:gd:full-complex-s} gives the single crossing with
every scaled Rayleigh distribution. Apply the scalar transfer proof of
Theorem~\ref{thm:moments}. The needed integrability also holds in the
Banach case: Gaussian norms have all positive moments, and a nonzero
continuous linear functional bounded by the norm provides all inverse
moments of orders less than two. These bounds give logarithmic
integrability and continuity of $c_p$ at zero. A one-dimensional modulus
has $c_p$ constant, proving sharpness.
\end{proof}

\begin{corollary}[Independent reciprocal-polynomial sums]
\label{eighth:gd:reciprocal-sums}
Let $X^{(1)},\ldots,X^{(k)}$ be independent nonnegative random vectors
with Laplace transforms $1/P_1,\ldots,1/P_k$, respectively, where each
$P_j$ is multiaffine. Every positive weighted maximum of
$S=X^{(1)}+\cdots+X^{(k)}$ is IFRA. Thus for every $b_i>0$,
\[
 Q(s)=\Prob(\exists i:S_i>sb_i)
 \quad\Longrightarrow\quad
 Q(ts)\le Q(s)^t\ (t\ge1),\qquad
 Q(ts)\ge Q(s)^t\ (0<t\le1).
\]
The same assertion holds for weak limits of such independent sums.
In particular, for every positive semidefinite complex covariance
$\Sigma$ and every positive integer $k$, the law with Laplace transform
\[
 \det(I+\Sigma\diag t)^{-k}
\]
has this property. It is realized by
$S_i=\sum_{j=1}^k|Z_i^{(j)}|^2$ for independent centered proper complex
Gaussian vectors $Z^{(j)}$ with covariance $\Sigma$. Its nonzero
marginals are gamma distributions of shape $k$. More generally,
arbitrary positive semidefinite covariances may be used for the separate
Gaussian summands.
\end{corollary}

\begin{proof}
Each summand has the comparison by
Theorem~\ref{eighth:gd:reciprocal-law}. Independent addition and weak
limits preserve it by Theorem~\ref{eighth:gd:aggregation} and its
limit argument. Multiplication of Laplace transforms proves the
integer-shape assertion. The equivalent entropy inequality
$\Ent f(S)\le\E[S\cdot\nabla f(S)]$ on the completely alternating
cone follows from Theorem~\ref{eighth:gd:cone-entropy}.
\end{proof}


\section[Heat flow and Gamma comparison]{Heat-gradient bounds and an all-row Gamma comparison class}
\label{thirteenth:gd:heat-gamma}

Let $\mathbb F=\mathbb R$ or $\mathbb C$, put
$\delta=\dim_{\mathbb R}\mathbb F$, and use the real Euclidean
structure on $\mathbb F^{m\times k}$.  Standard Gaussian entries
have real-coordinate variance $1/\delta$, so
$\mathbb E|G_{ij}|^2=1$ and the heat generator is
$\Delta/(2\delta)$.  Right invariance means invariance under
$O(k)$ or $U(k)$, respectively.

\begin{theorem}[Heat-gradient and noncentral Gamma comparison]
\label{thirteenth:gd:heat-gradient-gamma}
Let $N$ be a nonzero finite continuous right-invariant seminorm
on $\mathbb F^{m\times k}$, and put $F=N^2$.
Suppose that, for some $\sigma>0$,
\begin{equation}
 |\nabla F|^2\leq4\sigma F\quad\hbox{almost everywhere},
 \qquad
 \Delta F\geq2\delta k\sigma\quad\hbox{in distributions}.
 \label{thirteenth:gd:heat-hypotheses}
\end{equation}
Set $u_t(M)=\mathbb EF(M+\sqrt t\,G)$.  Then
\begin{equation}
 |\nabla u_t(M)|^2
       \leq4\sigma\bigl(u_t(M)-kt\sigma\bigr)
       \qquad(t>0, M\in\mathbb F^{m\times k}).
 \label{thirteenth:gd:heat-gradient-bound}
\end{equation}
For any deterministic mean $M_0$, put
$\mu=\mathbb EF(M_0+G)\geq F(M_0)+k\sigma$, and define
\[
 \alpha=\frac{\delta k}{2},\qquad
 \eta=\frac{2\sigma}{\delta},\qquad z_0=\mu-k\sigma.
\]
Let $Z$ have the noncentral Gamma law determined by
\begin{equation}
 \mathbb Ee^{-\lambda Z}
    =(1+\eta\lambda)^{-\alpha}
      \exp\!\left(-\frac{z_0\lambda}{1+\eta\lambda}\right)
      \qquad(\lambda\geq0).
 \label{thirteenth:gd:noncentral-gamma-law}
\end{equation}
Then the equal-mean convex-order comparisons are
\begin{equation}
 F(M_0+G)\leq_{\rm cx} Z
       \leq_{\rm cx}\operatorname{Gamma}(\alpha,\mu/\alpha).
 \label{thirteenth:gd:all-row-convex-order}
\end{equation}
In particular, the real and complex reference shapes are $k/2$
and $k$, respectively, independently of the number of rows and
with no restriction on the deterministic mean $M_0$.
\end{theorem}

The first condition in
\eqref{thirteenth:gd:heat-hypotheses} is equivalent to a Euclidean
Lipschitz bound $\sqrt\sigma$ for $N$.  If $L$ is its exact
Lipschitz constant, existence of any admissible $\sigma$ implies
that $\sigma=L^2$ is admissible and gives the strongest envelope
within \eqref{thirteenth:gd:noncentral-gamma-law}.
The hypotheses therefore reduce to the single additional
condition $\Delta N^2\geq2\delta kL^2$.

\subsection{The supporting nuclear Hessian}

\begin{lemma}[A sharp nuclear Hessian inequality]
\label{thirteenth:gd:nuclear-hessian}
Let $C\in\mathbb F^{m\times r}$ have rank $r\leq k$, and put
$\phi(M)=\|C^*M\|_*$.  At every full-row-rank point of $C^*M$,
\begin{equation}
 |\nabla\phi|^2=\|C\|_F^2=:Q,\qquad
 \phi^2\|\nabla^2\phi\|_{\rm HS}^2
          \geq(\delta k-1)Q^2.
 \label{thirteenth:gd:nuclear-hessian-bound}
\end{equation}
The coefficient $\delta k-1$ is sharp already for $r=1$.
\end{lemma}

\begin{proof}
Write $s_1,\ldots,s_r>0$ for the singular values,
$P=U^*C^*CU$ in the left singular basis, $q_i=P_{ii}$, and
$c=\delta(k-r)+\delta-1$.  By
Lemma~\ref{tenth:gd:weighted-nuclear-laplacian}, specifically
\eqref{tenth:gd:nuclear-gradient} and
\eqref{tenth:gd:nuclear-laplacian},
\begin{equation}
 \Delta\phi=\sum_iq_i\left(
           \frac c{s_i}+\delta\sum_{j\ne i}\frac1{s_i+s_j}
                              \right).
 \label{thirteenth:gd:nuclear-laplacian-recalled}
\end{equation}
The gradient has constant squared length $Q$ on this locus.
The Euclidean Bochner identity gives
\[
 \|\nabla^2\phi\|_{\rm HS}^2
         =-\nabla\phi\cdot\nabla\Delta\phi.
\]
For distinct singular values, displacement in the direction
$\nabla\phi$ changes the singular-value matrix from
$\operatorname{diag}(s_i)$ to
$\operatorname{diag}(s_i)+\varepsilon P$.  Thus
\[
 s_i'=q_i,\qquad
 q_i'=2\sum_{j\ne i}\frac{|P_{ij}|^2}{s_i-s_j}.
\]
Differentiating
\eqref{thirteenth:gd:nuclear-laplacian-recalled} yields
\begin{align}
 \|\nabla^2\phi\|_{\rm HS}^2
 ={}&c\sum_i\frac{q_i^2}{s_i^2}
    +\delta\sum_{i<j}\frac{(q_i+q_j)^2}{(s_i+s_j)^2}
       \notag\\
 &+2\sum_{i<j}|P_{ij}|^2
      \left[\frac c{s_is_j}
       +\delta\sum_{\ell\ne i,j}
            \frac1{(s_i+s_\ell)(s_j+s_\ell)}\right].
 \label{thirteenth:gd:nuclear-hessian-formula}
\end{align}
All coefficients are nonnegative.  Put $p=\sum_i s_i=\phi$.
Two applications of Cauchy--Schwarz give
\[
 \sum_i\frac{q_i^2}{s_i^2}
    \geq\frac{Q^2}{\sum_i s_i^2}\geq\frac{Q^2}{p^2}
\]
and, when $r\geq2$,
\begin{align*}
 \sum_{i<j}\frac{(q_i+q_j)^2}{(s_i+s_j)^2}
 &\geq\frac{(r-1)^2Q^2}
              {\sum_{i<j}(s_i+s_j)^2}\\
 &=\frac{(r-1)^2Q^2}
              {(r-2)\sum_i s_i^2+p^2}
 \geq\frac{(r-1)Q^2}{p^2}.
\end{align*}
The pair sum is empty for $r=1$.
Since $c+\delta(r-1)=\delta k-1$, dropping the second line of
\eqref{thirteenth:gd:nuclear-hessian-formula} proves
\eqref{thirteenth:gd:nuclear-hessian-bound}.
Coincident positive singular values follow by smoothness on the
full-row-rank locus.  For $r=1$ the seminorm is a Euclidean row
norm; its $\delta k-1$ transverse Hessian eigenvalues give
equality.
\end{proof}

\begin{lemma}[Hessian control from an invariant supporting orbit]
\label{thirteenth:gd:invariant-convex-hessian}
Let $u$ be a smooth convex right-invariant function on
$\mathbb F^{m\times k}$.  At a point $M$ with
$g=\nabla u(M)\ne0$ and $H=\nabla^2u(M)$,
$\langle M,g\rangle>0$ and
\begin{equation}
 \|H\|_{\rm HS}^2\geq
 \left(\frac{\langle g,Hg\rangle}{\|g\|^2}\right)^2
 +(\delta k-1)\frac{\|g\|^4}{\langle M,g\rangle^2}.
 \label{thirteenth:gd:invariant-hessian-bound}
\end{equation}
\end{lemma}

\begin{proof}
Convexity and right invariance imply
\[
 u(Y)\geq u(M)+\|g^*Y\|_*-\langle M,g\rangle
 \qquad\hbox{for every }Y.
\]
The nuclear seminorm $\phi(Y)=\|g^*Y\|_*$ therefore touches
$u$ from below at $M$, with
$\phi(M)=\langle M,g\rangle$ and $\nabla\phi(M)=g$.
To justify differentiability, every subgradient of $\phi$ at
the contact point is a subgradient of the smooth function $u$,
and hence equals $g$.  Remove redundant columns from $g$.
The remaining defining matrix has full rank, and its product
with $M$ must have full row rank; otherwise surjectivity onto
the rectangular matrix argument would preserve the nuclear
norm's nontrivial subdifferential.  In particular $\phi(M)>0$.

Write $K=\nabla^2\phi(M)$.  Smooth contact gives $H\succeq K$,
and constant gradient length gives $Kg=0$.
Lemma~\ref{thirteenth:gd:nuclear-hessian} gives
\[
 \|K\|_{\rm HS}^2
       \geq(\delta k-1)\|g\|^4/\langle M,g\rangle^2.
\]
Decompose the ambient real Hilbert space into
$\operatorname{span}(g)$ and its orthogonal complement.
The lower-right block of $H$ dominates $K$, so its squared
Hilbert--Schmidt norm is at least $\|K\|_{\rm HS}^2$.
The scalar diagonal block is
$\langle g,Hg\rangle/\|g\|^2$, while the off-diagonal blocks
contribute a nonnegative squared norm.  This proves the claim.
\end{proof}

\subsection{The global heat argument}

\begin{proof}[Proof of \eqref{thirteenth:gd:heat-gradient-bound}]
By homogeneity it suffices to take $t=1$.  Write $u=u_1$,
$g=\nabla u$, $H=\nabla^2u$, and
\[
 h=u-\frac{|g|^2}{4\sigma}-k\sigma.
\]
Heat convolution preserves convexity and right invariance.
The hypotheses, together with Jensen's inequality, imply
\begin{equation}
 \Delta u\geq2\delta k\sigma,
 \qquad |g|^2\leq4\sigma u,
 \qquad h\geq-k\sigma.
 \label{thirteenth:gd:heat-basic-bounds}
\end{equation}
Since $u_t(0)=t\mu_0$ with $\mu_0=\mathbb EF(G)$, the
Laplacian bound at the origin gives $\mu_0\geq k\sigma$.
Evenness and convexity then imply
$u(M)\geq u(0)=\mu_0\geq k\sigma$.

The identities $u_t(M)=t u_1(M/\sqrt t)$ and
$\partial_tu_t=\Delta u_t/(2\delta)$ give
\begin{equation}
 2u=\langle M,g\rangle+\frac1\delta\Delta u.
 \label{thirteenth:gd:heat-self-similarity}
\end{equation}
For $h_t=u_t-|\nabla u_t|^2/(4\sigma)-kt\sigma$,
direct differentiation gives
\[
 (\partial_t-\Delta/(2\delta))h_t
       =\frac{\|\nabla^2u_t\|_{\rm HS}^2}{4\delta\sigma}
                         -k\sigma.
\]
Since $h_t(M)=t h_1(M/\sqrt t)$, this becomes
\begin{equation}
 h-\tfrac12\langle M,\nabla h\rangle
       -\frac1{2\delta}\Delta h
       =\frac{\|H\|_{\rm HS}^2}{4\delta\sigma}-k\sigma.
 \label{thirteenth:gd:heat-defect-equation}
\end{equation}

Suppose $\inf h<0$.  Choose $\rho>0$ and $M_0$ with
$h(M_0)<-2\rho$.  For sufficiently small $\varepsilon>0$,
the coercive function
$h(M)+\varepsilon\log(1+\|M\|^2)$ attains its minimum at
$M_\varepsilon$, where $h(M_\varepsilon)<-\rho$.
Writing $D=\delta mk$ for the real ambient dimension, at this
minimum
\begin{equation}
 \nabla h=-\frac{2\varepsilon M}{1+\|M\|^2},\qquad
 \Delta h\geq-2D\varepsilon,\qquad
 |\langle M,\nabla h\rangle|\leq2\varepsilon.
 \label{thirteenth:gd:log-penalization}
\end{equation}
The bound $u\geq k\sigma$ implies
$\|g\|^2\geq4\sigma\rho$.  Differentiating $h$ yields
$Hg=2\sigma(g-\nabla h)$, and therefore
\begin{equation}
 \frac{\langle g,Hg\rangle}{\|g\|^2}
        =2\sigma+O(\varepsilon),
 \label{thirteenth:gd:contact-radial-curvature}
\end{equation}
uniformly in the minimizing point.  Equations
\eqref{thirteenth:gd:heat-basic-bounds} and
\eqref{thirteenth:gd:heat-self-similarity} give
\[
 0<\langle M,g\rangle
    =2u-\Delta u/\delta
    \leq\frac{\|g\|^2}{2\sigma}+2h
    \leq\frac{\|g\|^2}{2\sigma}.
\]
Applying Lemma~\ref{thirteenth:gd:invariant-convex-hessian}
and \eqref{thirteenth:gd:contact-radial-curvature} gives
\[
 \|H\|_{\rm HS}^2\geq4\delta k\sigma^2-O(\varepsilon).
\]
The right side of
\eqref{thirteenth:gd:heat-defect-equation} is consequently at
least $-O(\varepsilon)$.  By
\eqref{thirteenth:gd:log-penalization}, its left side is at most
$-\rho+O(\varepsilon)$, which is impossible for sufficiently
small $\varepsilon$.  Hence $h\geq0$, and scaling proves the
heat-gradient bound for all $t>0$.
\end{proof}

\subsection{The Gamma comparison and its consequences}

\begin{proof}[Proof of \eqref{thirteenth:gd:all-row-convex-order}]
Let $B_t$ be matrix Brownian motion with real-coordinate
variance $t/\delta$.  The Doob martingale
$M_t=u_{1-t}(M_0+B_t)$ starts at
$\mu=\mathbb EF(M_0+G)$ and ends at $F(M_0+B_1)$.
Integrating $\partial_tu_t\geq k\sigma$ gives
$\mu\geq F(M_0)+k\sigma$.
Put $Y_t=M_t-k(1-t)\sigma$.  Then $Y_t\geq0$,
$Y_0=\mu-k\sigma$, its drift is $k\sigma\,dt$, and
\begin{equation}
 d\langle Y\rangle_t
     =\frac1\delta|\nabla u_{1-t}(M_0+B_t)|^2dt
     \leq\frac{4\sigma}{\delta}Y_t\,dt
     =2\eta Y_t\,dt.
 \label{thirteenth:gd:bessel-bracket-bound}
\end{equation}
Compare this with the squared Bessel diffusion
\[
 dZ_t=k\sigma\,dt+\sqrt{2\eta Z_t}\,dW_t,
       \qquad Z_0=z_0.
\]
Its generator is $\eta(x\partial_x^2+\alpha\partial_x)$.
At time $s>0$, its transition from $x$ is the law
\[
 \eta s\left(B_\alpha+\sum_{j=1}^{J_x}E_j\right),
 \qquad J_x\sim\operatorname{Poisson}(x/(\eta s)),
\]
where $B_\alpha\sim\operatorname{Gamma}(\alpha,1)$ and
$E_j\sim\operatorname{Exp}(1)$ are independent.
This transition preserves convexity.  Indeed, twice
differentiating the Poisson mixture in $x$ gives the expectation
of the cross difference obtained by adding two independent
positive exponential increments, and that difference is
nonnegative for a convex test function.  This is the same
argument as \eqref{eleventh:gd:gamma-convexity}.

For a smooth convex Lipschitz test $\varphi$, apply It\^o's
formula to the backward semigroup of $Z$ along $Y$.
Its nonnegative second derivative and
\eqref{thirteenth:gd:bessel-bracket-bound} make the drift
nonpositive.  First localize in space and stop at time
$1-\varepsilon$; then let the localization radius increase and
$\varepsilon$ decrease to zero.  Quadratic Gaussian growth of
$F$ and Lipschitz growth of the test justify these limits.
Thus $\mathbb E\varphi(F(M_0+G))\leq\mathbb E\varphi(Z_1)$.
Approximation of $(x-a)_+$ proves the first convex-order
comparison.  The transition Laplace transform is
\eqref{thirteenth:gd:noncentral-gamma-law}.

Put $\theta=\mu/\alpha$.  If $\theta=\eta$, $Z_1$ is already
central Gamma.  Otherwise choose $s>0$ with
$\theta(1-e^{-s})=\eta$.  The law of $Z_1$ is the time-$s$
transition, started at $\mu$, of the Gamma CIR semigroup with
generator
\[
 \theta x\partial_x^2+(\alpha\theta-x)\partial_x.
\]
Its Poisson--Gamma construction
\eqref{eleventh:gd:gamma-poisson-transition} preserves convexity
and has stationary distribution
$\operatorname{Gamma}(\alpha,\theta)$.
Apply convexity preservation to
$\delta_\mu\leq_{\rm cx}\operatorname{Gamma}(\alpha,\theta)$,
and then stationarity, to obtain the second comparison.

For fixed $\mu$ and $\alpha$, these noncentral envelopes
increase in convex order as $\eta$ increases from $0$ to
$\mu/\alpha$: they are the same CIR semigroup, started at
$\mu$, at increasing times.  Its mean remains $\mu$, so
$\delta_\mu\leq_{\rm cx}P_t^*\delta_\mu$; the semigroup law
and convexity preservation prove this monotonicity.  Hence the
smallest admissible $\sigma$, namely $L^2$, gives the strongest
envelope in this family.
\end{proof}

\begin{corollary}[Explicit convex-test bounds]
\label{thirteenth:gd:gamma-consequences}
Under Theorem~\ref{thirteenth:gd:heat-gradient-gamma},
\begin{align}
 \mathbb Ee^{tF(M_0+G)}
 &\leq(1-\eta t)^{-\alpha}
       \exp\!\left(\frac{z_0t}{1-\eta t}\right)
                  &&(0\leq t<1/\eta),
 \label{thirteenth:gd:noncentral-mgf}\\
 \mathbb Ee^{-\lambda F(M_0+G)}
 &\leq(1+\eta\lambda)^{-\alpha}
       \exp\!\left(-\frac{z_0\lambda}{1+\eta\lambda}\right)
                  &&(\lambda\geq0).
 \label{thirteenth:gd:noncentral-laplace}
\end{align}
Writing $\theta=\mu/\alpha$, the central comparison gives
\begin{equation}
 \mathbb EF(M_0+G)^p
       \leq\theta^p\frac{\Gamma(\alpha+p)}{\Gamma(\alpha)}
       \qquad(p\geq1\ \hbox{or}\ -\alpha<p<0),
 \label{thirteenth:gd:gamma-moments}
\end{equation}
with the inequality reversed for $0<p<1$.
It also gives
\[
 \mathbb E\!\left[F(M_0+G)\log\frac{F(M_0+G)}\mu\right]
       \leq\mu\bigl(\psi(\alpha+1)-\log\alpha\bigr),
\]
where $\psi=\Gamma'/\Gamma$ is the digamma function.
The envelope variance is
\[
 \operatorname{Var}F(M_0+G)
       \leq\eta(2\mu-k\sigma)
       \leq\frac{2\mu^2}{\delta k}.
\]
At $M_0=0$, the previously proved sharper variance estimate
$\operatorname{Var}F(G)\leq(2/\delta)L^2\mu$ remains in force.
\end{corollary}

\begin{proof}
Apply convex order to the displayed convex tests; for
$0<p<1$, apply it to $-x^p$.  Truncated convex approximations
justify the unbounded and negative-power tests.  The central
Gamma moments and entropy follow by differentiating its Gamma
integral.  Differentiating
\eqref{thirteenth:gd:noncentral-gamma-law} twice gives
$\operatorname{Var}Z=\alpha\eta^2+2z_0\eta
=\eta(2\mu-k\sigma)$.
\end{proof}

\subsection{All-row classes and the remaining frontier}

\begin{corollary}[Constant gradient length and orbital suprema]
\label{thirteenth:gd:equal-radius-orbits}
Let $N$ be a right-invariant seminorm with exact Euclidean
Lipschitz constant $L>0$.  If $|\nabla N|=L$ almost everywhere,
then Theorem~\ref{thirteenth:gd:heat-gradient-gamma} applies
with $\sigma=L^2$.

In particular, it applies in arbitrary row dimension to
\begin{equation}
 N(M)=\sup_{C\in\mathcal C}\|C^*M\|_*,
 \qquad \|C\|_F=L\quad(C\in\mathcal C),
 \label{thirteenth:gd:common-radius-nuclear-supremum}
\end{equation}
where $\mathcal C$ is any nonempty bounded family of matrices
of rank at most $k$.  Pad with zero columns when necessary.
This includes arbitrary suprema of row seminorms
$\|a^*M\|_2$ with a common coefficient length $\|a\|_2=L$,
and every single block $\|C^*M\|_*$ with
$\operatorname{rank}C\leq k$.
\end{corollary}

\begin{proof}
The previously proved distributional inequality
\eqref{tenth:gd:squared-norm-curvature} is
\[
 F\Delta F\geq(\delta k/2)|\nabla F|^2\,dM.
\]
Its proof includes the endpoint cases $\delta k=1,2$.
For constant gradient length, its absolutely continuous part
gives $\Delta F\geq2\delta kL^2$ almost everywhere off the
kernel.  The kernel has Lebesgue measure zero and the singular
Laplacian measure is nonnegative because $F$ is convex.
Thus \eqref{thirteenth:gd:heat-hypotheses} holds globally.

For \eqref{thirteenth:gd:common-radius-nuclear-supremum}, the
closure of the family is compact and retains Frobenius norm
$L$, so every supremum is attained.  At a differentiability
point of $N$, a maximizing nuclear block touches it from below
and therefore has the same unique gradient.  That block is
smooth at the point and its gradient length is $L$, by
\eqref{tenth:gd:nuclear-gradient}.  Hence
$|\nabla N|=L$ almost everywhere.
\end{proof}

\begin{corollary}[Every weighted nuclear seminorm]
\label{thirteenth:gd:all-weighted-nuclear}
Let $A$ be any nonzero real or complex matrix and
$N(M)=\|AM\|_*$.  Write
$\lambda_1\geq\lambda_2\geq\cdots\geq0$ for the eigenvalues
of $\Sigma=AA^*$ and put
\[
 L^2=\sum_{j=1}^{\min(k,\operatorname{rank}A)}\lambda_j.
\]
This is the exact Euclidean Lipschitz constant squared, and
\begin{equation}
 \Delta N^2\geq2\delta k\operatorname{Tr}\Sigma
                  \geq2\delta kL^2
 \label{thirteenth:gd:weighted-nuclear-trace-floor}
\end{equation}
in distributions.  Consequently the full arbitrary-mean
noncentral and central Gamma comparisons hold with
$\sigma=L^2$, for every rank of $A$ and every number of rows.
\end{corollary}

\begin{proof}
If $\operatorname{rank}A<k$, remove redundant rows and use
Lemma~\ref{tenth:gd:weighted-nuclear-laplacian}; the gradient
squared is $\operatorname{Tr}\Sigma$ and
$N\Delta N\geq(\delta k-1)\operatorname{Tr}\Sigma$.

Suppose $\operatorname{rank}A\geq k$.  At a full-column-rank
point of $AM$, let $s_1,\ldots,s_k>0$ be the singular values,
let $q_i$ be the diagonal entries of $\Sigma$ in the associated
left singular basis, and write
$Q=\sum_{i=1}^kq_i$, $R=\operatorname{Tr}\Sigma-Q$.
The same singular-coordinate Hessian calculation as in
Lemma~\ref{tenth:gd:weighted-nuclear-laplacian} gives
\begin{align}
 |\nabla N|^2&=Q,\notag\\
 \Delta N
 &=\sum_{i=1}^kq_i
       \left[\frac{\delta-1}{s_i}
           +\delta\sum_{j\ne i}\frac1{s_i+s_j}\right]
       +\delta R\sum_{i=1}^k\frac1{s_i}.
 \label{thirteenth:gd:full-column-weighted-laplacian}
\end{align}
The additional term comes from the left singular directions
orthogonal to the column space: each such real coordinate in
column $i$ has second derivative $1/s_i$.
Off-diagonal row-covariance contractions vanish by the
stabilizer symmetry of the singular form.
Since $N=\sum_i s_i$,
\[
 N\Delta N\geq(\delta k-1)Q+\delta kR,
\]
and hence
$\Delta N^2=2N\Delta N+2|\nabla N|^2
 \geq2\delta k\operatorname{Tr}\Sigma$.
The rank-deficient locus is Lebesgue null on the effective
matrix space, and the singular Laplacian measure is positive
by convexity.  This proves the distributional statement.

The variational formula for the nuclear norm gives
$L^2=\sup\operatorname{Tr}(V^*\Sigma V)$ over partial
isometries $V$ with at most $k$ orthonormal columns, which is
the displayed sum of the largest eigenvalues.  Equivalently,
this bound is attained by aligning the columns with those
eigenvectors.  Thus $|\nabla N|^2\leq L^2$ and the main theorem
applies.
\end{proof}

\begin{corollary}[Positive quadratic sums]
\label{thirteenth:gd:quadratic-sum-closure}
If $F_j=N_j^2$ satisfy
\eqref{thirteenth:gd:heat-hypotheses} with constants $\sigma_j$
and $a_j\geq0$, then the nonzero finite sum
$F=\sum_j a_jF_j$ satisfies the same hypotheses with
$\sigma=\sum_j a_j\sigma_j$.
It therefore has the full all-row convex-order comparison,
and its exact Lipschitz constant may be used for the sharper
noncentral envelope.

Every right-invariant quadratic seminorm is covered directly:
if $F(M)=\operatorname{Tr}(M^*AM)$ with $A\succeq0$, then
\[
 |\nabla F|^2\leq4\|A\|F,
 \qquad \Delta F=2\delta k\operatorname{Tr}A.
\]
\end{corollary}

\begin{proof}
Cauchy--Schwarz gives
$|\sum_j a_j\nabla F_j|^2
 \leq(\sum_j a_j\sigma_j)
       \sum_j a_j|\nabla F_j|^2/\sigma_j\leq4\sigma F$.
The distributional Laplacian bounds add.
The quadratic formulas follow by direct differentiation.
\end{proof}

\begin{corollary}[Suprema with a common Laplacian floor]
\label{thirteenth:gd:common-floor-suprema}
Suppose $F_j=N_j^2$ satisfy
\eqref{thirteenth:gd:heat-hypotheses} with the same constant
$\sigma$, and the family is nonempty.  Then
$F=\sup_jF_j$ satisfies those hypotheses as well.

In particular, for a bounded nonempty family of nonzero
matrices $A_j$, put
\[
 \sigma=\sup_j\sum_{\ell=1}^{\min(k,\operatorname{rank}A_j)}
                       \lambda_\ell(A_jA_j^*).
\]
If $\inf_j\operatorname{Tr}(A_jA_j^*)\geq\sigma$, then
$N(M)=\sup_j\|A_jM\|_*$ has the main theorem's
arbitrary-mean Gamma comparisons.
Likewise, the nonzero quadratic supremum
$F(M)=\sup_j\operatorname{Tr}(M^*H_jM)$ is covered whenever
$H_j\succeq0$ and
$\inf_j\operatorname{Tr}H_j\geq\sup_j\|H_j\|$.
\end{corollary}

\begin{proof}
The seminorm $\sup_jN_j$ is Lipschitz with constant at most
$\sqrt\sigma$, which proves the gradient condition.
Each function
$F_j-(\sigma/m)\|M\|^2$ is subharmonic.
Their locally bounded continuous supremum is subharmonic,
so $\Delta F\geq2\delta k\sigma$.
For completeness, the finite-maximum assertion follows by
mollification and the smooth log-sum-exp approximation, whose
Laplacian is the weighted average of the original Laplacians
plus a nonnegative gradient-variance term.  A general supremum
is a locally uniform limit of finite maxima, because the
common Lipschitz bound for $N_j$ permits finite-net
approximation on compact sets.  The distributional inequality
passes to that limit.
The two concrete assertions follow from
\eqref{thirteenth:gd:weighted-nuclear-trace-floor} and the
quadratic Laplacian formula, respectively.
\end{proof}

\begin{remark}[Common row covariance]
\label{thirteenth:gd:heat-covariance-pullback}
For a deterministic row map $A$, the theorem applies to
$N(A(M_0+G))$ whenever the pulled-back seminorm
$M\mapsto N(AM)$ satisfies
\eqref{thirteenth:gd:heat-hypotheses}.
For a supremum in
\eqref{thirteenth:gd:common-radius-nuclear-supremum}, the common
Frobenius norm must hold after pullback, for the matrices
$A^*C$.  For row maxima this is exactly the requirement of
equal row variances.  Arbitrary covariance does not preserve
that equality.  The earlier all-row matrix-superharmonicity
theorem retains its unrestricted covariance scope for its
different inverse-power conclusion.
If $A$ is singular, this translated pullback covers means in
the row-covariance support, namely means of the form $AM_0$.
For nonsingular $A$ every deterministic mean has that form.

For every weighted nuclear seminorm the mean-support restriction
can be removed, including at singular covariance.  Let
$\Sigma\succeq0$, let $B$ be any fixed row weight, and let $M$
be any deterministic mean.  Put
\[
 Y=\|B(M+\Sigma^{1/2}G)\|_*^2,\qquad
 \mu=\mathbb EY,\qquad
 \sigma=\sum_{j=1}^{\min(k,\operatorname{rank}(B\Sigma B^*))}
                  \lambda_j(B\Sigma B^*),
\]
with decreasing eigenvalues.  Then
$\mu\geq\|BM\|_*^2+k\sigma$, and the noncentral and central
comparisons in \eqref{thirteenth:gd:all-row-convex-order} hold
for $Y$, with shape $\alpha=\delta k/2$, scale
$\eta=2\sigma/\delta$, and initial mass $z_0=\mu-k\sigma$.

The case $B=0$ is immediate.  Otherwise set
$\Sigma_\varepsilon=\Sigma+\varepsilon I$ and
apply Corollary~\ref{thirteenth:gd:all-weighted-nuclear} to
$X\mapsto\|B\Sigma_\varepsilon^{1/2}X\|_*$ at the mean
$\Sigma_\varepsilon^{-1/2}M$.
Its exact squared Lipschitz constant $\sigma_\varepsilon$ is
the sum of the largest $k$ eigenvalues of
$B\Sigma_\varepsilon B^*$, with zero padding, and converges
to $\sigma$.  In the common Gaussian coupling,
$B(M+\Sigma_\varepsilon^{1/2}G)$ converges in squared-mean
Frobenius norm to $B(M+\Sigma^{1/2}G)$.
The nuclear norm is Lipschitz in Frobenius norm, so the squared
nuclear variables converge in $L^1$ and
$\mu_\varepsilon\to\mu$.
Their noncentral references also converge in $L^1$: with
independent centred real Gaussian
$\xi_1,\ldots,\xi_{\delta k}$ of variance
$1/\delta$, realize them as
\[
 Z_\varepsilon=
 \bigl(\sqrt{\mu_\varepsilon-k\sigma_\varepsilon}
             +\sqrt{\sigma_\varepsilon}\,\xi_1\bigr)^2
       +\sigma_\varepsilon
                      \sum_{j=2}^{\delta k}\xi_j^2.
\]
The central references converge by scaling one fixed Gamma
variable.  Passing each stop-loss inequality to the limit
therefore proves both convex-order comparisons.
If $\sigma=0$, then $B\Sigma^{1/2}=0$, so $Y=\|BM\|_*^2$
is deterministic; the noncentral reference is the same point
mass, and the central comparison follows from Jensen.
A zero-mean Gamma reference at scale zero is understood as
the point mass at zero.  This approximation removes the
support condition for weighted nuclear seminorms only;
the general-seminorm pullback statement above retains it.
\end{remark}

\begin{remark}[Sharpness and preserved stronger cases]
\label{thirteenth:gd:heat-sharpness-frontier}
For a unit row vector $a$ and
$N(M)=L\|a^*M\|_2$, the heat-gradient estimate is equality
at every point and time, while
$F(M_0+G)$ has exactly the noncentral law
\eqref{thirteenth:gd:noncentral-gamma-law} with
$\mu=F(M_0)+kL^2$ and $z_0=F(M_0)$.
Thus the entire noncentral envelope and its variance coefficient
are sharp at arbitrary mean.  At $M_0=0$,
$F(G)\sim\operatorname{Gamma}(\delta k/2,2L^2/\delta)$.
Consequently the heat subtraction coefficient $kL^2$ and the
mean-matched central shape $\delta k/2$ are sharp uniformly
over the class.  A larger shape with the same mean already
fails the variance comparison for this row example.

The stronger nuclear-norm chi parameter in
Theorem~\ref{thm:nuclear}, and the previously proved two-row
star comparisons, retain their full scope.  The present result
supplies all-row convex order for the displayed classes and a
noncentral heat envelope; it does not replace those stronger
specific comparators.  Every weighted nuclear norm is covered
by Corollary~\ref{thirteenth:gd:all-weighted-nuclear}, even
when its gradient length varies.  The unweighted nuclear norm
also belongs to the constant-gradient-length class.

The full arbitrary right-invariant seminorm target remains
open.  For example,
$F(M)=\max\{\|M_1\|^2,c\|M_2\|^2\}$ with $0<c<1$ has
Lipschitz constant $1$, but on the open region where the second
block is active its Laplacian is $2\delta kc<2\delta k$.
This is a failure of the sufficient Laplacian hypothesis; in
the complex case it belongs to the already proved two-row
star class.

The heat proof only uses $\Delta u_1\geq2\delta k\sigma$
at points where the proposed heat defect is negative.
For arbitrary unequal polar radii this heat-local implication,
and the proposed universal heat-gradient estimate itself, fail:
the asymptotic two-row example in
Proposition~\ref{thirteenth:gd:universal-heat-obstruction}
gives a negative defect of order $k$.
The full centred Gamma convex-order target consequently needs
an argument that does not impose this universal pointwise
heat-gradient estimate.
\end{remark}

\subsection{An exact obstruction to the universal heat-gradient extension}
\label{thirteenth:gd:heat-obstruction-section}

\begin{proposition}[The universal heat-gradient extension fails]
\label{thirteenth:gd:universal-heat-obstruction}
Fix $0<c<1$.  On $\mathbb F^{2\times k}$ let
\[
 N_k(M)^2=\max\{\|M_1\|_2^2,c\|M_2\|_2^2\},
\]
whose exact Euclidean Lipschitz constant is $1$.
Let $u(M)=\mathbb EN_k(M+G)^2$ and let $M_k$ have first row
zero and second-row squared norm $\lambda_k=k(1/c-1)$.
Then, as integer $k\to\infty$,
\begin{align}
 \frac1k\left(u(M_k)-\frac{|\nabla u(M_k)|^2}{4}-k\right)
       &\longrightarrow-\frac{c(1-c)}4<0,
 \label{thirteenth:gd:heat-obstruction-limit}\\
 \frac{\Delta u(M_k)}{2\delta k}
       &\longrightarrow\frac{1+c}{2}<1.
 \label{thirteenth:gd:heat-contact-obstruction}
\end{align}
Thus both the proposed universal heat-gradient inequality and
the proposed universal Laplacian floor at negative heat defect
fail.  In the complex case, the explicit values
$c=1/2$ and $k=2^{18}$ already give
\begin{equation}
 u(M_k)-\frac{|\nabla u(M_k)|^2}{4}-k
       <-\frac{54779}{2028}<0.
 \label{thirteenth:gd:finite-heat-obstruction}
\end{equation}
These seminorms belong to the previously proved complex two-row
star class.  The counterexample therefore concerns the
universal pointwise heat-gradient route, while that class's
centred Gamma comparison remains valid.
\end{proposition}

\begin{proof}
Write $A=\|G_1\|^2$ and
$B_\lambda=\|\sqrt\lambda e_1+G_2\|^2$, independently, and put
$v_k(\lambda)=\mathbb E\max(A,cB_\lambda)$.
At $\lambda=\lambda_k$, both competing variables have mean
$k$.  Their difference $D=cB_{\lambda_k}-A$ has variance
\[
 \mathbb ED^2=\frac{2k}{\delta}(1+2c-c^2).
\]
Consequently
\begin{equation}
 0\leq v_k(\lambda_k)-k
      =\tfrac12\mathbb E|D|
      \leq\tfrac12\sqrt{\frac{2k}{\delta}(1+2c-c^2)}.
 \label{thirteenth:gd:heat-obstruction-value}
\end{equation}

By rotation, the second-row mean may instead be taken to have
all $k$ entries equal to $\sqrt{1/c-1}$.
Then $D$ is a sum of independent identically distributed
centred variables with the positive finite variance displayed
above per summand.  The central limit theorem gives
$\mathbb P(D>0)\to1/2$.
Let $\xi$ be the real component of the first entry of $G_2$,
so $\mathbb E\xi^2=1/\delta$.  Differentiation under the
Gaussian integral is valid because the switching boundary has
probability zero and the local derivative is integrably
bounded.  It gives
\[
 v_k'(\lambda)
   =c\,\mathbb E\left[
       \left(1+\frac\xi{\sqrt\lambda}\right)
                        \mathbf1_{\{cB_\lambda>A\}}\right].
\]
Thus
\[
 \left|v_k'(\lambda)-c\mathbb P(cB_\lambda>A)\right|
       \leq\frac{c}{\sqrt{\delta\lambda}},
\]
and $v_k'(\lambda_k)\to c/2$.
The heat average is separately radial in each row; at the
displayed mean its first-row gradient is zero.  Hence
\[
 |\nabla u(M_k)|^2
       =4\lambda_k v_k'(\lambda_k)^2.
\]
Combine this with
\eqref{thirteenth:gd:heat-obstruction-value} to prove
\eqref{thirteenth:gd:heat-obstruction-limit}.
The heat self-similarity identity gives
\[
 \frac{\Delta u(M_k)}{2\delta}
       =v_k(\lambda_k)-\lambda_kv_k'(\lambda_k),
\]
which proves \eqref{thirteenth:gd:heat-contact-obstruction}.

For an entirely finite certificate, take the complex case
$c=1/2$, $\lambda=k$.  Direct Gaussian cumulants give
\[
 \mathbb ED^2=\frac{7k}4,\qquad
 \mathbb ED^4=\frac{147k^2+126k}{16}.
\]
For any centred random variable $D$ with finite fourth moment,
H\"older and Cauchy--Schwarz imply
\[
 \mathbb E|D|\geq
       \frac{(\mathbb ED^2)^{3/2}}{(\mathbb ED^4)^{1/2}},
 \qquad
 \mathbb P(D>0)\geq
       \frac{(\mathbb ED^2)^2}{4\mathbb ED^4}.
\]
Indeed $\mathbb ED_+=\mathbb E|D|/2$ and
$\mathbb ED_+\leq
\sqrt{\mathbb P(D>0)\mathbb ED^2}$.
It follows that
\[
 \mathbb P(D>0)\geq\frac{7k}{84k+72}\geq\frac1{13}
                         \qquad(k\geq11).
\]
Writing $r=\sqrt\lambda$, the derivative in the shifted
radial direction therefore satisfies
\[
 u_r=r\mathbb P(D>0)+\mathbb E[\xi\mathbf1_{\{D>0\}}]
          \geq\frac r{13}-1.
\]
For $k=2^{18}$, $r=512$, so $u_r\geq499/13$ and
\[
 u-k\leq128\sqrt7<\frac{1024}3.
\]
Therefore
\[
 u-\frac{|\nabla u|^2}{4}-k
    <\frac{1024}3-\frac{499^2}{4\cdot13^2}
     =-\frac{54779}{2028},
\]
proving the explicit counterexample.
\end{proof}

\section[Matrix superharmonicity]{Matrix superharmonicity for every right-invariant seminorm}
\label{tenth:gd:matrix-superharmonicity}

The following theorem has no row-rank restriction. It controls arbitrary
translations and common row covariances, and remains valid under
predictable choices of successive covariances. Matrix superharmonicity
is established terminology; the real matrix Laplacian criterion and its
statistical applications were developed by Matsuda and Strawderman
\cite{tenthMatsudaStrawderman}. Their Frobenius special case extends here
to every seminorm with the stated one-sided invariance.

Let $\mathbb F\in\{\mathbb R,\mathbb C\}$,
$\delta=\dim_{\mathbb R}\mathbb F$, and $n=\delta k>2$.
For $A\in\mathbb F^{m\times\ell}$ with columns $a_\nu$, put
\[
 \Delta_A f
 =\sum_{\nu=1}^{\ell}\sum_{j=1}^k
   \sum_{\eta\in\mathcal E_{\mathbb F}}
 D^2f[\eta a_\nu e_j^*,\eta a_\nu e_j^*],
 \qquad
 \Gamma_A(f)=\sum_{\nu,j,\eta}
       \bigl(Df[\eta a_\nu e_j^*]\bigr)^2,
\]
where $\mathcal E_{\mathbb R}=\{1\}$ and
$\mathcal E_{\mathbb C}=\{1,i\}$.

\begin{theorem}[All-row matrix superharmonicity]
\label{tenth:gd:all-row-superharmonicity}
Let $N$ be a finite continuous nonzero seminorm on
$\mathbb F^{m\times k}$, invariant under right multiplication by
$O(k)$ in the real case or $U(k)$ in the complex case. For every
$0<p\le\delta k-2$, the function $N^{-p}$, extended by $+\infty$ on
its kernel, is locally integrable and satisfies
\begin{equation}
 \Delta_A(N^{-p})\le0
 \quad\text{in distributions for every }A.
 \label{tenth:gd:matrix-distribution}
\end{equation}
If $Z$ has $k$ columns and independent standard real Gaussian or proper
complex Gaussian entries, respectively, then
\begin{equation}
 \boxed{\E N(M+AZ)^{-p}\le N(M)^{-p}}
 \label{tenth:gd:translated-supermean}
\end{equation}
for every $M$ and every rectangular $A$. Thus arbitrary means and
singular or nonsingular common row covariances are included.
The exponent $\delta k-2$ is sharp uniformly over this norm class.
\end{theorem}

For proper complex entries with density $\pi^{-1}e^{-|z|^2}$, the heat
generator is $\Delta_A/4$; for real entries of variance one it is
$\Delta_A/2$. In the complex case, define
\[
 (\mathcal Hf)_{ab}
 =\sum_{j=1}^k
 \frac{\partial^2f}{\partial\overline{M_{aj}}\,\partial M_{bj}}.
\]
Then $\Delta_Af=4\operatorname{Tr}(A^*(\mathcal Hf)A)$, so
\eqref{tenth:gd:matrix-distribution} is the Hermitian matrix inequality
$\mathcal H(N^{-p})\preceq0$.

\begin{lemma}[Weighted nuclear Laplacian]
\label{tenth:gd:weighted-nuclear-laplacian}
Let $C\in\mathbb F^{m\times r}$ have rank $r\le k$ and put
$\phi(M)=\|C^*M\|_*$. At a full-row-rank point of $C^*M$, let
$s_1,\ldots,s_r>0$ be its singular values and let $q_i$ be the diagonal
entries of $C^*AA^*C$ in its left singular basis. Then
\begin{align}
 \Gamma_A(\phi)&=\sum_iq_i,\label{tenth:gd:nuclear-gradient}\\
 \Delta_A\phi
 &=\sum_iq_i\left(
 \frac{\delta(k-r)+\delta-1}{s_i}
 +\delta\sum_{j\ne i}\frac1{s_i+s_j}\right),
 \label{tenth:gd:nuclear-laplacian}\\
 \phi\Delta_A\phi&\ge(\delta k-1)\Gamma_A(\phi).
 \label{tenth:gd:nuclear-curvature}
\end{align}
\end{lemma}

\begin{proof}
Reduce $C^*M$ to $[\operatorname{diag}(s_1,\ldots,s_r),0]$ by its
singular bases. The real Hilbert--Schmidt gradient of the nuclear norm
is $[I_r,0]$, which gives \eqref{tenth:gd:nuclear-gradient}.
The Hessian in a real diagonal direction is zero. In the complex case,
the imaginary diagonal direction has second derivative $1/s_i$.
Each real coordinate of an off-diagonal entry in the first $r$ columns
has second derivative $1/(s_i+s_j)$; this follows by differentiating
$\sqrt{(s_i+s_j)^2+t^2}$. Each real coordinate in an extra column has
second derivative $1/s_i$.

The contraction with the row covariance uses only its diagonal.
Indeed the row-index matrix obtained by summing the Hessian over column
directions commutes with every diagonal sign matrix, or every diagonal
unitary in the complex case: compensate the left action by the inverse
right action, which fixes the diagonal singular form. This proves
\eqref{tenth:gd:nuclear-laplacian}, including repeated positive singular
values by smoothness on the full-row-rank locus. Finally
$\phi/s_i\ge1$ and $\phi/(s_i+s_j)\ge1$. The coefficients are
nonnegative and sum to
$\delta(k-r)+\delta-1+\delta(r-1)=\delta k-1$, proving
\eqref{tenth:gd:nuclear-curvature}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tenth:gd:all-row-superharmonicity}]
First treat $\phi(M)=\|C^*M\|_*$ as in the lemma. At every
full-row-rank point,
\begin{align*}
 \Delta_A(\phi^{-p})
 &=p\phi^{-p-2}\{(p+1)\Gamma_A(\phi)-\phi\Delta_A\phi\}\\
 &\le p(p+2-\delta k)\phi^{-p-2}\Gamma_A(\phi)\le0.
\end{align*}
To pass through nonzero rank strata, use convexity of $\phi$.
Its distributional Hessian is a positive-semidefinite matrix of Radon
measures. On $\{\phi>0\}$, the measure chain rule for $g(s)=s^{-p}$ is
\[
 D^2(g\circ\phi)
 =g''(\phi)\nabla\phi\otimes\nabla\phi\,dM
   +g'(\phi)D^2\phi.
\]
This follows from the distributional product rule applied to
$D(g\circ\phi)=g'(\phi)D\phi$: the gradient of a convex function has
locally bounded variation, and $g'(\phi)$ is locally Lipschitz on this
open set. The absolutely continuous part has the preceding sign
almost everywhere, since the full-row-rank locus has full measure.
The singular part has the same sign because $g'<0$.

The bounded cap $u_L=\min(\phi^{-p},L)$ is superharmonic off the
kernel, as the minimum of two superharmonic functions, and is constant
near every point of the kernel. For positive-definite row covariance
this proves global superharmonicity. For semidefinite covariance
$\Sigma$, pass from $\Sigma+\varepsilon I$ to $\Sigma$ in the
distributional inequality. The kernel of $\phi$ has real codimension
$\delta rk$, while $p\le\delta k-2<\delta rk$, so
$\phi^{-p}$ is locally integrable. Hence $u_L\uparrow\phi^{-p}$ in
local $L^1$, proving its global distributional inequality.

For positive-definite row covariance, the supermean inequality follows
by writing a centered Gaussian as a positive mixture of uniform
spherical measures after a linear change of variables. Pass first
$L\uparrow\infty$ by monotone convergence. For semidefinite covariance,
couple the noise as $AZ+\sqrt\varepsilon G$ with an independent
full-dimensional Gaussian $G$; lower semicontinuity and Fatou's lemma
give \eqref{tenth:gd:translated-supermean} for $\phi^{-p}$.

For general $N$, let $\mathcal B$ be the polar of its unit ball under
the real Hilbert--Schmidt pairing. It is compact and right invariant.
Orbital duality gives
\[
 N(M)=\sup_{B\in\mathcal B}\sup_U
 \operatorname{Re}\operatorname{Tr}(B^*MU)
 =\sup_{B\in\mathcal B}\|B^*M\|_*.
\]
Every nonzero $B$ has rank at most $k$ and reduces to a full-column-rank
$C$ as above. Consequently
\[
 \E N(M+AZ)^{-p}
 \le\inf_{B\ne0}\E\|B^*(M+AZ)\|_*^{-p}
 \le\inf_{B\ne0}\|B^*M\|_*^{-p}=N(M)^{-p}.
\]
A fixed nonzero $B$ bounds $N^{-p}$ above by a locally integrable
nuclear inverse power, and $N^{-p}$ is lower semicontinuous.
The heat-supermean inequalities at every variance therefore imply
\eqref{tenth:gd:matrix-distribution}.

For sharpness choose $N(M)=\|a^*M\|_2$ and noise in that row direction.
The identity
$\Delta|x|^{-p}=p(p+2-n)|x|^{-p-2}$ in $\mathbb R^n\setminus\{0\}$
excludes $p>n-2$. Adding a vanishing multiple of the Frobenius norm
shows sharpness uniformly over ordinary norms as well.
\end{proof}

\begin{theorem}[Exact radial-profile criterion]
\label{tenth:gd:superharmonic-profiles}
Put $p_*=\delta k-2$. Let $g:(0,\infty)\to[0,\infty)$ be finite and
continuous, with canonical endpoint value $g(0)=\lim_{r\downarrow0}g(r)$,
and define $\psi(s)=g(s^{-1/p_*})$. The following are equivalent:
\begin{enumerate}
\item $\E g(N(M+AZ))\le g(N(M))$ for every seminorm in
Theorem~\ref{tenth:gd:all-row-superharmonicity} and every $M,A$;
\item $x\mapsto g(|x|)$ is nonnegative superharmonic on
$\mathbb R^{\delta k}$;
\item $\psi$ is concave and nondecreasing on $(0,\infty)$.
\end{enumerate}
Endpoint limits are used at zero and infinity.
\end{theorem}

\begin{proof}
For the third condition, apply Jensen's inequality to the nonnegative
supermean function $u=N^{-p_*}$:
\[
 \E\psi(u(M+AZ))
 \le\psi(\E u(M+AZ))\le\psi(u(M)).
\]
At a kernel point the right side is the largest endpoint value, so the
inequality is immediate. Nonnegative concavity gives at most linear
growth, which supplies local integrability. Choosing one Euclidean
row in the first condition gives the heat-supermean characterization
of radial superharmonicity. Finally, for smooth profiles and
$n=\delta k$,
\[
 g''(r)+\frac{n-1}{r}g'(r)
 =p_*^2r^{-2p_*-2}\psi''(r^{-p_*}).
\]
The same equivalence holds in distributions on compact annuli by the
change of variable $s=r^{-p_*}$. Thus radial superharmonicity is
concavity of $\psi$. Every nonnegative concave function on
$(0,\infty)$ is nondecreasing, since a negative secant slope would
eventually force negative values. The endpoint values follow from
lower semicontinuity and the supermean inequality.
\end{proof}

In particular, every $g(r)=(r^2+\varepsilon)^{-p/2}$ with
$0<p\le\delta k-2$ and $\varepsilon>0$ is admissible, since
\[
 \Delta(|x|^2+\varepsilon)^{-p/2}
 =p(|x|^2+\varepsilon)^{-p/2-2}
 \{(p+2-n)|x|^2-n\varepsilon\}\le0.
\]

\begin{corollary}[Predictable covariance and hitting probabilities]
\label{tenth:gd:adaptive-superharmonicity}
Assume the initial inverse power has finite expectation. For conditionally Gaussian increments
$M_{j+1}=M_j+A_jZ_{j+1}$ with arbitrary predictable $A_j$,
$N(M_j)^{-p}$ is a nonnegative supermartingale for
$0<p\le\delta k-2$. The same holds for a matrix local martingale
$dM_t=A_t\,dB_t$ with predictable locally square-integrable $A_t$ and
$k$ independent real or proper complex Brownian columns. The number
of ambient rows is fixed; the number of innovation rows and the rank
may vary. Without initial integrability, the conditional inequalities
remain valid with extended values.
If $N(M_0)>a>0$ almost surely, then, conditionally on the initial
sigma field $\mathcal F_0$, the first entrance time into $\{N\le a\}$ obeys
\begin{equation}
 \Prob(\tau_a<\infty\mid\mathcal F_0)
 \le\left(\frac a{N(M_0)}\right)^{\delta k-2}.
 \label{tenth:gd:matrix-hitting}
\end{equation}
The exponent and constant are sharp, already for one Euclidean row
under ordinary Brownian motion. For a finite lifetime, restrict the
event to entrance before that lifetime.
\end{corollary}

\begin{proof}
The discrete assertion is conditional
\eqref{tenth:gd:translated-supermean}. For continuous time, convolve
$N^{-p}$ with a full-dimensional Gaussian. Each smooth positive
convolution retains $\Delta_Au\le0$ for every $A$, so It\^o's formula
and localization give a nonnegative supermartingale. The convolutions
converge pointwise to $N^{-p}$, also at kernel points by homogeneity.
Conditional Fatou proves the claim. Optional stopping at
$\tau_a\wedge T$, followed by $T\to\infty$, gives
\eqref{tenth:gd:matrix-hitting}. The one-row Brownian hitting probability
is $(a/|x|)^{n-2}$.
\end{proof}

\begin{corollary}[All-norm matrix-risk shrinkage]
\label{tenth:gd:all-norm-matrix-risk}
In the complex case observe $X=M+\Sigma^{1/2}Z$ with
$\Sigma\succ0$ and $k\ge2$. For any right-$U(k)$-invariant seminorm
$N$, choose $0<p\le2k-2$, $\varepsilon>0$, and set
\[
 \pi(M)=(N(M)^2+\varepsilon)^{-p/2},\qquad
 m_\pi(X)=\E\pi(X+\Sigma^{1/2}Z').
\]
The generalized Bayes estimator
\[
 \widehat M(X)=X+\Sigma\partial_{\bar X}\log m_\pi(X)
\]
satisfies, for every mean $M$,
\begin{equation}
 \E_M[(\widehat M-M)(\widehat M-M)^*]\preceq k\Sigma.
 \label{tenth:gd:matrix-risk-bound}
\end{equation}
Thus it simultaneously controls every positive-semidefinite
row-weighted quadratic loss.
\end{corollary}

\begin{proof}
The radial-profile theorem gives $\mathcal H\pi\preceq0$ in
distributions; convolution gives $\mathcal Hm_\pi\preceq0$ pointwise.
Write $v=\partial_{\bar X}\log m_\pi$ and $h=\Sigma v$.
Complex Gaussian integration by parts gives
\[
 R(M,\widehat M)-k\Sigma
 =\E_M\left[
 2\Sigma\frac{\mathcal Hm_\pi}{m_\pi}\Sigma-hh^*\right]\preceq0.
\]
The regularized profile is bounded and positive. Its logarithmic
gradient is bounded by $pL/(2\sqrt\varepsilon)$, where $L$ is a
Lipschitz constant of $N$, and it has a polynomial lower bound.
Gaussian smoothing therefore gives integrable derivatives and
justifies the integration by parts. This is the matrix-superharmonic
risk argument of \cite{tenthMatsudaStrawderman}, here with the complex
normalization, arbitrary covariance, and the universal seminorm input.
\end{proof}

\begin{theorem}[Sharp variance in arbitrary row rank]
\label{tenth:gd:all-row-variance}
Let $\mathbb F\in\{\mathbb R,\mathbb C\}$,
$\delta=\dim_{\mathbb R}\mathbb F$, and $k\ge1$.
Let $N$ be a finite continuous right-$O(k)$-invariant or
right-$U(k)$-invariant seminorm, respectively, and let $G=AZ$ have
$k$ independent Gaussian columns with any common row covariance.
If $N(G)$ is nonzero with positive probability, then
\begin{equation}
 \boxed{\operatorname{Var}(N(G)^2)
 \le\frac{2}{\delta}L^2\E N(G)^2
 \le\frac{2}{\delta k}\bigl(\E N(G)^2\bigr)^2,}
 \label{tenth:gd:sharp-all-row-variance}
\end{equation}
where $L$ is the Euclidean Lipschitz constant of the pullback
$M\mapsto N(AM)$. In particular $\E N(G)^2\ge kL^2$.
The complex universal constant is $1/k$, and the real one is $2/k$.
Equality in the first bound holds exactly when the squared pullback
is $L^2\|PM\|_{\mathrm F}^2$ for a nonzero orthogonal row projection $P$.
Equality in the final universal bound holds exactly when the pullback
is a constant multiple of $\|a^*M\|_2$ for a nonzero row functional $a$.
\end{theorem}

\begin{proof}
Pull the covariance into the seminorm, relabel the resulting standard
Gaussian input as $G$, and set $F=N^2$.
A real coordinate has variance $v=1/\delta$. Since $F$ is even, its
first Gaussian chaos vanishes. The Hermite expansion therefore gives
\[
 \operatorname{Var}(F)\le\frac v2\E|\nabla F|^2
 \le2vL^2\E F,
\]
where the second step uses $|\nabla F|^2\le4L^2F$ almost everywhere.
The compact polar ball contains $B$ with
$\|B\|_{\mathrm F}=L$. Orbital duality yields
\[
 \E N(G)^2\ge\E\|B^*G\|_*^2
 \ge\E\|B^*G\|_{\mathrm F}^2=kL^2,
\]
proving both bounds.

Equality in the first bound forces equality in even Poincar\'e,
so the squared pullback is a quadratic form
$F(M)=\operatorname{Tr}(HMM^*)$ with $H\succeq0$.
Equality in $|\nabla F|^2\le4L^2F$ then gives
$H^2=L^2H$, hence $H=L^2P$ for an orthogonal projection $P$.
Every such nonzero projection attains the first bound.
Equality in $\E F\ge kL^2$ forces equality in both polar comparisons;
continuity then gives a single Euclidean row seminorm.

Equality in the final bound forces equality in the even Poincar\'e
inequality, so $F-\E F$ belongs to the second chaos. Homogeneity makes
$F$ a quadratic form, and right invariance makes it
$F(M)=\operatorname{Tr}(HMM^*)$ with $H\succeq0$.
Direct Gaussian moments give
\[
 \frac{\operatorname{Var}(F)}{(\E F)^2}
 =\frac{2}{\delta k}
   \frac{\operatorname{Tr}(H^2)}{(\operatorname{Tr}H)^2}.
\]
Equality therefore requires and is attained by rank-one $H$.
\end{proof}

The superharmonicity theorem also gives a moment-weighted energy
inequality. This is a distinct consequence from the preceding short
variance argument. Put $F=N^2$, $n=\delta k$, $a=n/2$, and
$v=1/\delta$. The measure inequality is
\begin{equation}
 F\Delta F\ge a|\nabla F|^2\,dM.
 \label{tenth:gd:squared-norm-curvature}
\end{equation}
For $n>2$, use Theorem~\ref{tenth:gd:all-row-superharmonicity} at
$p=n-2$. The absolutely continuous chain rule gives
$N\Delta N\ge(n-1)|\nabla N|^2$ almost everywhere off the kernel.
It follows that
$F\Delta F\ge(n/2)|\nabla F|^2$ in the absolutely continuous part.
The singular part of $\Delta F$ is positive because $F$ is convex;
multiplication by $F\ge0$ preserves its sign.

For $n=2$, each nuclear building block obeys
$\phi\Delta\phi\ge|\nabla\phi|^2$. The distributional Laplacian of
$\tfrac12\log(\phi^2+\varepsilon)$ is nonnegative: its absolutely
continuous contribution is at least
$2\varepsilon|\nabla\phi|^2/(\phi^2+\varepsilon)^2$, and the multiplier
of the singular Hessian measure is nonnegative. Letting
$\varepsilon\downarrow0$ gives subharmonic $\log\phi$.
Their locally bounded-above supremum is the upper-semicontinuous
function $\log N$, so $\log N$ is subharmonic. Its absolutely
continuous chain rule proves the same inequality. For $n=1$, convexity
of $N$ directly gives $N\Delta N\ge0$, which proves
\eqref{tenth:gd:squared-norm-curvature} with $a=1/2$.

Homogeneity gives $M\cdot\nabla F=2F$.
Gaussian integration by parts in the measure
identity $\operatorname{div}(F\nabla F)=F\Delta F+|\nabla F|^2dM$
therefore gives
\[
 \int F\Delta F\,d\gamma_v
 =\frac2v\E F^2-\E|\nabla F|^2.
\]
For a direct justification, insert a radial compactly supported cutoff;
quadratic growth of $F$, linear growth of its gradient, and polynomial
growth of its Hessian measure let Gaussian tails remove the cutoff.
Hence \eqref{tenth:gd:squared-norm-curvature} implies
\[
 \E|\nabla F|^2\le\frac{2}{v(a+1)}\E F^2.
\]
Together with even Poincar\'e this also recovers the universal variance
bound. More generally, for every $q>\max\{0,1-a\}$,
\begin{equation}
 \E[F^{q-2}|\nabla F|^2]
 \le\frac{2}{v(a+q-1)}\E F^q.
 \label{tenth:gd:weighted-energy}
\end{equation}
To justify possible singular weights, use $F_\varepsilon=F+\varepsilon$.
Convexity gives $\Delta F\ge0$, so
$F_\varepsilon\Delta F\ge a|\nabla F|^2$.
Integrating $\operatorname{div}(F_\varepsilon^{q-1}\nabla F)$ against
the Gaussian yields
\[
 (a+q-1)\E[F_\varepsilon^{q-2}|\nabla F|^2]
 \le\frac2v\E[F F_\varepsilon^{q-1}].
\]
Let $\varepsilon\downarrow0$. Gaussian polynomial bounds handle
$q\ge2$; monotone convergence handles the left side for $q<2$ and
also proves its finiteness. This establishes
\eqref{tenth:gd:weighted-energy} throughout the stated range.
An even spectral gap alone cannot turn this energy estimate into an
arbitrary mixed covariance comparison.

Theorem~\ref{tenth:gd:all-row-superharmonicity} supplies a different
form of control from the all-row $\Gamma(k,1)$ star-order target.
A further quantile comparison requires additional structure beyond
this scalar Laplacian bound.


\subsection{The variance bound does not extend to its gamma envelope}
\label{tenth:gd:gamma-envelope-boundary}

The sharp Lipschitz variance bound does not extend to a gamma
convex-order comparison with the same mean and scale. The obstruction
already occurs for finite maxima of rank-one quadratic forms and for
right-unitarily invariant two-row norms.

\begin{theorem}[Obstruction to the mean/Lipschitz gamma envelope]
\label{tenth:gd:gamma-envelope-obstruction}
Let $G$ have independent real Gaussian coordinates of variance $v$,
let $N$ have Euclidean Lipschitz constant $L$, and put
$\mu=\E N(G)^2$. In general,
\[
 N(G)^2\not\preceq_{\rm cx}
 \Gamma\!\left(\frac{\mu}{2vL^2},2vL^2\right),
\]
where the second gamma parameter is scale. This failure holds for
ordinary planar norms, and for right-$U(k)$-invariant two-row complex
matrix norms for every $k\ge1$.
\end{theorem}

\begin{proof}
For $0<\alpha<\pi/2$ define the planar norm
\[
 N_\alpha(x,y)=\sup_{|t|\le\alpha}|x\cos t+y\sin t|.
\]
Its Lipschitz constant is one. In the first quadrant, with
$(x,y)=r(\cos\theta,\sin\theta)$,
\[
 N_\alpha(x,y)=
 \begin{cases}
 r,&0\le\theta\le\alpha,\\
 r\cos(\theta-\alpha),&\alpha<\theta\le\pi/2.
 \end{cases}
\]
For standard real $G$, the folded angle is uniform on $[0,\pi/2]$
and independent of $R^2=\|G\|_2^2\sim\Gamma(1,2)$. Therefore
\[
 \mu=1+\frac{2\alpha}{\pi}+\frac{\sin(2\alpha)}\pi<2.
\]
On an angular event of probability $\rho=2\alpha/\pi$, the squared
norm equals $R^2$. Its stop-loss transform consequently satisfies
\begin{equation}
 \E(N_\alpha(G)^2-s)_+\ge2\rho e^{-s/2}.
 \label{tenth:gd:cone-stop-loss}
\end{equation}
The proposed gamma comparator has shape $a=\mu/2<1$ and scale two.
For $Y\sim\Gamma(a,2)$ its density gives the exact bound
\begin{equation}
 \E(Y-s)_+
 \le\frac{2}{\Gamma(a)}(s/2)^{a-1}e^{-s/2},
 \qquad 0<a<1.
 \label{tenth:gd:gamma-stop-loss-bound}
\end{equation}
Indeed, replace $t^{a-1}$ by $s^{a-1}$ in the integral of
$(t-s)t^{a-1}e^{-t/2}/(2^a\Gamma(a))$ over $t\ge s$.
The right side is eventually smaller than
\eqref{tenth:gd:cone-stop-loss}, disproving convex order.

There is an exact finite threshold. Take $\alpha=\pi/10$, so
$\rho=1/5$ and
\[
 a=\frac35+\frac{\sin(\pi/5)}{2\pi}<\frac7{10}.
\]
Also $\Gamma(a)=\E E^{a-1}\ge1$ for a unit exponential $E$, by
convex Jensen. At $s=512$, equation
\eqref{tenth:gd:gamma-stop-loss-bound} is strictly less than
\[
 2\,256^{-3/10}e^{-256}<\frac25e^{-256},
\]
since $2^{12/5}>5$, equivalently $4096>3125$.
Equation~\eqref{tenth:gd:cone-stop-loss} is at least
$(2/5)e^{-256}$ at that same threshold.

For the complex matrix version, write $r_1,r_2$ for the rows of
$M\in\mathbb C^{2\times k}$ and put
\[
 N_\alpha(M)=\sup_{0\le\theta\le\alpha}
 \{\cos\theta\,\|r_1\|_2+\sin\theta\,\|r_2\|_2\}.
\]
This is a right-$U(k)$-invariant norm with $L=1$. It is at most the
Frobenius norm, equals it when
$\|r_2\|_2\le\|r_1\|_2\tan\alpha$, and is strictly smaller on the
complementary open region. For a standard proper complex Gaussian
matrix,
\[
 S=\|G\|_{\mathrm F}^2\sim\Gamma(2k,1),\qquad
 U=\frac{\|r_2\|_2^2}{S}\sim\operatorname{Beta}(k,k),
\]
independently. If $\rho=\Prob(U\le\sin^2\alpha)>0$ and
$F=N_\alpha(G)^2$, then $F=S$ on this angular event and
$k<\mu=\E F<2k$. The proposed comparator is $\Gamma(\mu,1)$.
For every $b>0$,
\[
 \E(\Gamma(b,1)-s)_+
 \sim\frac{s^{b-1}e^{-s}}{\Gamma(b)}.
\]
To verify the asymptotic, substitute $t=s+u$ in the stop-loss integral
and use dominated convergence on
$\int_0^\infty u(1+u/s)^{b-1}e^{-u}\,du$.
Consequently
\[
 \frac{\E(F-s)_+}{\E(\Gamma(\mu,1)-s)_+}
 \ge(1+o(1))\rho\frac{\Gamma(\mu)}{\Gamma(2k)}
 s^{2k-\mu}\longrightarrow\infty.
\]
This proves the matrix assertion.
\end{proof}

\begin{theorem}[A finite quadratic certificate]
\label{tenth:gd:finite-gamma-obstruction}
For standard real $G\in\mathbb R^2$, define
\[
 \widetilde N(x,y)
 =\max_{-32\le j\le32}
 \left|x\cos\frac{j\pi}{320}
       +y\sin\frac{j\pi}{320}\right|,
 \qquad \widetilde\mu=\E\widetilde N(G)^2.
\]
This norm has $L=1$. If
$\widetilde Y\sim\Gamma(\widetilde\mu/2,2)$, then
\begin{equation}
 \E(\widetilde N(G)^2-512)_+
 -\E(\widetilde Y-512)_+
 >\frac{37}{3250}e^{-256}>0.
 \label{tenth:gd:finite-gamma-gap}
\end{equation}
Thus the failure already holds for a maximum of 65 rank-one
positive-semidefinite quadratic forms.
\end{theorem}

\begin{proof}
Since $\widetilde N\le N_{\pi/10}$,
$1/2<\widetilde\mu/2<7/10$. On the angular event used above, a grid
direction is within $u=\pi/640$ of the radial direction. Thus, with
$c=\cos u$,
\[
 \E(\widetilde N(G)^2-512)_+
 \ge\frac25c^2e^{-256/c^2}
 =\frac25e^{-256}c^2e^{-256\tan^2u}.
\]
The bounds $\pi<16/5$ and $u<1/200$ imply
\[
 c^2>\frac{39999}{40000},\qquad
 \tan^2u<\frac1{39999},\qquad
 256\tan^2u<\frac1{150}.
\]
Therefore
\[
 c^2e^{-256\tan^2u}
 >\frac{39999}{40000}\frac{149}{150}>\frac{99}{100},
\]
so the first stop loss is greater than $(99/250)e^{-256}$.
Equation~\eqref{tenth:gd:gamma-stop-loss-bound} bounds the second by
\[
 2\,256^{-3/10}e^{-256}<\frac5{13}e^{-256},
\]
because $2^{12/5}>26/5$, equivalently $4096\cdot3125>26^5$.
Subtracting gives \eqref{tenth:gd:finite-gamma-gap}.
The exact mean, obtained by integrating the nearest-grid cells, is
\[
 \widetilde\mu
 =1+\frac{64}{\pi}\sin\frac\pi{320}
   +\frac{\sin(\pi/5)}\pi.
\]
\end{proof}

\begin{proposition}[Failure of the mixed power-Poincar\'e bridge]
\label{tenth:gd:mixed-poincare-obstruction}
The inequality
\begin{equation}
 \operatorname{Cov}(F,F^{q-1})
 \le\frac{v(q-1)}2\E[F^{q-2}|\nabla F|^2],\qquad q\ge2,
 \label{tenth:gd:false-mixed-poincare}
\end{equation}
fails for squared norms under Gaussian measure, including the
right-$U(k)$-invariant two-row class for every $k$.
\end{proposition}

\begin{proof}
For two-homogeneous $F$, Gaussian integration by parts shows that
\eqref{tenth:gd:false-mixed-poincare} is equivalent to
\[
 \E[F^{q-1}\Delta F]\le\E[F^{q-1}]\E[\Delta F].
\]
The distributional Laplacian includes its positive singular measure.
Take $F=N_{\pi/10}^2$ in the planar example. Its absolutely continuous
Laplacian is four on the Euclidean cone and two elsewhere, and the
additional measure on the vertical axis is positive. Write
$F(R\omega)=R^2f(\omega)$ and $m_r=\E_\omega f^r$.
Then
\[
 m_r\le\frac15+\frac{\binom{2r}{r}}{4^r}
 \le\frac15+\frac1{\sqrt{r+1}}.
\]
The central-binomial bound follows by induction from
$(2r+1)^2(r+2)<4(r+1)^3$. At $q=16$,
$m_{15}<9/20$, and hence
\[
 \frac{\E[F^{15}\Delta F]}{\E F^{15}}
 \ge2+\frac{2/5}{m_{15}}>
 \frac{26}{9}>\frac{14}{5}>2\mu=\E\Delta F.
\]
This is an explicit failure of the mixed inequality.

For the two-row complex norm in
Theorem~\ref{tenth:gd:gamma-envelope-obstruction},
$\Delta F=8k$ on the Frobenius cone while $\E\Delta F=4\mu<8k$.
The angular factor $f=F/\|G\|_{\mathrm F}^2$ is at most one and
equals one on angular mass $\rho>0$, so $\E_\omega f^{q-1}\to\rho$.
Positivity of the Hessian measure gives
\[
 \liminf_{q\to\infty}
 \frac{\E[F^{q-1}\Delta F]}{\E F^{q-1}}
 \ge8k>\E\Delta F.
\]
Thus the proposed mixed bound fails in that class as well.
\end{proof}

These examples preserve the proved variance and matrix-superharmonic
theorems. They exclude a conditional Stein-kernel estimate
$\tau_F(s)\le2vL^2s$, because such an estimate would imply the false
gamma envelope. The weaker bound $\tau_F(s)\le(\mu/k)s$ remains open
for the complex right-$U(k)$-invariant class. Its reference law
$\Gamma(k,\mu/k)$ has a different scale; the all-row star-order
target is therefore unaffected by these counterexamples.

\section[Multilinear maps and hypercontractivity]{Strong hypercontractivity and multilinear Gaussian maps}
\label{ninth:gd:hypercontractivity-section}

For $p>0$, write $\|V\|_p=(\E|V|^p)^{1/p}$, allowing an infinite
value. A function is quasiconvex if its sublevel sets are convex.
The set comparison has a functional consequence that requires no
differentiability.

\begin{theorem}[Strong hypercontractivity]
\label{ninth:gd:strong-hypercontractivity}
Let $Z$ be a centered proper complex Gaussian variable, with arbitrary
covariance, in a finite-dimensional space or a separable complex Banach
space. If $f\ge0$ is measurable and has closed convex circled sublevel
sets, then
\begin{equation}
 \|f(rZ)\|_q\le\|f(Z)\|_p,\qquad
 0<p\le q<\infty,\quad 0<r\le\sqrt{p/q}.
 \label{ninth:gd:strong-hc}
\end{equation}
The scale $\sqrt{p/q}$ is optimal, including within the class of
continuous convex phase-invariant functions.
\end{theorem}

\begin{proof}
Set $h=f^p$, $\alpha=q/p$ and first take $r=\alpha^{-1/2}$.
For $u\ge0$, apply Theorem~\ref{eighth:gd:full-complex-s} to the
sublevel set $\{h\le u\}$:
\[
 \Prob(h(rZ)>u)^{1/\alpha}\le\Prob(h(Z)>u).
\]
Minkowski's integral inequality and the layer-cake formula give
\[
 \|h(rZ)\|_\alpha
 \le\int_0^\infty\|\mathbf1_{\{h(rZ)>u\}}\|_\alpha\,du
 \le\int_0^\infty\Prob(h(Z)>u)\,du=\E h(Z).
\]
Taking $p$th roots proves the assertion at the endpoint scale.
Convex circled sublevels are star-shaped about zero, so decreasing $r$
can only decrease $f(rz)$. Truncation proves the assertion with infinite
expectations. Empty and whole-space sublevels cause no exception.

A cylindrical complement indicator has equality at the endpoint scale.
For a continuous convex example, take
$f(z)=\exp(a|z|^2)$ on one standard proper Gaussian scalar. If
$r^2>p/q$, choose $(qr^2)^{-1}\le a<p^{-1}$. Then $f\in L^p$ but
$f(r\,\cdot)\notin L^q$.
\end{proof}

The same argument works for any family of star-shaped sets satisfying
an $S$-comparison with exponent $\kappa>0$, with scale
$(p/q)^{1/\kappa}$. Conversely, testing the functional inequality on
complement indicators recovers the set comparison.
It also works when $f^p$ is a positive integral of such indicators.

Strong hypercontractivity at the scale $\sqrt{p/q}$ is classical for
holomorphic and log-subharmonic functions; see
\cite{ninthGKL10,ninthGKL15}. The present hypotheses concern a different
function class. For example, $(|z|-1)_+$ is convex and phase invariant,
whereas
\[
 \Delta\log(|z|-1)=-\frac1{|z|(|z|-1)^2}<0\qquad(|z|>1).
\]
Thus this example is not covered by log-subharmonicity.

\begin{corollary}
\label{ninth:gd:hc-entropy-minimum}
Let $D f(z)=\left.\frac{d}{ds}f(e^sz)\right|_{s=0}$.
Under dominated differentiability of \eqref{ninth:gd:strong-hc} at
$q=p$, one has
\begin{equation}
 \Ent(f(Z)^p)\le\frac12\E D(f^p)(Z).
 \label{ninth:gd:hc-entropy}
\end{equation}
For a standard Gaussian in $\C^n$, integration by parts gives the
equivalent right side $\E[f(Z)^p(|Z|^2-n)]$.
For independent copies $Z_1,\ldots,Z_m$ of $Z$, without any
differentiability assumption,
\begin{equation}
 f\left(\frac1m\sum_{j=1}^m Z_j\right)
 \preceq_{\rm st}\min_{1\le j\le m}f(Z_j).
 \label{ninth:gd:averaging-minimum}
\end{equation}
\end{corollary}

\begin{proof}
Differentiate the logarithm of \eqref{ninth:gd:strong-hc} at $q=p$.
For instance, this is justified for positive $C^1$ functions when the
power, logarithmic and Euler-derivative integrands are dominated in a
neighborhood of $p$. In finite dimensions the Gaussian score identity
is $\E Dg=2\E[g(|Z|^2-n)]$.
For the second assertion, the average has the law $Z/\sqrt m$.
The set comparison at each sublevel bounds its upper tail by
$\Prob(f(Z)>u)^m$. This is stochastic order between the displayed
distributions.
\end{proof}

\begin{theorem}[Independent blocks]
\label{ninth:gd:separate-sections}
Let $Z_1,\ldots,Z_k$ be independent centered proper complex Gaussian
variables. Suppose $f\ge0$ is measurable and every section in one
variable, with the other variables fixed, has closed convex circled
sublevel sets. Then
\begin{equation}
 \|f(r_1Z_1,\ldots,r_kZ_k)\|_q
 \le\|f(Z_1,\ldots,Z_k)\|_p,\qquad
 0<p\le q,\quad 0<r_j\le\sqrt{p/q}.
 \label{ninth:gd:separate-hc}
\end{equation}
In particular, a measurable set $K$ with closed convex circled sections
in each block satisfies
\begin{equation}
 \Prob((Z_1,\ldots,Z_k)\notin tK)
 \le\Prob((Z_1,\ldots,Z_k)\notin K)^{t^2}\quad(t\ge1),
 \label{ninth:gd:separate-s}
\end{equation}
with the reverse inequality for $0<t\le1$. Joint convexity of $K$ is
unnecessary.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{ninth:gd:strong-hypercontractivity} in each block
and interchange mixed means by
\begin{equation}
 \big\|\|g(X,Y)\|_{p,X}\big\|_{q,Y}
 \le\big\|\|g(X,Y)\|_{q,Y}\big\|_{p,X}.
 \label{ninth:gd:mixed-means}
\end{equation}
This is Minkowski with exponent $q/p\ge1$ applied to $g^p$, so it also
holds when $p<1$. Fixing or dilating other blocks preserves the section
hypotheses. Induction and truncation prove
\eqref{ninth:gd:separate-hc}. Apply it to $\mathbf1_{K^c}$ for
\eqref{ninth:gd:separate-s}. Applying the latter to $tK$ at scale $1/t$
gives the contraction statement.
\end{proof}

\begin{theorem}[Multilinear Gaussian maps]
\label{ninth:gd:multilinear}
Let $T:E_1\times\cdots\times E_k\to B$ be a continuous complex
multilinear map between separable complex Banach spaces, and let $Z_j$
be independent centered proper Gaussian variables in $E_j$.
Suppose $T$ is nonzero on the product of their Gaussian supports, and
put $R=\|T(Z_1,\ldots,Z_k)\|_B$. Then $R>0$ almost surely and
\begin{equation}
 \Prob(R>tu)\le\Prob(R>u)^{t^{2/k}}\quad(t\ge1,\ u>0),
 \label{ninth:gd:multilinear-tail}
\end{equation}
with the reverse inequality for $0<t\le1$. The exponent $2/k$ is
optimal uniformly over these maps.

For $p>-2$, set
\[
 a_p=\Gamma(1+p/2)^{1/p}\quad(p\ne0),\qquad
 a_0=e^{-\gamma_{\!E}/2},
\]
where $\gamma_{\!E}$ is Euler's constant. Write
$\|R\|_p=(\E R^p)^{1/p}$ also for $p<0$, and
$\|R\|_0=\exp(\E\log R)$. For every $-2<p<q<\infty$,
\begin{equation}
 \frac{\|R\|_q}{a_q^k}\le\frac{\|R\|_p}{a_p^k}.
 \label{ninth:gd:multilinear-moments}
\end{equation}
All displayed moments and the logarithmic mean exist. Every constant
in \eqref{ninth:gd:multilinear-moments} is attained by a scalar multiple
of $\prod_{j=1}^k|G_j|$ for independent standard proper Gaussian
scalars $G_j$.

For $p>-2$, $p\ne0$, put
$c_p=(\E R^p/\Gamma(1+p/2)^k)^{1/p}$ and
$V=\prod_{j=1}^k|G_j|$ for independent standard proper Gaussian scalars.
Then
\begin{align}
 R^p&\cx(c_pV)^p,\qquad
 \frac{R^2}{\E R^2}\cx\prod_{j=1}^k E_j,
 \quad E_j\stackrel{\rm iid}{\sim}\operatorname{Exp}(1),
 \label{ninth:gd:multilinear-convex}\\
 \log R-\E\log R&\cx\log V-\E\log V,
 \qquad \Var(\log R)\le \frac{k\pi^2}{24}.
 \label{gd:log-order}
\end{align}
Equality for one strictly convex test with finite reference expectation
in either comparison, or for one pair of distinct moment orders in
\eqref{ninth:gd:multilinear-moments}, holds if and only if on the
product of the Gaussian supports
\begin{equation}
 T(z_1,\ldots,z_k)=b\,\ell_1(z_1)\cdots\ell_k(z_k)
 \label{gd:rank-one}
\end{equation}
for a fixed nonzero vector $b$ and nonzero continuous complex linear
functionals $\ell_j$ on those supports.
\end{theorem}

\begin{proof}
Every frozen section of $R$ is a complex seminorm. Its sublevels
therefore meet Theorem~\ref{ninth:gd:separate-sections}. Joint
homogeneity has degree $k$, so \eqref{ninth:gd:separate-s} gives
\eqref{ninth:gd:multilinear-tail}.
For $V=\prod|G_j|$,
\[
 e^{-kx^{2/k}}\le\Prob(V>x)
 \le\Prob\left(\sum_{j=1}^k|G_j|^2>kx^{2/k}\right).
\]
The upper sum has the $\operatorname{Gamma}(k,1)$ law. Consequently
$-\log\Prob(V>x)\sim kx^{2/k}$, which excludes every larger exponent.

\smallskip\noindent\textit{Integrability.}
Positive moments follow from continuity of $T$ and Gaussian norm
moments. Write $X=Z_1$ and $Y=(Z_2,\ldots,Z_k)$. For $-2<p<0$ use
Corollary~\ref{eighth:gd:universal-norm-orders} conditionally at orders
$p$ and $2$. The function
\[
 H_2(y)=\left(\E_X\|T(X,y)\|_B^2\right)^{1/2}
\]
is the norm of a continuous multilinear map into $L^2(X;B)$.
It is nonzero somewhere on the remaining supports since a nonzero
first-block section is nonzero on an open set of positive probability.
Starting with the one-block corollary, induction gives $H_2(Y)>0$
almost surely, and hence $R>0$ almost surely. Moreover
\[
 \E R^p\le\Gamma(1+p/2)\E H_2(Y)^p
          \le\Gamma(1+p/2)^k(\E R^2)^{p/2}<\infty.
\]
A positive and a negative moment ensure that $\log R$ has moments of
every finite order.

\smallskip\noindent\textit{Normalized powers.}
Write $W(x,y)=\|T(x,y)\|^p$, $\mu=\E W(X,Y)$,
$a(x)=\E_Y W(x,Y)$ and $H(y)=\E_X W(X,y)$.
Both conditional means are finite and positive almost surely.
Let $V_j=|G_j|^p/\Gamma(1+p/2)$ with all $G_j$ independent of the
inputs. By the one-block comparison,
\begin{equation}
 \frac{W(X,Y)}{\mu}\cx V_1\frac{H(Y)}{\mu}.
 \label{gd:first-section}
\end{equation}
The relevant averaging measure on $x$ is the probability law
$d\rho(x)=a(x)\,d\Prob_X(x)/\mu$. Indeed,
\begin{equation}
 \frac{H(y)}{\mu}=\int\frac{W(x,y)}{a(x)}\,d\rho(x).
 \label{gd:section-mixture}
\end{equation}
For almost every fixed $x$, the map $T(x,\cdot)$ is nonzero on
the remaining supports. For every convex $\phi$, Jensen's inequality
and induction on the number of blocks give
\begin{equation}
 \E\phi\!\left(\frac{H(Y)}{\mu}\right)
 \le\int\E_Y\phi\!\left(\frac{W(x,Y)}{a(x)}\right)d\rho(x)
 \le\E\phi\!\left(\prod_{j=2}^k V_j\right).
 \label{gd:section-jensen}
\end{equation}
An affine minorant may be subtracted throughout, so the inequalities
allow infinite upper expectations. Multiplication by the independent
positive $V_1$ preserves convex order. Combining the last display with
\eqref{gd:first-section} proves \eqref{ninth:gd:multilinear-convex}.
The normalization in \eqref{gd:section-mixture} is useful precisely
when taking a conditional $p$th mean need not give a norm.

\smallskip\noindent\textit{Logarithms and moments.}
Write $L(x,y)=\log\|T(x,y)\|$, $h(y)=\E_X L(X,y)$ and
$U_j=\log|G_j|-\E\log|G_j|$. The one-block logarithmic comparison gives
\[
 L(X,Y)-\E L\cx U_1+h(Y)-\E L.
\]
Since $h(y)-\E L=\E_X[L(X,y)-\E_Y L(X,Y)]$,
Jensen's inequality with the original law of $X$ and induction give
$h(Y)-\E L\cx\sum_{j=2}^k U_j$. Adding $U_1$ proves the logarithmic
order. As $|G_j|^2$ is unit exponential,
$\Var(U_j)=(\log\Gamma)''(1)/4=\pi^2/24$.

For $p<q$ both nonzero, apply the power $u\mapsto u^{q/p}$ to the
mean-normalized comparison at $p$. When $p<q<0$ this power is concave
and $1/q<0$. In both other cases it is convex and $q>0$.
This yields \eqref{ninth:gd:multilinear-moments}. When one order is
zero use the strictly convex function $e^{su}$ in the centered
logarithmic comparison, with $s$ the nonzero order.

\smallskip\noindent\textit{Equality.}
In convex order, equality for a strictly convex test with finite
expectation forces equality in law. Indeed the integrated upper tails
are ordered and continuous, and their difference integrates to zero
against the distributional second derivative of the test, which
charges every open subinterval of its domain. Hence the integrated
tails agree and determine the law. This argument applies on
$(0,\infty)$ for the power comparisons and on $\R$ for logarithms.
The preceding moment argument reduces equality of moment ratios to
this same criterion, using the negative of the concave power when
$p<q<0$.

For a single nonzero seminorm, equality thus forces a scaled Rayleigh
distribution. Its quotient by the kernel on the support must have
complex dimension one. Otherwise two linearly independent bounded linear
functionals on the normed quotient give a nondegenerate Gaussian
pair, each modulus bounded by the seminorm after normalization.
The probability of a ball of radius $r$ would then be $O(r^4)$ as
$r\downarrow0$, whereas the Rayleigh probability is of order $r^2$.
This argument applies also to infinite-dimensional supports.

Suppose now $k\ge2$. Equality forces equality in the conditional
one-block comparison for almost every $y$, since the conditional
deficit is nonnegative. It also forces equality in Jensen's step
\eqref{gd:section-jensen}, with test $u\mapsto\E\phi(V_1u)$.
Equivalently one can condition on each value of $V_1>0$ and use the
strict convexity of $u\mapsto\phi(V_1u)$. Thus
$W(x,y)/a(x)=H(y)/\mu$ almost everywhere. For the logarithmic
comparison the same argument uses translations by $U_1$ and gives
$L(x,y)=\E_Y L(x,Y)+h(y)-\E L$ almost everywhere.

In either case $\|T(x,y)\|$ factors almost everywhere into a function
of $x$ and one of $y$. The resulting identity
\[
 \|T(x,y)\|\,\|T(x',y')\|=\|T(x,y')\|\,\|T(x',y)\|
\]
holds everywhere on the product supports by continuity. Choose $y'$
giving a nonzero one-dimensional quotient and $x'$ with
$T(x',y')\ne0$. The identity shows that all first-block sections
vanish on the same hyperplane $\ker\ell_1$. Repeating the argument
with each block first gives $\ell_1,\ldots,\ell_k$. Choose $u_j$ with
$\ell_j(u_j)=1$. Multilinearity gives \eqref{gd:rank-one} with
$b=T(u_1,\ldots,u_k)$. Conversely, every map of this form yields a
scaled copy of $V$.
\end{proof}

\begin{theorem}[Stability of the logarithmic variance bound]
\label{gd:log-stability}
For $L=\log R$ as in Theorem~\ref{ninth:gd:multilinear}, put
$D=k\pi^2/24-\Var L$. There exist $c>0$ and continuous seminorms
$N_j$ obtained by fixing the other arguments of $T$ and taking the
norm in $B$ such that
\begin{equation}
 \E\left|\log\frac{R}{c\prod_{j=1}^k N_j(Z_j)}\right|^2\le 3D.
 \label{gd:log-approximation}
\end{equation}
The bound is independent of the number of inputs and their dimensions.
\end{theorem}

\begin{proof}
Let $P_j$ integrate out the $j$th coordinate and put $Q_j=I-P_j$.
These commuting orthogonal projections yield the Hoeffding decomposition
$L=\sum_{S\subseteq[k]} L_S$, with
$L_S=\prod_{j\in S}Q_j\prod_{j\notin S}P_j L$.
For fixed remaining arguments, the one-block log variance is at most
$\pi^2/24$ almost surely. Since
$\|Q_j L\|_2^2=\sum_{S\ni j}\|L_S\|_2^2$, the deficit splits as
\begin{equation}
 D=\sum_{j=1}^k\left(\frac{\pi^2}{24}-\|Q_j L\|_2^2\right)
     +\sum_{|S|\ge2}(|S|-1)\|L_S\|_2^2.
 \label{gd:variance-deficit}
\end{equation}
All terms are nonnegative.

Let $A$ be an independent copy of the input vector $Z$ and freeze
all but one argument at $A$. Consider
\[
 B_A(Z)=\E L+\sum_{j=1}^k(Q_jL)(Z_j,A_{-j}),
\]
where $A_{-j}$ denotes all entries except $j$.
For almost all $A$ this is a constant plus the sum of the logarithms of
the corresponding frozen seminorms. Its mean over $A$ is
$\E L+\sum_j L_{\{j\}}(Z_j)$. For fixed $A$, the centered summands
in $B_A-\E_A B_A$ are orthogonal in $Z$, since each has zero mean
and depends on a different $Z_j$. Consequently
\begin{align*}
 \E_{A,Z}|L-B_A|^2
 &=\sum_{|S|\ge2}\|L_S\|_2^2
    +\sum_j\|Q_jL-L_{\{j\}}\|_2^2\\
 &=\sum_{|S|\ge2}(1+|S|)\|L_S\|_2^2\le3D.
\end{align*}
Choose a realization of $A$ with squared error at most the average
and absorb the constant into $\log c$.
\end{proof}

\begin{corollary}[Real and complex inputs]
\label{gd:mixed-blocks}
Suppose $r$ inputs are centered real Gaussian and $s$ inputs are
centered proper complex Gaussian, independently, on separable Banach
spaces over the indicated fields. Assume $r+s\ge1$ and $T$ is
continuous, linear over the respective field in each argument and
nonzero on the product of the supports. The target is a complex
Banach space if $s>0$. Write $R=\|T(Z_1,\ldots,Z_{r+s})\|$, and let $V$ be the product of the moduli of
$r$ independent standard real and $s$ independent standard proper
complex Gaussian scalars, all independent.
Then $\|R\|_p/\|V\|_p$ is nonincreasing for $p>-1$ if $r>0$,
and for $p>-2$ otherwise. Throughout this range,
\[
 \frac{R^p}{\E R^p}\cx\frac{V^p}{\E V^p}\quad(p\ne0),
 \qquad \log R-\E\log R\cx\log V-\E\log V.
\]
The equality criterion \eqref{gd:rank-one} holds with functionals
over the respective fields. The stability bound
\eqref{gd:log-approximation} holds with
$D=(3r+s)\pi^2/24-\Var(\log R)$.
\end{corollary}
\begin{proof}
For a real input the strip comparison of
Lata\l a and Oleszkiewicz \cite[Theorem~1]{LO99} gives a single
crossing with every scaled $|g|$, $g\sim N(0,1)$. The argument of
Theorem~\ref{thm:moments} gives the one-block convex orders for
powers and logarithms. A nonzero real linear functional bounded by
the seminorm gives inverse integrability for $p>-1$.
For equality, two linearly independent real functionals give a small-ball
probability $O(u^2)$ at radius $u$, whereas $|g|$ gives order $u$.
The proofs above now apply block by block, with the reference
moment of the corresponding scalar in each normalization. The
real logarithmic variance is $(\log\Gamma)''(1/2)/4=\pi^2/8$.
\end{proof}

For instance, take the determinant or permanent of a square matrix
with independent standard complex Gaussian entries. The rows are
independent inputs, so the normalized powers and logarithms satisfy
the comparisons above. In size $k\ge2$ both maps have at least two
linearly independent first-row sections, as one sees by completing
a row with distinct coordinate vectors. Hence both logarithmic
variances are strictly less than $k\pi^2/24$. The independence of
the inputs matters here. For the single-input polynomial $G^k$,
the logarithmic variance is $k^2\pi^2/24$ and the inverse-moment
threshold is $-2/k$.

\section[Riesz laws on the Lorentz cone]{Gamma comparison for Riesz laws of the Lorentz cone}
\label{ninth:gd:lorentz}

For positive random variables, write $V\le_*W$ if
$F_W^{-1}(F_V(x))/x$ is nondecreasing. Thus $V\le_*W$ means that
comparison with any equal-probability dilation of $W$ persists in the
S-inequality direction. We use generalized quantiles when necessary.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{lorentz-quantile-comparison.pdf}
\caption{The angular step in the proof, shown for $U$ uniform on $S^3$,
$f(U)=1+|U_1|$, and $T=1+U_1$.
The functions $H,F$ are the CDFs of $f(U),T$.
Isoperimetry and the gradient bound imply $h'\le h/t$ for
$h=H^{-1}\circ F$; hence $h/t$ decreases.
Multiplication by an independent $\operatorname{Gamma}(3,1)$ variable
preserves star order and turns $T$ into $2\operatorname{Gamma}(3/2,1)$.
The curves evaluate the beta CDF and inverse CDF; the proof applies to
all positive Lorentz forms and the stated real shapes.}
\label{fig:ninth:lorentz}
\end{figure}

\begin{theorem}\label{ninth:gd:lorentz-comparison}
Let $d\ge2$, $\beta=(d-1)/2$, let $U$ be uniform on $S^{d-1}$, and let
$R\sim\operatorname{Gamma}(2\beta,1)$ be independent of $U$. For finitely
many pairs $a_i\ge |v_i|$, $v_i\in\mathbb R^d$, with at least one
nonzero pair, set
\[
 X_i=R(a_i+v_i\cdot U),\qquad Y=\max_i X_i.
\]
Then
\begin{equation}\label{ninth:gd:lorentz-star}
 Y\le_*\operatorname{Gamma}(\beta,1).
\end{equation}
The reference shape $\beta$ is maximal uniformly over these directions
and weights. The joint Laplace transform is
\begin{align}
 \E e^{-\sum_i t_iX_i}&=P(t)^{-\beta},\label{ninth:gd:lorentz-transform}\\
 P(t)&=\left(1+\sum_i a_it_i\right)^2
       -\left|\sum_i v_it_i\right|^2.\notag
\end{align}
When $|v_i|=a_i$ for every $i$, write $v_i=a_iu_i$, $|u_i|=1$;
then $P$ is the multiaffine polynomial
\[
 P(t)=1+2\sum_i a_it_i+
   2\sum_{i<j}a_ia_j(1-u_i\cdot u_j)t_it_j.
\]
Positive weighted maxima are included by rescaling the pairs
$(a_i,v_i)$. For $\beta\ge1$, $Y$ is IFRA.
\end{theorem}

\begin{proof}
Put $M=\max_i(a_i+|v_i|)$ and
$f(u)=\max_i(a_i+v_i\cdot u)$. Orient $e_1$ in the direction of a vector
$v_i$ attaining $M$; if that vector is zero, use any direction.
Put $T=(M/2)(1+U_1)$. The selected affine function exceeds $T$ by
$(a_i-|v_i|)(1-U_1)/2$, so $f(U)\ge T$ and $0\le f\le M$.
At almost every point with maximizing index $i$,
\begin{equation}\label{ninth:gd:lorentz-gradient}
 |\nabla_Sf|^2=|v_i|^2-(v_i\cdot u)^2
 =(a_i+|v_i|-f)(f-a_i+|v_i|)\le f(M-f).
\end{equation}
Repeated identical affine functions can be discarded; other ties lie in
finitely many hyperspherical sections.

Let $H$ and $F$ denote the distribution functions of $f(U)$ and $T$, and
let $I_d(v)$ be the normalized perimeter of a spherical cap of normalized
volume $v$. The coarea formula and spherical isoperimetry give, at almost
every interior level,
\begin{equation}\label{ninth:gd:lorentz-coarea}
 H'(y)\ge\frac{I_d(H(y))}{\sqrt{y(M-y)}},\qquad
 F'(t)=\frac{I_d(F(t))}{\sqrt{t(M-t)}}.
\end{equation}
The measures on level sets are normalized by the area of $S^{d-1}$.
On the circle the required isoperimetric statement is the arc inequality.
For higher dimensions this is the classical spherical isoperimetric
inequality; a proof by two-point symmetrization is given in
\cite[Theorem~1.1 and Section~3]{ninthBoroczkySagmeister}.

First assume every $v_i\ne0$ and that no affine function is constant on
an open winning region. The finite maximum then has no atoms and its
range is an interval.
On each compact interior quantile interval,
\eqref{ninth:gd:lorentz-coarea} bounds $H'$ away from zero. Consequently
$h(t)=H^{-1}(F(t))$ is locally absolutely continuous. Since $H\le F$,
$h(t)\ge t$, and hence
\[
 h'(t)\le
 \sqrt{\frac{h(t)(M-h(t))}{t(M-t)}}\le\frac{h(t)}t.
\]
The second inequality is equivalent to $t\le h(t)$. Thus $h(t)/t$ is
nonincreasing, or equivalently
\begin{equation}\label{ninth:gd:lorentz-angular-star}
f(U)\le_*T.
\end{equation}
Constant terms can be approximated by positive affine forms with
nonzero spatial part. The preceding inequality then passes to
generalized quantiles, so no atom assumption remains.

We recall the following classical transfer, including its orientation.
If $V\le_*W$ and $Z>0$ is independent with $\log Z$ having a positive
log-concave density, then $ZV\le_*ZW$. Indeed, star order becomes
dispersive order after taking logarithms. For every real $c$, this is
equivalent to
\[
 D_c(x)=F_{\log V}(x)-F_{\log W}(x+c)
\]
having at most one sign change, from negative to positive. If $k$ is
log-concave and $x_2>x_1$, the ratio $k(x_2-y)/k(x_1-y)$ is nondecreasing
in $y$. Splitting at the crossing point $y_0$ therefore shows that
$(k*D_c)(x_1)\ge0$ implies
\[
 (k*D_c)(x_2)\ge
 \frac{k(x_2-y_0)}{k(x_1-y_0)}(k*D_c)(x_1)\ge0.
\]
Approximation handles zero intervals and endpoints. This proves the
transfer. Its classical formulation and proof appear in
\cite[Theorems~1--2]{ninthLynchMimmackProschan}.

The density of $\log R$ is proportional to $\exp(2\beta x-e^x)$ and is
log-concave. Multiplying \eqref{ninth:gd:lorentz-angular-star} by $R$
therefore gives $Rf(U)\le_*RT$. Finally,
$(1+U_1)/2\sim\operatorname{Beta}(\beta,\beta)$, independently of
$R\sim\operatorname{Gamma}(2\beta,1)$, so beta--gamma algebra yields
\[
 RT\stackrel{d}=M\operatorname{Gamma}(\beta,1).
\]
This proves \eqref{ninth:gd:lorentz-star}. The same beta integral gives
\eqref{ninth:gd:lorentz-transform}: rotate $\sum_i t_iv_i$ and integrate
$(c+v\cdot U)^{-2\beta}$ to obtain $(c^2-|v|^2)^{-\beta}$.

A single null coordinate, $|v_i|=a_i>0$, has law
$2a_i\operatorname{Gamma}(\beta,1)$. Its
small-quantile behavior prevents comparison in this direction with a
gamma law of any larger shape, proving uniform optimality. For
$\beta\ge1$, the gamma hazard is increasing: the ratio of its density at
$x+t$ to that at $x$ is $(1+t/x)^{\beta-1}e^{-t}$, which decreases in $x$.
Integration shows that survival divided by density decreases. Gamma
IFRA and \eqref{ninth:gd:lorentz-star} imply IFRA for $Y$.
\end{proof}

The same conclusion holds for finite almost sure countable suprema, by
increasing finite maxima and passage to quantiles. The angular argument
also applies when the directions lie in a lower-dimensional subspace of
$\mathbb R^d$.

\begin{corollary}\label{ninth:gd:lorentz-moments}
Let $Y$ satisfy Theorem~\ref{ninth:gd:lorentz-comparison}, let
$G_\beta\sim\operatorname{Gamma}(\beta,1)$, and put
\[
 c_p=\left(\frac{\E Y^p}{\Gamma(\beta+p)/\Gamma(\beta)}\right)^{1/p}
 \quad(p>-\beta,\ p\ne0),\qquad
 c_0=\exp(\E\log Y-\psi(\beta)).
\]
Then $p\mapsto c_p$ is nonincreasing on $(-\beta,\infty)$, and
\[
 Y^p\preceq_{\mathrm{cx}}(c_pG_\beta)^p\quad(p>-\beta,\ p\ne0),
 \qquad
 \log Y\preceq_{\mathrm{cx}}\log(c_0G_\beta).
\]
In particular,
\[
 \frac{Y}{\E Y}\preceq_{\mathrm{cx}}\frac{G_\beta}{\beta},\qquad
 \E e^{\theta Y/\E Y}\le(1-\theta/\beta)^{-\beta}\quad(\theta<\beta),
 \qquad
 \operatorname{Var}(Y)\le\frac{(\E Y)^2}{\beta}.
\]
For $\sqrt Y$, the reference variable is $\chi_{2\beta}/\sqrt2$ and the
corresponding moment range is $p>-2\beta$.
\end{corollary}

\begin{proof}
Apply the one-crossing moment and convex-order transfer to
\eqref{ninth:gd:lorentz-star}. Negative moments in the stated range exist
because $Y$ dominates a positive null form as in the proof of
Theorem~\ref{ninth:gd:lorentz-comparison}, whose law is a positive
multiple of $G_\beta$. Positive moments exist because $Y\le MR$.
\end{proof}

\begin{proposition}\label{ninth:gd:lorentz-no-unit-shape}
The polynomial
\[
 P(t)=1+\sum_{i=1}^5t_i+\frac58\sum_{i<j}t_it_j
 =\frac{e_2(1+\tfrac52t_1,\ldots,1+\tfrac52t_5)}{10}
\]
has $P^{-3/2}$ as a probability Laplace transform, and every positive
weighted maximum of this law satisfies comparison with
$\operatorname{Gamma}(3/2,1)$. However, $P^{-1}$ is not a probability
Laplace transform.
\end{proposition}

\begin{proof}
For existence and comparison, take $d=4$, five regular-simplex unit
vectors $u_i\in\mathbb R^4$ with $u_i\cdot u_j=-1/4$ for $i\ne j$, and
$a_i=1/2$, $v_i=u_i/2$ in
Theorem~\ref{ninth:gd:lorentz-comparison}.
For the obstruction, use more generally $d+1$ regular-simplex directions
and
\[
 P_d(t)=1+\sum_i t_i+\frac{d+1}{2d}\sum_{i<j}t_it_j.
\]
Suppose $P_d^{-\alpha}$ is a probability transform for $\alpha>0$.
Its gamma marginals and H\"older's inequality give joint exponential
moments near zero. Set
\[
 R_0=\frac2{d+1}\sum_iX_i,\qquad
 V_0=\frac{2d}{d+1}\sum_iX_i u_i.
\]
Using $\sum_i u_i=0$ and
$\sum_i u_iu_i^{\mathsf T}=(d+1)I/d$, substitution gives, near zero,
\[
 \E e^{-sR_0-v\cdot V_0}
 =\bigl((1+s)^2-|v|^2\bigr)^{-\alpha}.
\]
For every unit $v$, the variable $R_0+v\cdot V_0$ consequently has a
gamma law of shape $\alpha$ and scale $2$. A countable dense set of
unit directions gives $R_0\ge|V_0|$ almost surely. Differentiating the
same transform, however, gives
\[
 \E(R_0^2-|V_0|^2)=4\alpha\left(\alpha-\frac{d-1}{2}\right).
\]
Thus admissibility requires $\alpha\ge(d-1)/2$. At $d=4$, this excludes
$\alpha=1$. The Lorentz admissibility threshold is classical; see
\cite[Section~5]{ninthScottSokal}.
\end{proof}

\begin{theorem}\label{ninth:gd:lorentz-interior}
Fix $d\ge2$ and pairs $a_i\ge|v_i|$, at least one of which is nonzero.
For every real
$\beta\ge d/2$, let $U\in B^d$ have density proportional to
$(1-|u|^2)^{\beta-(d+1)/2}$, and independently let
$R\sim\operatorname{Gamma}(2\beta,1)$. Define
$X_i=R(a_i+v_i\cdot U)$. Then the joint Laplace transform is $P^{-\beta}$
with $P$ as in \eqref{ninth:gd:lorentz-transform}, and
\[
 \max_iX_i\le_*\operatorname{Gamma}(\beta,1).
\]
All conclusions of Corollary~\ref{ninth:gd:lorentz-moments} hold.
\end{theorem}

\begin{proof}
Put $N=2\beta$ and identify the ball with the upper hemisphere of $S^d$
by $u\mapsto(u,h)$, where $h=\sqrt{1-|u|^2}$. Its metric and volume form
are $g=I+uu^{\mathsf T}/(1-|u|^2)$ and $du/h$. Thus the angular law has
density $\Psi=h^{N-d}$ relative to spherical volume. Since
$\nabla_g^2h=-hg$, its generalized Ricci tensor of dimension $N>d$ is
\[
 \operatorname{Ric}_N
 =\operatorname{Ric}_g-(N-d)\frac{\nabla_g^2h}{h}
 =(N-1)g.
\]
For $N=d$, the density is constant and the same identity holds for the
ordinary Ricci tensor.

The weighted L\'evy--Gromov inequality therefore bounds the isoperimetric
profile below by the profile associated with
$\sin^{N-1}\theta\,d\theta$ on $[0,\pi]$. Precisely, apply \cite[Corollary~1.4, Case~2]{ninthMilman},
with dimension $n=d$, excess dimension $q=N-d$, curvature $N-1$, and
diameter bound $\pi$. If the density vanishes at the equator, use
Proposition~6.1 and Remark~6.3 of that paper: the caps $h\ge\epsilon$
are smooth geodesically convex domains, restriction and normalization
preserve the curvature identity, and the normalized densities remain
uniformly bounded and converge in total variation.

For $f(u)=\max_i(a_i+v_i\cdot u)$, the hemisphere gradient obeys
\[
 |\nabla_g f|^2
 =(a_i+|v_i|-f)(f-a_i+|v_i|)\le f(M-f),
 \qquad M=\max_i(a_i+|v_i|),
\]
on each active face. Also $(1+U_1)/2$ has the
$\operatorname{Beta}(\beta,\beta)$ law, whose angular profile is the
stated model. The coarea and quantile argument
\eqref{ninth:gd:lorentz-coarea}--\eqref{ninth:gd:lorentz-angular-star}
therefore applies and gives $f(U)\le_*(M/2)(1+U_1)$. Multiplication by $R$
and beta--gamma algebra prove the conclusion. The same beta integral
verifies $P^{-\beta}$.
\end{proof}

For a fixed $d$, the interval $(d-1)/2<\beta<d/2$ is outside this
curvature-dimension argument. Its candidate generalized dimension
$2\beta$ is below the manifold dimension $d$. The general gamma
comparison question below includes that interval.

\begin{corollary}\label{ninth:gd:lorentz-convex-lower}
Let
\[
 C=\{(r,x)\in\mathbb R\times\mathbb R^d:r\ge|x|\}
\]
be the Lorentz cone, and let $W=R(1,U)$ have either law of
Theorem~\ref{ninth:gd:lorentz-comparison} or
Theorem~\ref{ninth:gd:lorentz-interior}. Let $F:C\to[0,\infty)$ be a
finite nonzero sublinear function that is monotone for the cone order:
$y-x\in C$ and $x,y\in C$ imply $F(x)\le F(y)$. Then
\[
 F(W)\le_*\operatorname{Gamma}(\beta,1).
\]
The moment and convex-order conclusions of
Corollary~\ref{ninth:gd:lorentz-moments} apply to $F(W)$.
Equivalently, every closed convex set $K\subset C$ that is lower for the
cone order satisfies the gamma S-comparison: if
$\Prob(W\in K)=\Prob(G_\beta\le c)$ with $0<\Prob(W\in K)<1$, then
\[
 \Prob(W\in tK)\ge\Prob(G_\beta\le tc)\quad(t\ge1),
 \qquad
 \Prob(W\in tK)\le\Prob(G_\beta\le tc)\quad(0<t\le1).
\]
Here lower means that $x\in K$, $y\in C$, and $x-y\in C$ imply $y\in K$.
\end{corollary}

\begin{proof}
For a finite cone-monotone sublinear $F$, define its extension to the
ambient vector space by
\[
 \widetilde F(z)=\inf\{F(y):y\in C,\ y-z\in C\}.
\]
The set over which the infimum is taken is nonempty because the cone
has an interior order unit. This extension is finite, nonnegative,
sublinear, and agrees with $F$ on $C$. It is therefore continuous and
is the supremum of a compact set of linear functionals. Each supporting
functional $\ell$ lies in the dual cone: for $c\in C$,
$\ell(-c)\le\widetilde F(-c)=0$. The Lorentz cone is self-dual, so
\[
 F(r,x)=\sup_{(a,v)\in B}\{ar+v\cdot x\},
 \qquad B\subset\{(a,v):a\ge|v|\}
\]
for a compact set $B$. Approximate this supremum by increasing finite
maxima from a countable dense subset of $B$, and apply the preceding
theorems. The moments follow from the same upper and lower bounds by
$MR$ and a positive null form.

For the set statement, a convex set of positive probability has
nonempty interior: the law of $W$ gives zero mass to every affine
hyperplane. Thus a lower such $K$ contains a cone neighborhood of zero,
and its gauge is a finite cone-monotone sublinear function on $C$.
Closedness gives $K=\{F\le1\}$. Applying star comparison to its gauge
proves the stated dilation inequalities. Probability-zero and
probability-one cases can be treated by monotone limits.
\end{proof}

The same conclusions hold for every positive exponential tilt of the
Riesz law. More precisely, if $\theta\in\operatorname{int}C$ and
$\Delta(r,x)=r^2-|x|^2$, the law with Laplace transform
\[
 \E e^{-\langle t,W_\theta\rangle}
 =\left(\frac{\Delta(\theta)}{\Delta(\theta+t)}\right)^\beta
\]
is the image of $W$ by a Lorentz-cone automorphism $A$ satisfying
$A^{\mathsf T}\theta=(1,0)$. Such an automorphism preserves the class of
convex lower sets and cone-monotone sublinear functions, so the same
$\operatorname{Gamma}(\beta,1)$ comparison applies.

\section[Invariant norms with two rows]{Every right-unitarily invariant norm with two rows}
\label{ninth:gd:two-row}

The hemisphere argument also permits a positive square-root determinant
term. This yields comparison for matrix norms whose squares need not be
convex functions of the Gram matrix.

\begin{lemma}\label{ninth:gd:hemisphere-positive}
Let $d\ge2$, $\beta\ge d/2$, and let $X=(U,h)$ on the upper hemisphere
of $S^d$ have density proportional to $h^{2\beta-d}$ relative to spherical
volume. Independently let $R\sim\operatorname{Gamma}(2\beta,1)$. If
\[
 f(U,h)=\sup_i\{a_i+v_i\cdot U+b_i h\},\qquad
 b_i\ge0,\qquad a_i\ge\sqrt{|v_i|^2+b_i^2},
\]
where the coefficient set is nonzero and compact, then
\[
 Rf(U,h)\le_*\operatorname{Gamma}(\beta,1).
\]
\end{lemma}

\begin{proof}
It suffices to consider finite suprema and then pass to increasing
finite maxima. Put $w_i=(v_i,b_i)$, $c_i=|w_i|$, and
$M=\max_i(a_i+c_i)$. On an active face,
\[
 |\nabla_S f|^2=c_i^2-(w_i\cdot X)^2
 =(a_i+c_i-f)(f-a_i+c_i)\le f(M-f).
\]
Choose an index attaining $M$. If $c_i=0$, its constant value dominates
$T=(M/2)(1+U_1)$. Otherwise, $w=w_i/c_i$ has nonnegative north component,
and
\[
 a_i+c_i(w\cdot X)\ge\frac M2(1+w\cdot X).
\]
We claim that $w\cdot X$ stochastically dominates $U_1$.
Write the hemisphere density on the full sphere as $h_+^q$, where
$q=2\beta-d\ge0$; for $q=0$ this means the hemisphere indicator.
Reflection across the hyperplane orthogonal to $w-e_1$ exchanges the
caps with centers $w$ and $e_1$. On the part of the first cap outside
the second, $x\cdot(w-e_1)\ge0$. Since the north component of $w-e_1$
is nonnegative, reflection decreases the north coordinate there.
The density $h_+^q$ is nondecreasing in that coordinate. Hence the cap
centered at $w$ has at least the measure of the equatorial cap, at every
threshold, proving the claim. Thus $f(X)$ stochastically dominates $T$.

The weighted isoperimetric profile in the proof of
Theorem~\ref{ninth:gd:lorentz-interior} is the profile of $T$.
Its coarea and quantile argument consequently gives
\[
 h_0(t)\ge t,\qquad
 h_0'(t)\le
 \sqrt{\frac{h_0(t)(M-h_0(t))}{t(M-t)}}\le\frac{h_0(t)}t
\]
for the increasing transport from $T$ to $f(X)$. Approximating constant
terms and compact suprema handles atoms. Hence $f(X)\le_*T$.
Multiplication by $R$ preserves star order because $\log R$ has a
log-concave density, and beta--gamma algebra gives
$RT\stackrel d=M\operatorname{Gamma}(\beta,1)$.
\end{proof}

\begin{theorem}\label{ninth:gd:wishart-fidelity}
Let $W$ be a positive semidefinite $2\times2$ Hermitian random matrix
with Laplace transform
\[
 \E e^{-\operatorname{Tr}(TW)}=\det(I+T)^{-\beta},
\]
where $\beta=1$ or $\beta\ge3/2$. For a compact nonzero set
$\mathcal Q$ of positive semidefinite matrices, put
\[
 F(W)=\sup_{Q\in\mathcal Q}
 \left(\operatorname{Tr}\sqrt{Q^{1/2}WQ^{1/2}}\right)^2.
\]
Then
\[
 F(W)\le_*\operatorname{Gamma}(\beta,1).
\]
The conclusion also holds after replacing $W$ by
$\Sigma^{1/2}W\Sigma^{1/2}$ for any $\Sigma\succeq0$, provided the
resulting functional is nonzero with positive probability.
\end{theorem}

\begin{proof}
For $2\times2$ positive semidefinite matrices,
\[
 \left(\operatorname{Tr}\sqrt{Q^{1/2}WQ^{1/2}}\right)^2
 =\operatorname{Tr}(QW)+2\sqrt{\det Q\det W}.
\]
Use the Pauli matrices
\[
 \sigma_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 \sigma_2=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\quad
 \sigma_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
In the corresponding coordinates
\[
 W=\frac R2(I+U\cdot\sigma),\qquad Q=aI+v\cdot\sigma,
 \quad a\ge|v|,
\]
this becomes
\[
 R\left(a+v\cdot U+
 \sqrt{a^2-|v|^2}\sqrt{1-|U|^2}\right).
\]
For $\beta\ge3/2$, the Lorentz representation has
$R\sim\operatorname{Gamma}(2\beta,1)$ independently of $U$, whose
density is proportional to $(1-|u|^2)^{\beta-2}$. On the hemisphere
this is density $h^{2\beta-3}$, so
Lemma~\ref{ninth:gd:hemisphere-positive} applies with $d=3$.
At $\beta=1$, the law is supported on rank-one matrices, the determinant
term vanishes, and Theorem~\ref{ninth:gd:lorentz-comparison} applies.
A fixed left congruence replaces $Q$ by
$\Sigma^{1/2}Q\Sigma^{1/2}$ in the trace-plus-determinant formula,
including singular $\Sigma$ by continuity.
\end{proof}

The functions in Theorem~\ref{ninth:gd:wishart-fidelity} are
unnormalized quantum fidelity functions. The theorem applies to
compact suprema of them, including the following complete class of
matrix norms.

\begin{corollary}\label{ninth:gd:all-two-row-norms}
Let $G_0$ be a $2\times k$ matrix of independent centered proper complex
Gaussian entries of density $\pi^{-1}e^{-|z|^2}$, and put
$G=\Sigma^{1/2}G_0$ with $\Sigma\succeq0$. Let $N$ be any continuous seminorm satisfying
$N(GV)=N(G)$ for every $V\in U(k)$, and assume $\Prob(N(G)>0)>0$.
For every integer $k\ge1$,
\[
 N(G)^2\le_*\operatorname{Gamma}(k,1),\qquad
 N(G)\le_*\chi_{2k}/\sqrt2.
\]
The reference dimension $2k$ is maximal uniformly over this class.
\end{corollary}

\begin{proof}
Let $B$ range over the polar of the unit ball of $N$, a compact set
because the seminorm is finite and continuous. Right invariance of this
ball and the variational formula for the nuclear norm give
\[
 N(G)=\sup_B\sup_{V\in U(k)}
 \operatorname{Re}\operatorname{Tr}(B^*GV)
 =\sup_B\|B^*G\|_*
 =\sup_B\operatorname{Tr}\sqrt{(BB^*)^{1/2}GG^*(BB^*)^{1/2}}.
\]
The first equality is ordinary norm duality; the second follows by
singular value decomposition. The Gram matrix $G_0G_0^*$ has transform
$\det(I+T)^{-k}$, so Theorem~\ref{ninth:gd:wishart-fidelity} applies.
For clarity, its law can also be obtained directly from the two rows:
\[
 G_0G_0^*\stackrel d=
 \begin{pmatrix}A&\sqrt A\,\overline z\\
 \sqrt A\,z&|z|^2+H\end{pmatrix},
 \quad
 A\sim\operatorname{Gamma}(k,1),\quad
 z\sim\mathrm{CN}(0,1),\quad
 H\sim\operatorname{Gamma}(k-1,1),
\]
independently, with $H=0$ when $k=1$. This is the Lorentz Bartlett
representation. The case $k=1$ also follows directly from the full
complex Gaussian S-inequality.

A row seminorm $N(G)=|\ell^*G|_2$ has a scaled $\chi_{2k}$ law.
Ordinary norms $|\ell^*G|_2+\epsilon\|G\|_F$ approach it as
$\epsilon\downarrow0$. A larger uniform reference dimension would
therefore contradict the small-quantile asymptotics of the row law.
\end{proof}

Let $Z=N(G)$ and $H_k=\chi_{2k}/\sqrt2$. The established one-crossing
transfer gives decreasing normalized moments
\[
 c_p=\left(\frac{\E Z^p}{\Gamma(k+p/2)/\Gamma(k)}\right)^{1/p}
 \quad(p>-2k,\ p\ne0),\qquad
 c_0=\exp(\E\log Z-\tfrac12\psi(k)),
\]
and
\[
 Z^p\preceq_{\mathrm{cx}}(c_pH_k)^p,\qquad
 \log Z\preceq_{\mathrm{cx}}\log(c_0H_k).
\]
In particular,
\[
 \frac{Z^2}{\E Z^2}\preceq_{\mathrm{cx}}
 \frac{\operatorname{Gamma}(k,1)}k,\qquad
 \E e^{\theta Z^2/\E Z^2}\le(1-\theta/k)^{-k}\quad(\theta<k),
 \qquad
 \operatorname{Var}(Z^2)\le\frac{(\E Z^2)^2}k.
\]
For standard independent entries, and scalar multiples of that
covariance, the stronger previously established nuclear-norm reference
dimension $4k-3$ for $2\times k$ matrices with $k\ge2$ remains available.
That stronger comparator is not asserted for arbitrary common row
covariance; rank-one covariance gives exactly the $\operatorname{Gamma}(k,1)$
comparison.

The ambient number of rows may be arbitrary when the common row
covariance has rank at most two. Indeed, factor that covariance as
$AA^*$ with $A:\mathbb C^r\to\mathbb C^m$ injective and $r\le2$.
The pullback $H\mapsto N(AH)$ remains right-unitarily invariant, so the
same comparison and all displayed consequences apply. At $r=1$,
right-unitary transitivity gives equality with a scaled $\chi_{2k}$ law.

The set formulation also holds for every closed convex
right-$U(k)$-invariant set at nontrivial Gaussian mass. On the effective
Gaussian support, such a set contains a neighborhood of zero, and its
gauge is a finite invariant seminorm. Adding $\epsilon\|\cdot\|_F$ and
letting $\epsilon\downarrow0$ transfers the norm comparison to this
gauge. Thus an equal-mass row cylinder is the comparison set under all
dilations, with the $\chi_{2k}$ reference law.

\begin{proposition}\label{ninth:gd:nuclear-fractional-obstruction}
Let $W$ have the $2\times2$ complex Wishart/Riesz law of shape $\beta>1$,
with Laplace transform $\det(I+T)^{-\beta}$, and put
$Y=(\operatorname{Tr}\sqrt W)^2$. Then
\[
 \Prob(Y>s)=C_\beta s^{\kappa-1}e^{-s/2}(1+O(s^{-1})),
 \qquad
 \kappa=2\beta-\frac32,\qquad
 C_\beta=\frac{2^{13/2-4\beta}\sqrt\pi}
 {\Gamma(\beta)\Gamma(\beta-1)}.
\]
Consequently $Y\not\le_*\operatorname{Gamma}(\beta,1)$ whenever
$1<\beta<3/2$. Moreover, $Y$ is not IFRA whenever $1<\beta<5/4$.
Among positive shapes, the full $2\times2$ complex Wishart/Riesz law
exists precisely for $\beta\ge1$. Comparison with
$\operatorname{Gamma}(\beta,1)$ holds uniformly over the compact
fidelity suprema of Theorem~\ref{ninth:gd:wishart-fidelity} precisely
when $\beta=1$ or $\beta\ge3/2$.
\end{proposition}

\begin{proof}
The diagonal transform gives
$\E(W_{11}W_{22})=\beta^2$, and differentiation in the two real
off-diagonal directions gives $\E|W_{12}|^2=\beta$. These derivatives
are legitimate in a neighborhood of zero, because $\operatorname{Tr}W$
has a gamma law and bounds every matrix entry. Consequently
\[
 \E\det W=\beta(\beta-1)\ge0,
\]
which excludes $0<\beta<1$. The rank-one Gaussian construction gives
$\beta=1$, and the positive Bartlett construction gives every
$\beta>1$. It remains to prove the counterexample on the complementary
interval to Theorem~\ref{ninth:gd:wishart-fidelity}.

In the Lorentz representation, $Y=R(1+h)$ with
$R\sim\operatorname{Gamma}(2\beta,1)$ independently of
$h^2\sim\operatorname{Beta}(\beta-1,3/2)$. Therefore, writing $Q_a$ for
the upper tail of $\operatorname{Gamma}(a,1)$,
\[
 q_\beta(s)=\Prob(Y>s)=
 \frac2{B(\beta-1,3/2)}\int_0^1
 Q_{2\beta}\left(\frac{s}{1+h}\right)
 h^{2\beta-3}(1-h^2)^{1/2}\,dh.
\]
The portion $h\le1-\epsilon$ is exponentially smaller than $e^{-s/2}$.
On the remaining interval use
$Q_{2\beta}(x)=x^{2\beta-1}e^{-x}(1+O(x^{-1}))/\Gamma(2\beta)$,
put $h=1-v$, and use
\[
 (2-v)^{-1}=\tfrac12+\tfrac v4+O(v^2),\qquad
 (1-v)^{2\beta-3}(2v-v^2)^{1/2}
 =\sqrt2\,v^{1/2}(1+O(v)).
\]
Rescaling $v=z/s$ gives the leading factor
\[
 \frac{(s/2)^{2\beta-1}e^{-s/2}}{\Gamma(2\beta)}
 \frac{2\sqrt2}{B(\beta-1,3/2)}
 \frac{4^{3/2}\Gamma(3/2)}{s^{3/2}}.
\]
The next-order expansion gives the stated relative error. Domination
follows from $(2-v)^{-1}\ge1/2+v/4$ and the fixed-interval bound by a
constant multiple of $v^{1/2}$. The gamma duplication formula gives
$C_\beta$ as displayed.

If $Q_\beta(z(s))=q_\beta(s)$, comparison of the two tail expansions
and one further substitution yield a constant $c_\beta$ such that
\[
 \frac{z(s)}s=\frac12+
 (\beta-\kappa)\frac{\log s}s+\frac{c_\beta}s
 +O\left(\frac{\log s}{s^2}\right).
\]
When $1<\beta<3/2$, the coefficient $\beta-\kappa=3/2-\beta$ is
positive. Comparing $s$ with $2s$ shows that this quantile ratio
decreases for all sufficiently large $s$, contradicting star order.
Finally,
\[
 \frac{q_\beta(2s)}{q_\beta(s)^2}
 \sim\frac{2^{\kappa-1}}{C_\beta}s^{1-\kappa}\longrightarrow\infty
 \qquad(1<\beta<5/4),
\]
which contradicts IFRA.
Since the single fidelity function $Q=I$ is among the allowed compact
suprema, this obstruction and Theorem~\ref{ninth:gd:wishart-fidelity}
give the claimed classification.
\end{proof}

This establishes the continuous threshold $\beta\ge3/2$ in
Theorem~\ref{ninth:gd:wishart-fidelity} as sharp for its full class.
It does not settle the weighted-maximum or convex-lower-set question:
$Y(W)=\operatorname{Tr}W+2\sqrt{\det W}$ has a nonconvex sublevel set,
as is seen from $W_1=\diag(1,0)$, $W_2=\diag(0,1)$, and their midpoint.
The separate boundary shape $\beta=1$ has rank-one support and
$Y\sim\operatorname{Gamma}(2,1)$. Genuine Gaussian column counts are
integers, so the obstruction concerns fractional Wishart shapes.

\section{Star order and linear Stein-kernel bounds}
\label{eleventh:gd:stein-section}

For a positive random variable $X$ with a strictly positive continuous
density $f_X$ and finite mean $m_X$, define its canonical Stein kernel by
\[
 K_X(x)=\int_x^\infty(t-m_X)f_X(t)\,dt,
 \qquad \tau_X(x)=\frac{K_X(x)}{f_X(x)}.
\]
Then $K_X\ge0$ and
$\Cov(X,\varphi(X))=\E[\tau_X(X)\varphi'(X)]$
whenever integration by parts is justified. The following transfer
retains the derivative of the quantile map.

\begin{theorem}[Stein kernels under star order]
\label{eleventh:gd:star-stein}
Let $X,Y$ have strictly positive continuous densities on $(0,\infty)$
and finite positive means $m_X,m_Y$. Write
$T=F_Y^{-1}\circ F_X$. If $Y\le_*X$, so that $T(x)/x$ is
nonincreasing, then for every $x>0$,
\begin{equation}
 \tau_Y(T(x))
 \le\frac{m_Y}{m_X}T'(x)\tau_X(x).
 \label{eleventh:gd:stein-transport}
\end{equation}
Consequently, every mean-normalized linear bound is preserved:
\begin{equation}
 \tau_X(x)\le c m_Xx\quad(x>0)
 \quad\Longrightarrow\quad
 \tau_Y(y)\le c m_Yy\quad(y>0).
 \label{eleventh:gd:stein-closure}
\end{equation}
\end{theorem}

\begin{proof}
The density assumptions make $T$ continuously differentiable with
$f_Y(T(x))T'(x)=f_X(x)$ and $T'(x)>0$. Put $r(x)=T(x)/x$.
Under the probability with density $xf_X(x)/m_X$, the covariance of
the decreasing function $r$ and the increasing indicator
$1_{(x,\infty)}$ is nonpositive. Since $\E T(X)=m_Y$, this gives
\[
 \int_x^\infty T(t)f_X(t)\,dt
 \le\frac{m_Y}{m_X}\int_x^\infty t f_X(t)\,dt.
\]
Equivalently, weighting by $T$ gives a probability smaller in
likelihood-ratio order, and hence in stochastic order, than weighting
by the identity. Subtracting $m_Y\Prob(X>x)$ yields
\[
 K_Y(T(x))
 =\int_x^\infty(T(t)-m_Y)f_X(t)\,dt
 \le\frac{m_Y}{m_X}K_X(x).
\]
Divide by $f_Y(T(x))$ to obtain
\eqref{eleventh:gd:stein-transport}. Finally,
$0<T'(x)\le T(x)/x$, so
\eqref{eleventh:gd:stein-closure} follows.
\end{proof}

\begin{corollary}[Gamma Stein bound and exact deficit]
\label{eleventh:gd:gamma-stein}
Under the density hypothesis above, if
$Y\le_*\operatorname{Gamma}(\beta,1)$ for any $\beta>0$, and
$\mu=\E Y$, then
\begin{equation}
 \tau_Y(y)\le\frac\mu\beta y\qquad(y>0).
 \label{eleventh:gd:gamma-stein-bound}
\end{equation}
Let $g_\beta$ be the unit-scale gamma density,
$T=F_Y^{-1}\circ F_\beta$, and
\[
 D(x)=\frac\mu\beta\int_x^\infty t g_\beta(t)\,dt
       -\int_x^\infty T(t)g_\beta(t)\,dt\ge0.
\]
Then
\begin{equation}
 \frac\mu\beta T(x)-\tau_Y(T(x))
 =\frac\mu\beta\bigl(T(x)-xT'(x)\bigr)
   +\frac{T'(x)}{g_\beta(x)}D(x).
 \label{eleventh:gd:stein-deficit}
\end{equation}
Both terms are nonnegative. Equality in
\eqref{eleventh:gd:gamma-stein-bound} at even one positive point
holds if and only if $Y$ is a scaled gamma variable of shape $\beta$.
For every nondecreasing continuously differentiable test $\varphi$
with finite displayed integrals,
\begin{equation}
 \Cov(Y,\varphi(Y))
 \le\frac\mu\beta\E[Y\varphi'(Y)].
 \label{eleventh:gd:stein-covariance}
\end{equation}
In particular, for every $q>1$,
\begin{equation}
 \E Y^q\le\frac{\beta+q-1}{\beta}\,\mu\,\E Y^{q-1}.
 \label{eleventh:gd:stein-moment-recurrence}
\end{equation}
\end{corollary}

\begin{proof}
For $X\sim\operatorname{Gamma}(\beta,1)$,
$m_X=\beta$ and $K_X(x)=xg_\beta(x)$, so Theorem~\ref{eleventh:gd:star-stein}
gives the bound. The same identities give
\eqref{eleventh:gd:stein-deficit} exactly. If $T(x)/x$ is not constant,
its conditional mean under the size-biased gamma law is strictly
larger below any positive threshold than above that threshold.
Indeed, monotonicity orders every pair across the threshold, and
nonconstancy together with the strictly positive density makes the
inequality strict on a set of positive product measure. Hence
$D(x)>0$ for every $x>0$. Since $T'>0$, the deficit is everywhere
strict. A constant ratio gives a scaled gamma law and equality.

The Stein identity gives \eqref{eleventh:gd:stein-covariance} by
integration against the nonnegative derivative. It also follows
directly by Tonelli from the covariance integral for monotone tests.
Take $\varphi(y)=y^{q-1}$ to obtain
\eqref{eleventh:gd:stein-moment-recurrence}. All positive moments
exist here: for fixed $x_0>0$, star order bounds $T(x)$ by
$T(x_0)x/x_0$ on $x\ge x_0$, and the remaining part is bounded.
\end{proof}

The classical Stein-kernel weighted Poincar\'e inequality of
Cacoullos gives a full functional consequence; see
\cite{eleventhDGLS21} for its place in the weighted variance
literature. We include the short argument to make the transfer
self-contained.

\begin{corollary}[Weighted Poincar\'e consequence]
\label{eleventh:gd:stein-poincare}
Under the hypotheses of Corollary~\ref{eleventh:gd:gamma-stein},
every locally absolutely continuous $\varphi:(0,\infty)\to\R$
with $\E[Y\varphi'(Y)^2]<\infty$ satisfies
\begin{equation}
 \Var\varphi(Y)
 \le\E[\tau_Y(Y)\varphi'(Y)^2]
 \le\frac\mu\beta\E[Y\varphi'(Y)^2].
 \label{eleventh:gd:weighted-poincare}
\end{equation}
The coefficient $\mu/\beta$ is sharp uniformly over this class.
Scaled gamma laws and affine tests attain it. If $Y$ is not a
scaled gamma law and $\varphi$ is nonconstant, the final inequality
in \eqref{eleventh:gd:weighted-poincare} is strict.
\end{corollary}

\begin{proof}
Cauchy--Schwarz on the interval between $\mu$ and $y$ gives
\[
 |\varphi(y)-\varphi(\mu)|^2
 \le (y-\mu)\int_\mu^y\varphi'(u)^2\,du.
\]
Tonelli and the two equal expressions
\[
 K_Y(u)=\int_u^\infty(y-\mu)f_Y(y)\,dy
       =\int_0^u(\mu-y)f_Y(y)\,dy
\]
therefore give
\[
 \E|\varphi(Y)-\varphi(\mu)|^2
 \le\int_0^\infty\varphi'(u)^2K_Y(u)\,du
 =\E[\tau_Y(Y)\varphi'(Y)^2].
\]
This proves square integrability after centering and bounds the
variance. Apply \eqref{eleventh:gd:gamma-stein-bound} for the second
inequality. Its pointwise strictness gives strictness for every
nonconstant locally absolutely continuous test: its derivative is
nonzero on a set of positive Lebesgue measure, and $f_Y>0$ there.
For a scaled gamma law, an affine test has
$\Var\varphi(Y)=(\mu/\beta)\E[Y\varphi'(Y)^2]$.
\end{proof}

\begin{proposition}[Gamma convex order from a linear Stein bound]
\label{eleventh:gd:gamma-stein-convex}
Let $Y\ge0$ have finite positive mean $\mu$ and a Stein kernel
satisfying $0\le\tau_Y(Y)\le\theta Y$ almost surely for some
$\theta>0$. Here the Stein identity
$\E[(Y-\mu)\varphi(Y)]=\E[\tau_Y(Y)\varphi'(Y)]$
is assumed for bounded continuously differentiable tests with bounded
derivative; no density assumption is required. Put $\beta=\mu/\theta$
and let $Z\sim\operatorname{Gamma}(\beta,\theta)$, with scale $\theta$.
Then
\begin{equation}
 Y\cx Z.
 \label{eleventh:gd:stein-convex-order}
\end{equation}
For every smooth convex Lipschitz function
$h:[0,\infty)\to\R$, there is the exact nonnegative deficit
\begin{equation}
 \E h(Z)-\E h(Y)
 =\int_0^\infty
   \E\!\left[(\theta Y-\tau_Y(Y))(P_t h)''(Y)\right]dt,
 \label{eleventh:gd:stein-convex-deficit}
\end{equation}
where $P_t$ is the Gamma diffusion semigroup with generator
\[
 \mathcal A h(x)=\theta xh''(x)+(\mu-x)h'(x).
\]
\end{proposition}

\begin{proof}
We construct the semigroup and its convexity property directly.
For $t>0$, set $c_t=\theta(1-e^{-t})$ and
$\lambda_t=e^{-t}/c_t$. Its transition from $x\ge0$ is the law of
\begin{equation}
 Z_t^x=c_t\left(B_\beta+\sum_{i=1}^{J_x}E_i\right),
 \qquad
 B_\beta\sim\operatorname{Gamma}(\beta,1),\quad
 J_x\sim\operatorname{Poisson}(\lambda_t x),\quad
 E_i\sim\operatorname{Exp}(1),
 \label{eleventh:gd:gamma-poisson-transition}
\end{equation}
with independence. Define $P_t h(x)=\E h(Z_t^x)$. The Laplace transform
\[
 P_t(e^{-u\,\cdot})(x)
 =(1+c_tu)^{-\beta}
   \exp\!\left(-\frac{e^{-t}xu}{1+c_tu}\right)
 \qquad(u\ge0)
\]
verifies the semigroup law and the displayed generator.

Let $E',E''$ be fresh independent unit exponentials, also independent
of $Z_t^x$. Twice differentiating the Poisson mixture in $x$ gives
\begin{align}
 (P_t h)''(x)=\lambda_t^2\E\bigl[&
 h(Z_t^x+c_tE'+c_tE'')-h(Z_t^x+c_tE')\notag\\
 &-h(Z_t^x+c_tE'')+h(Z_t^x)\bigr]\ge0.
 \label{eleventh:gd:gamma-convexity}
\end{align}
Indeed, each cross difference is nonnegative because the increment
of a convex function over a fixed positive interval increases with
the starting point. The mixture derivatives are justified by linear
growth and the Poisson moments. If $H=\operatorname{Lip}(h)$, the
same first and second difference formulas give
\[
 |(P_t h)'|\le e^{-t}H,\qquad
 0\le(P_t h)''\le\lambda_t^2c_tH.
\]
Thus the derivatives are bounded on each time interval
$\varepsilon\le t\le T<\infty$.

The backward equation and the Stein identity now imply
\begin{align*}
 \frac d{dt}\E P_t h(Y)
 &=\E\bigl[\theta Y(P_t h)''(Y)
                +(\mu-Y)(P_t h)'(Y)\bigr]\\
 &=\E\bigl[(\theta Y-\tau_Y(Y))(P_t h)''(Y)\bigr]\ge0.
\end{align*}
Differentiation under the expectation is justified by the derivative
bounds and $\E Y<\infty$. The Stein identity applies to the bounded
nondecreasing test $(P_t h)'$, whose derivative is bounded.

To pass to the time endpoints, couple $Z_t^x$ in
\eqref{eleventh:gd:gamma-poisson-transition} with $\theta B_\beta$.
The expected scale difference and compound-Poisson contribution give
\[
 |P_t h(x)-\E h(Z)|\le H e^{-t}(\mu+x).
\]
Hence $\E P_t h(Y)\to\E h(Z)$ as $t\to\infty$.
At $t\downarrow0$, the same transition has conditional mean
$e^{-t}x+\mu(1-e^{-t})$ and variance
$\beta c_t^2+2c_te^{-t}x$. Cauchy--Schwarz and $\E Y=\mu$
therefore give
\[
 |\E P_t h(Y)-\E h(Y)|
 \le H\left(2\mu(1-e^{-t})+
          \sqrt{\beta c_t^2+2c_te^{-t}\mu}\right)\longrightarrow0.
\]
Integrate the derivative identity over $[\varepsilon,T]$ and let
$\varepsilon\downarrow0$, $T\to\infty$. Nonnegativity permits
monotone convergence for the time integral and proves
\eqref{eleventh:gd:stein-convex-deficit}.

Finally approximate each stop-loss function $(x-r)_+$ uniformly by
smooth convex Lipschitz functions, for example
\[
 \frac{x-r+\sqrt{(x-r)^2+\eta^2}}2\qquad(\eta\downarrow0).
\]
The deficit identity yields
$\E(Y-r)_+\le\E(Z-r)_+$ for every $r\ge0$.
The means agree, so the stop-loss characterization gives
\eqref{eleventh:gd:stein-convex-order}.
\end{proof}

\begin{corollary}[Conditional Stein kernels of Gaussian seminorms]
\label{eleventh:gd:gaussian-stein}
Let $G$ be a proper complex Gaussian matrix with $k$ independent
columns and common row covariance, and let $N$ be a continuous
right-$U(k)$-invariant seminorm which is nonzero on the Gaussian
support. Put $F=N(G)^2$ and $\mu=\E F$. If the row covariance has
rank at most two, or if $k=1$ with arbitrary row rank, then
\begin{equation}
 \tau_F(s)\le\frac\mu k s\qquad(s>0).
 \label{eleventh:gd:gaussian-stein-bound}
\end{equation}
Equality at one positive $s$ holds precisely when the covariance
pullback of $N$ is a Euclidean norm of a single linear row.
Every other gamma star comparison established in this paper gives
the corresponding bound with its own gamma shape whenever the law
has a strictly positive continuous density.
\end{corollary}

\begin{proof}
After covariance pullback, write $F=SQ$, where
$S=\|G_0\|_{\mathrm F}^2\sim\operatorname{Gamma}(a,1)$,
$a$ is the complex dimension of the effective Gaussian matrix space,
and $Q=N(G_0/\|G_0\|_{\mathrm F})^2$ is independent of $S$.
Here $Q$ is bounded and positive almost surely. Therefore
\[
 f_F(s)=\frac{s^{a-1}}{\Gamma(a)}
           \E[Q^{-a}e^{-s/Q}]
\]
is strictly positive and smooth on $(0,\infty)$: on each compact
positive $s$ interval, every differentiated integrand is bounded,
even when $Q$ tends to zero. Corollary~\ref{ninth:gd:all-two-row-norms}
supplies the star order for row rank at most two. At $k=1$, the full
complex $S$-inequality supplies it for arbitrary row rank. Apply
Corollary~\ref{eleventh:gd:gamma-stein}.

Equality at one point forces a scaled $\operatorname{Gamma}(k,1)$
law, so $\Var F=\mu^2/k$. The equality classification in
Theorem~\ref{tenth:gd:all-row-variance} then forces a single
Euclidean row on the covariance support. Such a row has exactly
that gamma law and gives equality everywhere.
\end{proof}

Theorem~\ref{eleventh:gd:star-stein} uses the elementary
likelihood-ratio comparison of weighted laws. Weighted-distribution
order results appear in \cite{eleventhSB06}; Stein identities and
related weighted variance bounds appear in \cite{eleventhDGLS21}.
The displayed proof establishes the precise quantile-derivative
comparison directly.

For arbitrary row rank and $k>1$, the bound
\eqref{eleventh:gd:gaussian-stein-bound} remains open. A counterexample
to it would also refute the full gamma star-order target by
Theorem~\ref{eleventh:gd:star-stein}; it would not by itself refute
the weaker mean-matched gamma convex order. Independent integer
aggregation proves IFRA and does not supply the missing shape-$k$
star order. The covariance inequality
\eqref{eleventh:gd:stein-covariance} concerns the scalar law and does
not insert the ambient gradient energy refuted in
Proposition~\ref{tenth:gd:mixed-poincare-obstruction}.

\section[Invariant matrix norms]{Dilation and entropy for invariant matrix norms}
\label{sec:main}

A standard proper complex Gaussian scalar has density $\pi^{-1}e^{-|z|^2}$; in particular, $\E|g|^2=1$. Unless another normalization is explicitly stated, all complex Gaussian entries below have this law and are independent. Gaussian measure on $\C^N$ is denoted by $\gamma_N$. We use the Frobenius inner product and identify a rectangular matrix space with its entry coordinates.

A norm $\nu$ on $\C^{a\times b}$ is \emph{unitarily invariant} if $\nu(UAV)=\nu(A)$ for all $U\in U(a)$ and $V\in U(b)$. Such norms are precisely the symmetric gauge norms of the singular values. They include all Schatten norms, the operator and nuclear norms, and the Ky Fan norms. We write $s_1(A)\ge\cdots\ge s_{\min(a,b)}(A)$ for the singular values.

For integrable real random variables, $X\cx Y$ means $\E\phi(X)\le\E\phi(Y)$ for every convex test for which the expectations are defined as extended integrals. This relation includes equality of means. For nonnegative variables it is enough to check equality of means and every stop-loss test $x\mapsto(x-u)_+$.

\Needspace{11\baselineskip}
\begin{theorem}[Complex Gaussian dilation]\label{thm:main}
Let $G\in\C^{a\times b}$ be standard proper complex Gaussian, let $\nu$ be any unitarily invariant norm, and put $R=\nu(G)$ and $q(r)=\Prob(R>r)$. Then
\begin{equation}
 q(tr)\le q(r)^{t^2}\quad(t\ge1),\qquad
 q(tr)\ge q(r)^{t^2}\quad(0<t\le1).
 \label{eq:tail}
\end{equation}
Equivalently, $-\log q(r)/r^2$ is nondecreasing on $(0,\infty)$.
If $K=\{A:\nu(A)\le r\}$ and a complex cylinder
$C=\{A:|\langle A,H\rangle_F|\le c\}$, $\norm{H}_F=1$, have the same Gaussian measure, then
\begin{equation}
 \gamma_N(tK)\ge\gamma_N(tC)\quad(t\ge1),
 \qquad \gamma_N(tK)\le\gamma_N(tC)\quad(0<t\le1).
 \label{eq:S}
\end{equation}
\end{theorem}

The proof applies to convex constraints on several matrix blocks, even when these constraints couple the blocks. Write
\begin{equation}
 E=\bigoplus_{\ell=1}^L\C^{a_\ell\times b_\ell},
 \qquad N=\sum_{\ell=1}^L a_\ell b_\ell.
 \label{eq:space}
\end{equation}
The unitary actions on different blocks are independent.

For decreasingly ordered nonnegative vectors, $x\prec_w y$ denotes weak majorization:
$\sum_{j\le k}x_j\le\sum_{j\le k}y_j$ for every $k$.

\begin{theorem}[Invariant sets]\label{thm:sets}
Every convex Borel set $K\subset E$ invariant under
$(A_\ell)_\ell\mapsto(U_\ell A_\ell V_\ell)_\ell$
satisfies \eqref{eq:S}, with a complex cylinder in one unit direction of $E$ as comparator. More generally, the conclusion holds for every invariant Borel set $K$ such that $A\in K$ and $s(B_\ell)\prec_w s(A_\ell)$ for all blocks imply $B\in K$. Boundedness and a homogeneous defining function are unnecessary.
\end{theorem}

In particular, arbitrary Borel unions and intersections of invariant norm balls satisfy the same dilation comparison. Each of these balls is downward closed under weak majorization, and that property survives both operations.

A function on $E$ is increasing under blockwise weak majorization if replacing each singular-value vector by a weakly larger one cannot decrease its value. Define
\[
 \Ent F=\E(F\log F)-(\E F)\log(\E F),\qquad 0\log0=0.
\]

\begin{theorem}[Functional entropy inequality]\label{thm:entropy}
Let $F:E\to[0,\infty)$ be bounded, Borel, invariant under the independent unitary actions, and increasing under blockwise weak majorization. Then
\begin{equation}
 \Ent_{\gamma_N}F\le
 \E\bigl[F(G)(\norm{G}_F^2-N)\bigr].
 \label{eq:entropy}
\end{equation}
The constant one is optimal for each fixed nonzero space $E$. The inequality also holds for unbounded $F$ whenever the entropy and $\E[F(1+\norm{G}_F^2)]$ are finite.
\end{theorem}

The unconditional complex $S$-inequality and its entropy form are due to Nayar and Tkocz \cite{NT13}. Gaussian bidiagonalization is classical \cite{DE02}. The link used here is that a bidiagonal support has no cycles: its entry phases can be changed independently by unitary actions. The resulting representation preserves every invariant norm law and the Gaussian energy together. Sections~\ref{sec:representation} and \ref{sec:entropy} prove this link and the theorems directly.

\section{A common unconditional representation}
\label{sec:representation}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{gaussian_bidiagonal_representation.pdf}
\caption{The decisive representation for a $3\times5$ matrix. The five nonzero bidiagonal entries form a path in the bipartite graph of rows and columns. Every assignment of their phases is absorbed by row and column phases. Convexity therefore makes each invariant norm increase with their magnitudes. The independent Gaussian blocks have complex dimensions $5,2,4,1,3$, whose sum is the original dimension $15$. Their radii give the Gaussian singular-value law and preserve the squared Frobenius norm pointwise. This makes the unconditional entropy inequality available for the original matrix law.}
\label{fig:representation}
\end{figure}

\begin{lemma}[Phases on a forest]\label{lem:forest}
View a matrix support as a bipartite graph, with rows and columns as vertices. If the graph is a forest, every independent change of phases on its entries is a product of a diagonal unitary on the left and a diagonal unitary on the right. The restriction of any unitarily invariant norm to this matrix subspace is therefore an unconditional complex norm of the permitted entries. If their magnitudes decrease coordinatewise, the norm cannot increase, and every Ky Fan sum cannot increase.
\end{lemma}
\begin{proof}
For edge phases $e^{i\theta_{ij}}$, choose a vertex phase at one root of each component and solve $u_iv_j=e^{i\theta_{ij}}$ successively along its edges. A forest imposes no further consistency condition. To contract one entry, express the desired point of its complex disc as a convex combination of points on the boundary circle. Phase invariance and convexity contract the norm. Apply the same argument to every Ky Fan norm to obtain weak majorization of the singular values.
\end{proof}

Assume $a\le b$. Let $B$ have only the entries $(j,j)$, $1\le j\le a$, and $(j+1,j)$, $1\le j<a$, possibly nonzero. Its support is a path and isolated zero columns. Let all vectors in
\begin{equation}
 Z_j\in\C^{b-j+1}\quad(1\le j\le a),\qquad
 W_j\in\C^{a-j}\quad(1\le j<a)
 \label{eq:blocks}
\end{equation}
be independent standard proper Gaussian vectors, and set
\begin{equation}
 B_{jj}=\norm{Z_j}_2,\qquad B_{j+1,j}=\norm{W_j}_2.
 \label{eq:bidiagonal}
\end{equation}
Their complex dimensions sum to $ab$.

\begin{lemma}[Gaussian bidiagonal law]\label{lem:bidiagonal}
The singular values of $B$ in \eqref{eq:bidiagonal} have the same joint law as those of $G$. Moreover,
\begin{equation}
 \norm{B}_F^2=\sum_j\norm{Z_j}_2^2+\sum_j\norm{W_j}_2^2
 \label{eq:energy}
\end{equation}
pointwise, so this equality in law holds jointly with the squared Frobenius norm.
\end{lemma}
\begin{proof}
Choose a measurable right unitary depending on the first row of $G$ which sends that row to its Euclidean norm followed by zeros. Conditional on the first row, the remaining rows stay independent standard Gaussian after the transformation, because their law is right-unitarily invariant. Their conditional law does not depend on the first row, which proves independence from the extracted norm.

Split the transformed remaining matrix into its first column $y$ and its trailing $(a-1)\times(b-1)$ block $H$. These objects and the first extracted norm are independent. A left unitary on the last $a-1$ rows sends $y$ to its norm followed by zeros. Conditional invariance again leaves $H$ standard Gaussian and independent of both extracted norms. Their complex dimensions are $b$ and $a-1$.

Repeat on the trailing block. Right rotations act only on the remaining columns; each subsequent left rotation acts below its current pivot row and hence preserves the preceding subdiagonal entry. Thus every entry already extracted is preserved. The diagonal radii have dimensions $b,b-1,\ldots,b-a+1$ and the subdiagonal radii have dimensions $a-1,\ldots,1$. All are independent. Every transformation preserves singular values, while \eqref{eq:energy} follows by summing the squared entries of the final matrix.
\end{proof}

\begin{theorem}[Simultaneous norm representation]\label{thm:representation}
There is one positively homogeneous map $\mathcal B:\C^{ab}\to\C^{a\times b}$, given by \eqref{eq:blocks}--\eqref{eq:bidiagonal}, with the following properties.
For every unitarily invariant norm $\nu$, the function $\widetilde\nu=\nu\circ\mathcal B$ is an unconditional complex norm on $\C^{ab}$. For any finite family $\nu_1,\ldots,\nu_m$, the vectors
\begin{equation}
 (\widetilde\nu_1(Z),\ldots,\widetilde\nu_m(Z),\norm{Z}_2^2)
 \quad\hbox{and}\quad
 (\nu_1(G),\ldots,\nu_m(G),\norm{G}_F^2)
 \label{eq:joint-law}
\end{equation}
have the same law. Independent copies of the construction give the corresponding statement on \eqref{eq:space}. The inverse image of any invariant convex set on that space is complete Reinhardt. The same inverse-image statement holds for invariant Borel sets downward closed under blockwise weak majorization.
\end{theorem}
\begin{proof}
Let $h$ be the restriction of $\nu$ to the bidiagonal subspace, regarded as a norm of its scalar entries. Lemma~\ref{lem:forest} makes $h$ unconditional and coordinatewise nondecreasing on the positive orthant. If $v=(v_e)_e$ denotes the Gaussian blocks, then
\[
 \widetilde\nu(v+v')
 =h((\norm{v_e+v'_e}_2)_e)
 \le h((\norm{v_e}_2+\norm{v'_e}_2)_e)
 \le\widetilde\nu(v)+\widetilde\nu(v').
\]
Absolute homogeneity and definiteness follow directly. Decreasing any scalar coordinate magnitude decreases its block radius, so the unit ball is complete Reinhardt. The same phase-contraction argument applies to membership in an invariant convex set, one block at a time; no gauge is needed for this assertion. For a set downward closed under blockwise weak majorization, use the final assertion of Lemma~\ref{lem:forest}. Lemma~\ref{lem:bidiagonal} proves the simultaneous law and energy statement.
\end{proof}

Thus the transformation is common to the entire family of norms. No choice of singular vectors or separate probability space is required for different norm tests. The absence of cycles is used exactly where independent coordinate contraction is deduced from matrix invariance.

\section[Entropy tensorization and dilation]{Entropy tensorization and the dilation proof}
\label{sec:entropy}

We include the entropy argument of the unconditional theorem with the normalization used here. If $X$ is exponential of rate one and $u\ge0$, then
\begin{equation}
 \Ent 1_{\{X>u\}}=ue^{-u}
 =\E[1_{\{X>u\}}(X-1)].
 \label{eq:exp-identity}
\end{equation}
Entropy is convex and positively homogeneous on nonnegative functions, and hence subadditive. A bounded nonnegative increasing function is a constant plus a nonnegative Stieltjes integral of upper-interval indicators. Approximation by increasing simple functions in \eqref{eq:exp-identity} therefore gives
\begin{equation}
 \Ent h(X)\le\E[h(X)(X-1)].
 \label{eq:exp-entropy}
\end{equation}
Entropy tensorization for product probabilities, applied conditionally in every coordinate, yields
\begin{equation}
 \Ent f(Z)\le\E[f(Z)(\norm{Z}_2^2-N)]
 \label{eq:unconditional-entropy}
\end{equation}
whenever $f$ is invariant under coordinate phases and increases with coordinate magnitudes. This is the entropy inequality in \cite[Lemma 2]{NT13}. Tensorization itself follows by the conditional entropy chain rule and convexity of entropy under averaging; successive application gives the sum of the one-coordinate conditional entropies.

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
Pull $F$ back by the independent bidiagonal constructions. Lemma~\ref{lem:forest}, applied to all Ky Fan sums, shows that this pullback increases with every scalar coordinate magnitude. Theorem~\ref{thm:representation} preserves its joint law with the energy, so \eqref{eq:unconditional-entropy} becomes \eqref{eq:entropy}. Truncation proves the stated unbounded extension: the negative part of $F\log F$ is uniformly bounded, and the weighted first-moment hypothesis gives dominated convergence for the right side.

For optimality, take $F_t(G)=e^{t\norm{G}_F^2}$, $0<t<1$. Since $\norm{G}_F^2$ is gamma with shape $N$ and rate one,
\[
 \E F_t=(1-t)^{-N},\qquad
 \frac{\Ent F_t}{\E[F_t(\norm{G}_F^2-N)]}
 =1+\frac{1-t}{t}\log(1-t)\longrightarrow1
\]
as $t\uparrow1$. The bounded functions $\min(F_t,M)$ belong to the same class and converge in both quantities for fixed $t$. Thus any smaller constant already fails in the bounded class for the fixed space $E$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and \ref{thm:sets}]
For every set $K$ in Theorem~\ref{thm:sets}, its complete Reinhardt inverse image has coordinatewise increasing complement indicator. Apply \eqref{eq:unconditional-entropy} to this indicator and transfer the energy to obtain, with $q=\gamma_N(K^c)$,
\begin{equation}
 \int_{K^c}(\norm{z}_2^2-N)\,d\gamma_N(z)\ge-q\log q.
 \label{eq:complement-entropy}
\end{equation}
For $K_r=\{z:\nu(z)\le r\}$, differentiating the Gaussian density after $z=rw$ gives
\begin{equation}
 \frac r2\frac{d}{dr}\gamma_N(K_r)
 =\int_{K_r^c}(\norm{z}_2^2-N)\,d\gamma_N(z).
 \label{eq:dilation-derivative}
\end{equation}
Differentiation is justified locally in $r>0$ by a Gaussian integrable majorant. If $\psi(r)=-\log q(r)$, then \eqref{eq:complement-entropy} and \eqref{eq:dilation-derivative} give $r\psi'(r)\ge2\psi(r)$. Integration proves \eqref{eq:tail}.

The calculation also applies to every dilation of any Borel set $K$ in Theorem~\ref{thm:sets}. After the change of variables $z=rw$, differentiation acts only on $r^{2N}e^{-r^2\norm{w}^2}$ over the fixed measurable domain. A Gaussian integrable majorant on each compact interval of positive radii justifies it without boundary regularity or boundedness. The cases of measure zero and one are immediate. A unit complex Gaussian coordinate has tail $e^{-r^2}$, so the differential inequality integrates to \eqref{eq:S} for the matching cylinder.
\end{proof}

\section{All moments, powers, and logarithms}
\label{sec:moments}

Let $\xi=|g|$ for one standard proper complex Gaussian scalar. Its tail is $e^{-r^2}$, and
\begin{equation}
 \E\xi^p=\Gamma(1+p/2)\quad(p>-2),\qquad
 \E\log\xi=-\gamma_{\mathrm E}/2,
 \label{eq:rayleigh-moments}
\end{equation}
where $\gamma_{\mathrm E}$ is Euler's constant.

\begin{theorem}[Normalized moments and convex orders]\label{thm:moments}
For every invariant norm $R$ in Theorem~\ref{thm:main}, including an invariant norm on \eqref{eq:space}, or every correlated-pair maximum in Theorem~\ref{thm:pair}, set
\[
 c_p=\left(\frac{\E R^p}{\Gamma(1+p/2)}\right)^{1/p}\quad(p>-2,\ p\ne0),
 \qquad c_0=\exp(\E\log R+\gamma_{\mathrm E}/2).
\]
Then $c_p$ is nonincreasing on $(-2,\infty)$, and
\begin{equation}
 R^p\cx(c_p\xi)^p\quad(p>-2,\ p\ne0),
 \qquad \log R\cx\log(c_0\xi).
 \label{eq:power-orders}
\end{equation}
In particular, for $0<p<q$,
\begin{equation}
 (\E R^q)^{1/q}\le
 \frac{\Gamma(1+q/2)^{1/q}}{\Gamma(1+p/2)^{1/p}}
 (\E R^p)^{1/p}.
 \label{eq:moment-comparison}
\end{equation}
The constant is optimal uniformly over the stated class of matrix sizes and norms.
\end{theorem}
\begin{proof}
Equation~\eqref{eq:tail} says that, for every $c>0$, the difference $F_R-F_{c\xi}$ changes sign at most once, from negative to positive. Indeed its sign is the sign of
$-\log q(r)/r^2-c^{-2}$.
An increasing transformation preserves this crossing direction. A decreasing transformation reverses both the order of the arguments and the sign of the CDF difference, and hence preserves the crossing direction as well.

After applying $r\mapsto r^p$ or $r\mapsto\log r$, choose $c$ so that the first moments match. For two integrable variables whose CDFs cross in this direction and whose means agree, the first is below the second in convex order. To see this, above the crossing integrate the ordered upper tails, and below the crossing use equality of means and the ordered lower tails. This proves \eqref{eq:power-orders}. The moments and logarithmic expectations exist because every finite-dimensional norm is comparable with Euclidean norm; the range $p>-2$ is imposed by the Rayleigh reference.

For $0<p<q$, apply the convex power $x^{q/p}$ to \eqref{eq:power-orders}. For $p<q<0$, apply its concave power $x^{q/p}$ and then raise the resulting inequality to the negative exponent $1/q$. For $p<0<q$, use the convex negative power $x^{q/p}$. These arguments give $c_q\le c_p$ in each case. Dominated convergence of moment derivatives gives the displayed value at zero. Finally $a=b=1$ is Rayleigh, and attains the constant in \eqref{eq:moment-comparison}.
\end{proof}

\begin{corollary}[Convex comparison with an exponential]\label{cor:exponential}
For every such $R$,
\begin{equation}
 \frac{R^2}{\E R^2}\cx X,\qquad X\sim\operatorname{Exp}(1).
 \label{eq:exp-order}
\end{equation}
Consequently, for every real $\theta<1$,
\begin{equation}
 \E\exp\left(\theta\frac{R^2}{\E R^2}\right)\le\frac1{1-\theta}.
 \label{eq:mgf}
\end{equation}
Also $R\cx(2\E R/\sqrt\pi)\xi$. All convex test functions in these comparisons are allowed, with extended expectations.
\end{corollary}
\begin{proof}
Take $p=2$ and $p=1$ in \eqref{eq:power-orders}. The exponential test is convex for either sign of $\theta$.
\end{proof}

The moment constant is sharp uniformly over dimensions. The functional constant in Theorem~\ref{thm:entropy} has the stronger property of being optimal even when the dimensions and blocks are fixed. Section~\ref{sec:nuclear-proof} determines the sharper, fixed-dimensional comparator for nuclear norms.

\section[Gamma and beta-Laguerre laws]{Gamma products and beta-Laguerre ensembles}
\label{sec:gamma}

For $\alpha>0$, write $F_\alpha$ for the CDF of a gamma variable of shape $\alpha$ and rate one. Its density is $x^{\alpha-1}e^{-x}/\Gamma(\alpha)$ on $(0,\infty)$. A subset of the positive orthant is an \emph{ideal} if it is closed under decreasing its coordinates.

\begin{lemma}[Heterogeneous gamma products]\label{lem:gamma-product}
Let $X_e$ be independent gamma variables with shapes $\alpha_e\ge\kappa\ge1$. For every Borel ideal $D$ and $t\ge1$,
\begin{equation}
 \Prob(X\in tD)\ge
 F_\kappa\left(tF_\kappa^{-1}(\Prob(X\in D))\right).
 \label{eq:gamma-product}
\end{equation}
Moreover, if every $\alpha_e\ge1$, every bounded nonnegative increasing $f$ satisfies
\begin{equation}
 \Ent f(X)\le\E\left[f(X)\left(\sum_eX_e-\sum_e\alpha_e\right)\right].
 \label{eq:gamma-entropy}
\end{equation}
\end{lemma}
\begin{proof}
The common-shape case of \eqref{eq:gamma-product} is the product-gamma $S$-inequality of Nayar and Tkocz \cite[Corollary 1]{NT14}, restricted from symmetric ideals to the positive orthant. To pass to different shapes, set $h_e=F_{\alpha_e}^{-1}\circ F_\kappa$. We claim
\begin{equation}
 h_e(tx)\le t h_e(x)\quad(t\ge1).
 \label{eq:gamma-quantile}
\end{equation}
For $\alpha>\kappa$, the density ratio of $\operatorname{Gamma}(\alpha,1)$ to $c\operatorname{Gamma}(\kappa,1)$ is a positive constant times
$x^{\alpha-\kappa}e^{-(1-c^{-1})x}$.
If $c\le1$, the ratio increases and gives stochastic domination. If $c>1$, its logarithm is strictly concave and the ratio tends to zero at both endpoints. Normalization makes the density difference have signs negative, positive, negative, and the CDF difference has exactly one crossing from negative to positive. Varying $c$ says that $h_e(x)/x$ is nonincreasing, proving \eqref{eq:gamma-quantile}. For $\alpha=\kappa$, the map is the identity.

Let $D'=h^{-1}(D)$, with $h$ acting coordinatewise. If $y\in D'$ then $h(ty)\le th(y)\in tD$, so $tD'\subset h^{-1}(tD)$. Apply the common-shape inequality to $D'$ to obtain \eqref{eq:gamma-product}.

For \eqref{eq:gamma-entropy}, a gamma density with $\alpha\ge1$ has increasing hazard $p(u)/Q(u)$, where $Q$ is its survival function. This follows directly from
\[
 \frac{Q(u)}{p(u)}=\int_0^\infty(1+v/u)^{\alpha-1}e^{-v}\,dv,
\]
which decreases in $u$ when $\alpha\ge1$. Thus
\[
 -Q(u)\log Q(u)\le u p(u)
 =\int_u^\infty(x-\alpha)p(x)\,dx.
\]
The last equality follows by integrating the derivative of $x p(x)$. Stieltjes decomposition and entropy tensorization now give \eqref{eq:gamma-entropy}. If $0<\alpha<1$, the hazard is strictly decreasing, and the upper-interval indicator inequality reverses. Hence this hypothesis is necessary for the unrestricted monotone-function entropy assertion.
\end{proof}

Let $a\ge2$ and consider the beta-Laguerre law
\begin{equation}
 C\prod_{i<j}|\lambda_i-\lambda_j|^\beta
 \prod_{i=1}^a\lambda_i^{A_0-1-\beta(a-1)/2}
 e^{-\sum_i\lambda_i}\,d\lambda,
 \qquad \lambda_i>0.
 \label{eq:laguerre-density}
\end{equation}
Assume
\begin{equation}
 \kappa:=\min\{\beta/2,\ A_0-\beta(a-1)/2\}\ge1.
 \label{eq:kappa}
\end{equation}
For $a=1$, the same statements use $\kappa=A_0\ge1$, with no restriction on $\beta$.

\begin{theorem}[Spectral dilation for beta-Laguerre laws]\label{thm:laguerre}
Let $R=\Phi(\sqrt{\lambda_1},\ldots,\sqrt{\lambda_a})$ for any symmetric gauge norm $\Phi$, under \eqref{eq:laguerre-density} and \eqref{eq:kappa}. Set $\rho_\kappa=\sqrt{X}$ with $X\sim\operatorname{Gamma}(\kappa,1)$, so $\rho_\kappa=\chi_{2\kappa}/\sqrt2$. Then
\begin{equation}
 r\longmapsto\frac{F_{\rho_\kappa}^{-1}(F_R(r))}{r}
 \quad\hbox{is nondecreasing}.
 \label{eq:laguerre-quantile}
\end{equation}
All conclusions of Theorem~\ref{thm:moments} hold with $\xi$ replaced by $\rho_\kappa$, with moment factor $\Gamma(\kappa+p/2)/\Gamma(\kappa)$ and range $p>-2\kappa$. In particular,
\begin{equation}
 \frac{R^2}{\E R^2}\cx\frac{X}{\kappa},\qquad
 \E e^{\theta R^2/\E R^2}\le(1-\theta/\kappa)^{-\kappa}\quad(\theta<\kappa).
 \label{eq:laguerre-order}
\end{equation}
For bounded nonnegative spectral functions increasing under weak majorization of singular values,
\begin{equation}
 \Ent F\le\E\left[F\left(\sum_i\lambda_i-aA_0\right)\right].
 \label{eq:laguerre-entropy}
\end{equation}
\end{theorem}
\begin{proof}
The bidiagonal model of Dumitriu and Edelman \cite[Section 3]{DE02}, after division by $\sqrt2$, has independent squared entries of shapes
\[
 \alpha_{jj}=A_0-\frac\beta2(j-1),\qquad
 \alpha_{j+1,j}=\frac\beta2(a-j).
\]
Their sum is $aA_0$, their minimum is \eqref{eq:kappa}, and the eigenvalues of $BB^*$ have law \eqref{eq:laguerre-density}. By Lemma~\ref{lem:forest}, the set of squared bidiagonal entries on which $\Phi(s(B))\le r$ is an ideal. Multiplying $r$ by $t$ scales that ideal by $t^2$. Lemma~\ref{lem:gamma-product} therefore gives the matching $\rho_\kappa$ comparison and \eqref{eq:laguerre-quantile}.

The one-crossing proof from Section~\ref{sec:moments} applies without change. At zero the normalized scale is $\exp(\E\log R-\psi(\kappa)/2)$, where $\psi$ is the logarithmic derivative of $\Gamma$. Since $R$ is comparable with the Euclidean norm of all the bidiagonal entries, its negative moments exist throughout the reference range. Finally \eqref{eq:gamma-entropy}, the forest monotonicity, and $\sum X_e=\Tr BB^*$ prove \eqref{eq:laguerre-entropy}.
\end{proof}

The complex Wishart case is $\beta=2$, $A_0=b$, and $\kappa=1$ when $a\ge2$. Quaternion Wishart singular values have $\beta=4$ and admit $\kappa=2$, giving a $\chi_4$ comparator. The parameter condition in \eqref{eq:kappa} describes the full range provided by these independent-gamma arguments; no necessity for the spectral comparison outside this range is asserted.

\section[Nuclear norms and their chi comparator]{The maximal comparator for nuclear norms}
\label{sec:nuclear-proof}

We now retain the stronger comparison available when the norm is nuclear. In this section $H$ has independent standard \emph{real coordinates}: over $\R$ its entries are $N(0,1)$, and over $\C$ each entry is $X+iY$ with independent $X,Y\sim N(0,1)$. Thus $H=\sqrt2G$ in the proper complex normalization used earlier. Let $a\le b$, and put
\begin{equation}
 \begin{array}{c|cc}
 & \R & \C\\ \hline
 N & ab & 2ab\\
 D & a(a+1)/2-1 & a^2-1\\
 m_*:=N-D & ab-a(a+1)/2+1 & 2ab-a^2+1.
 \end{array}
 \label{eq:nuclear-dimensions}
\end{equation}
Here $D$ is the real dimension of the trace-zero self-adjoint $a\times a$ matrices. The chi law with arbitrary real parameter $m>0$ has density proportional to $r^{m-1}e^{-r^2/2}$ for $r>0$.

\begin{theorem}[Sharp nuclear-norm dilation]\label{thm:nuclear}
Let $R=\norm{H}_*$. For every $0<m\le m_*$,
\begin{equation}
 r\longmapsto\frac{F_{\chi_m}^{-1}(F_R(r))}{r}
 \quad\hbox{is nondecreasing}.
 \label{eq:nuclear-quantile}
\end{equation}
For every $m>m_*$ this monotonicity fails. For integers $1\le m\le N$, the equivalent geometric statement is the Gaussian dilation comparison of the nuclear norm ball with a Euclidean cylinder whose bounded factor has dimension $m$. In particular,
\begin{equation}
 R\cx\frac{\E R}{\E\chi_m}\chi_m\qquad(0<m\le m_*).
 \label{eq:nuclear-cx}
\end{equation}
\end{theorem}

The proof separates the trace from the trace-zero shape of $S=(HH^*)^{1/2}$. The shape density has a convex potential invariant under conjugation. Its symmetry removes the mean of the gradient in a Poincar\'e argument, yielding the variance bound that determines $m_*$.

\begin{lemma}[Invariant variance bound]\label{lem:variance}
Let a compact orthogonal group act on a real Euclidean space of dimension $D$ with no nonzero fixed vectors. Let $W$ be a proper lower semicontinuous convex invariant function whose effective domain has nonempty interior. For $z>0$ let
\[
 d\mu_z(x)=Z_z^{-1}e^{-z\norm{x}^2-W(x)}\,dx.
\]
For invariant functions $f$ in the relevant Sobolev space,
\begin{equation}
 \Var_{\mu_z} f\le\frac1{4z}\int\norm{\nabla f}^2\,d\mu_z.
 \label{eq:invariant-poincare}
\end{equation}
Consequently, with $T(x)=\norm{x}^2$,
\begin{equation}
 \E_zT\le\frac D{2z},\qquad
 \Var_zT\le\frac{\E_zT}{z}\le\frac D{2z^2}.
 \label{eq:shape-estimates}
\end{equation}
\end{lemma}
\begin{proof}
First take $W$ smooth. Set $V=z\norm{x}^2+W$ and $L=\Delta-\nabla V\cdot\nabla$. The ordinary Brascamp--Lieb/Poincar\'e estimate has constant $(2z)^{-1}$. Solve $-Lu=f-\E f$ on the mean-zero subspace and average $u$ over the group. The averaged solution is invariant, so $\E\nabla u=0$. Applying ordinary Poincar\'e to every coordinate of its gradient gives
\[
 \int\norm{\nabla^2u}_F^2\,d\mu_z\ge2z\int\norm{\nabla u}^2\,d\mu_z.
\]
The integrated Bochner identity and $\nabla^2V\succeq2zI$ imply
\[
 \Var f=\int(Lu)^2\,d\mu_z
 \ge4z\int\norm{\nabla u}^2\,d\mu_z.
\]
Integration by parts followed by Cauchy--Schwarz now proves \eqref{eq:invariant-poincare}. Also $\E X=0$ by invariance. Coordinate Poincar\'e gives $\E\norm{X}^2\le D/(2z)$, and applying \eqref{eq:invariant-poincare} to $T$ proves \eqref{eq:shape-estimates}.

For extended-valued $W$, take its Moreau envelopes followed by convolution with radial smooth mollifiers. These operations preserve convexity and invariance. Haar averaging shows that zero minimizes $W$ and its approximants; normalize each minimum to zero. The approximating densities and their polynomial moments are then dominated by a constant times $e^{-z\norm{x}^2}$. Their normalizing constants converge to a positive value, and the estimates for $T$ pass by dominated convergence. Sobolev approximation gives the stated inequality for $f$. This also handles a convex domain through the value $+\infty$ outside it. The invariant Bochner method has the primary antecedent \cite{BCE13}.
\end{proof}

\subsection{The positive square-root density}

Write $\beta=1$ over $\R$ and $\beta=2$ over $\C$. The Wishart density of $Q=HH^*$ is proportional to
\[
 e^{-\Tr Q/2}(\det Q)^{\beta(b-a+1)/2-1}.
\]
The derivative of $S\mapsto S^2$ sends $Z$ to $SZ+ZS$. At a diagonal $S$ its eigenvalues are $2s_i$ in the diagonal directions and $s_i+s_j$, each with real multiplicity $\beta$, in the off-diagonal directions. Its real Jacobian is
$2^a\det S\prod_{i<j}(s_i+s_j)^\beta$.
Hence $S=Q^{1/2}$ has density
\begin{equation}
 C e^{-\Tr S^2/2}h(S),\qquad
 h(S)=(\det S)^{\beta(b-a+1)-1}\prod_{i<j}(s_i+s_j)^\beta.
 \label{eq:root-density}
\end{equation}
On the real or complex exterior square define the additive action
$S^{[2]}(u\wedge v)=Su\wedge v+u\wedge Sv$.
It is linear in $S$, positive definite when $S$ is, and has eigenvalues $s_i+s_j$. Thus
\[
 h(S)=(\det S)^{\beta(b-a+1)-1}\det(S^{[2]})^\beta.
\]
The exponents are nonnegative in both cases. Concavity of log determinant proves that $-\log h$ is convex. The function is conjugation invariant and homogeneous of degree $N-D-1$.

Since $R=\Tr S$, write
\[
 S=r(I_a/a+X),\qquad \Tr X=0,\qquad I_a/a+X\succeq0.
\]
The trace-zero matrices form a $D$-dimensional Euclidean space. Conjugation has no nonzero fixed vector there. The set
$\mathcal D=\{X:\Tr X=0,\ I_a/a+X\succeq0\}$ is compact and convex. Define
\begin{equation}
 F(z)=\int_{\mathcal D}h(I_a/a+X)e^{-z\norm{X}_F^2}\,dX.
 \label{eq:shape-transform}
\end{equation}
Lemma~\ref{lem:variance} applies to $-\log h(I_a/a+X)$, extended by $+\infty$. Differentiation under the integral gives
\begin{equation}
 -\frac{d}{dz}\log F(z)=\E_zT\le\frac D{2z},\qquad
 \frac{d^2}{dz^2}\log F(z)=\Var_zT\le\frac D{2z^2}.
 \label{eq:F-bounds}
\end{equation}
The trace-shape Jacobian contributes $r^D$. Homogeneity and
$\Tr S^2=r^2/a+r^2\norm{X}_F^2$ yield
\begin{equation}
 f_R(r)=C r^{N-1}e^{-r^2/(2a)}F(r^2/2).
 \label{eq:nuclear-density}
\end{equation}

\subsection{The likelihood-ratio argument}

Compare $R^2/2$ with $c^2\chi_m^2/2$. Their density ratio has the form
\begin{equation}
 L(z)=C_{c,m}z^{(N-m)/2}
 e^{-(1/a-1/c^2)z}F(z).
 \label{eq:likelihood}
\end{equation}
When $m\le N-D$, \eqref{eq:F-bounds} gives
\begin{equation}
 (\log L)''(z)\le-\frac{N-m-D}{2z^2}\le0.
 \label{eq:likelihood-concavity}
\end{equation}
If $c\le\sqrt a$, then also
\[
 (\log L)'(z)\ge\frac{N-m-D}{2z}+\frac1{c^2}-\frac1a\ge0.
\]
This proves stochastic domination of $c\chi_m$ by $R$.

Suppose $a\ge2$ and $c>\sqrt a$. Since $F(0)>0$ and $(N-m)/2\ge D/2>0$, $L(z)\to0$ at zero. At infinity, Laplace's method at the interior point $X=0$ gives
\begin{equation}
 F(z)=h(I_a/a)(\pi/z)^{D/2}(1+O(z^{-1})).
 \label{eq:shape-asymptotic}
\end{equation}
Thus $L(z)\to0$ also at infinity. A log-concave density ratio with these endpoints exceeds one on exactly one interval. Its density difference has signs negative, positive, negative. The CDF difference starts negative, increases through the middle interval, and is positive near infinity because the remaining tail integral is negative. It therefore has exactly one crossing, from negative to positive. Transforming back by $r=\sqrt{2z}$ preserves the crossing.

For $a=1$, $R=\chi_N$, and the same conclusions follow directly from the chi density ratio. The crossing statement for every $c$ is equivalent to \eqref{eq:nuclear-quantile}. Matching means and integrating tails proves \eqref{eq:nuclear-cx}.

\section{Sharpness of the nuclear comparator}
\label{sec:sharpness}

Equations~\eqref{eq:nuclear-density} and \eqref{eq:shape-asymptotic} show
\begin{equation}
 f_R(r)=C r^{m_*-1}e^{-r^2/(2a)}(1+O(r^{-2})),\qquad
 \Prob(R>r)=C' r^{m_*-2}e^{-r^2/(2a)}(1+O(r^{-2})).
 \label{eq:nuclear-tail}
\end{equation}
The expansion follows from smoothness and positivity of $h$ near $I_a/a$; terms odd in the centered local coordinates integrate to zero, and the complement of a fixed neighborhood is exponentially small. For $a=1$, \eqref{eq:nuclear-tail} is the usual chi tail.

Let $q_m(r)=F_{\chi_m}^{-1}(F_R(r))$. Equate \eqref{eq:nuclear-tail} with the chi tail
$C_mq^{m-2}e^{-q^2/2}(1+O(q^{-2}))$ and take logarithms. This gives
\begin{equation}
 \frac{q_m(r)}r=
 \frac1{\sqrt a}+\sqrt a\,(m-m_*)\frac{\log r}{r^2}+O(r^{-2}).
 \label{eq:quantile-asymptotic}
\end{equation}
For $m>m_*$ the ratio approaches its limit from above, so it cannot be nondecreasing. This proves the necessity in Theorem~\ref{thm:nuclear} without differentiating an asymptotic remainder.

The stronger nuclear parameter is consistent with the general invariant-norm theorem: the former specifies the norm and exploits the full trace-zero shape potential. For a standard proper complex matrix, the factor $1/\sqrt2$ in its norm changes scales but leaves the maximal chi parameter unchanged.

\begin{corollary}[All nuclear power comparisons at the maximal parameter]\label{cor:nuclear-powers}
For $R=\norm{H}_*$ and $m=m_*$, set
\[
 d_p=\left(\frac{\E R^p}{\E\chi_m^p}\right)^{1/p}\quad(p>-m,\ p\ne0),
 \qquad d_0=\exp(\E\log R-\E\log\chi_m).
\]
Then $d_p$ is nonincreasing, $R^p\cx(d_p\chi_m)^p$, and
$\log R\cx\log(d_0\chi_m)$. In particular, with $X\sim\operatorname{Gamma}(m/2,1)$,
\begin{equation}
 \frac{R^2}{\E R^2}\cx\frac{2X}{m},\qquad
 \E e^{\theta R^2/\E R^2}\le(1-2\theta/m)^{-m/2}\quad(\theta<m/2),
 \label{eq:nuclear-power-mgf}
\end{equation}
and $\Var(R^2)\le2(\E R^2)^2/m$.
\end{corollary}
\begin{proof}
Apply the one-crossing proof of Theorem~\ref{thm:moments} to Theorem~\ref{thm:nuclear}. The reference negative moments exist for $p>-m$; the norm itself has negative moments for $p>-N$, and $m\le N$. The final assertions follow from the exponential and square tests.
\end{proof}

\section[Matrix convex order]{A Gaussian matrix convex-order consequence}
\label{sec:orbital}

The nuclear comparison has a vector-valued consequence at every rectangular size. Let $G_{r,k}$ be a real Gaussian matrix with independent $N(0,1)$ entries, or a complex Gaussian matrix with independent standard proper entries. Let $g_k$ be the corresponding Gaussian vector, and let $U$ be an independent uniform unit vector in the source space. Set
\begin{equation}
 c_{r,k}=\frac{\E\norm{G_{r,k}}_*}{\E\norm{g_k}_2}.
 \label{eq:orbital-constant}
\end{equation}

\begin{corollary}[Spherical rank-one comparison]\label{cor:orbital}
For real convex functions of the matrix entries,
\begin{equation}
 G_{r,k}\cx c_{r,k}U g_k^*,
 \label{eq:matrix-convex-order}
\end{equation}
where $*$ means transpose over $\R$ and conjugate transpose over $\C$. The scale $c_{r,k}$ is the smallest possible.
\end{corollary}
\begin{proof}
Average a convex test $f$ over the left and right orthogonal or unitary groups. Both laws in \eqref{eq:matrix-convex-order} are invariant, so it suffices to treat the resulting invariant convex function $\bar f$.

Let $e$ be a fixed rank-one matrix of nuclear norm one and put $h(t)=\bar f(te)$ for $t\ge0$. Convexity makes $h$ convex, and invariance under $e\mapsto-e$ makes it nondecreasing. If $M$ has nuclear norm $s>0$, its singular-value decomposition expresses $M/s$ as a convex combination of rank-one unit matrices, all in the orbit of $e$. Therefore $\bar f(M)\le h(s)$.

The maximal nuclear parameter in Theorem~\ref{thm:nuclear} is at least $k$ over $\R$ and at least $2k$ over $\C$. To verify this, take $a=\min(r,k)$ and $b=\max(r,k)$: over $\R$, $m_*-b=(a-1)b-a(a+1)/2+1\ge0$; over $\C$, $m_*-2b=(a-1)(2b-a-1)\ge0$. Consequently,
\[
 \norm{G_{r,k}}_*\cx c_{r,k}\norm{g_k}_2.
\]
It follows that
\[
 \E\bar f(G_{r,k})\le\E h(\norm{G_{r,k}}_*)
 \le\E h(c_{r,k}\norm{g_k}_2)
 =\E\bar f(c_{r,k}Ug_k^*).
\]
The nuclear norm test forces $c\ge c_{r,k}$, proving optimality.
\end{proof}

\section{Correlated Gaussian pairs}
\label{sec:pair}

The dependence term in Proposition~\ref{prop:mixture} can be controlled completely
for two Gaussian coordinates. The useful tensorization is over independent
Poisson variables.

\begin{theorem}[Arbitrary correlated pairs]\label{thm:pair}
Let $(Z_1,Z_2)$ be any nonzero centered proper complex Gaussian pair,
let $c_1,c_2>0$, and set
$R=\max\{|Z_1|/c_1,|Z_2|/c_2\}$ and $Q(s)=\Prob(R^2>s)$.
Then, for every $s>0$,
\begin{equation}
 Q(ts)\le Q(s)^t\quad(t\ge1),\qquad
 Q(ts)\ge Q(s)^t\quad(0<t\le1).
 \label{eq:pair-S}
\end{equation}
There is no restriction on the covariance, including singular covariance.
Both comparisons are strict for $t\ne1$ when the covariance has rank two;
rank-one covariance gives equality throughout. All moment and convex-order
conclusions of Theorem~\ref{thm:moments} therefore apply to $R$.
If both variances are positive and the squared absolute correlation is
$\eta\in(0,1)$, put
\[
 b_i=c_i^2/\E|Z_i|^2,\qquad
 x_i=sb_i/(1-\eta).
\]
For independent $N_i\sim\operatorname{Pois}(x_i)$ and $L=\min(N_1,N_2)$,
\begin{equation}
 -sQ'(s)+Q(s)\log Q(s)
 \ge-\log\eta\,\E[\eta^L L1_{\{N_1=N_2\}}]>0.
 \label{eq:pair-remainder}
\end{equation}
The expectation equals
\[
 e^{-(x_1+x_2)}\sqrt{\eta x_1x_2}\,
 I_1(2\sqrt{\eta x_1x_2}),
 \qquad
 I_1(2u)=\sum_{j\ge0}\frac{u^{2j+1}}{j!(j+1)!}.
\]
\end{theorem}

\begin{lemma}[Poisson entropy]\label{lem:poisson-entropy}
For independent $N_i\sim\operatorname{Pois}(x_i)$ and a positive function $f$,
write $f_i(n)=f(n+e_i)$. Then
\begin{equation}
 \Ent f(N)\le
 \sum_i x_i\E\left[f_i\log\frac{f_i}{f}-f_i+f\right].
 \label{eq:poisson-entropy}
\end{equation}
The inequality holds with extended right side.
\end{lemma}
\begin{proof}
This is Wu's sharp modified logarithmic Sobolev inequality \cite{Wu00}.
The finite-product case also has a short proof.
For a Bernoulli variable of parameter $p$ with positive function values
$u,v$, the tangent inequality for $x\log x$ at $u$ gives
\[
 \Ent_{\operatorname{Bern}(p)}(u,v)
 \le p[v\log(v/u)-v+u].
\]
Apply entropy tensorization to $n$ Bernoulli variables of parameter $x/n$,
with a function of their sum. The right side is $x$ times the expectation
of the displayed remainder at a sum of $n-1$ such variables. The Poisson
limit proves the scalar case for bounded functions bounded away from zero.
Truncation and positive regularization give the general case, and
tensorization gives \eqref{eq:poisson-entropy}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Normalize the marginal variances and remove the phase of the correlation.
For $0<\eta<1$, the Bessel expansion of the joint squared-modulus density
gives a geometric mixture:
\[
 \Prob(K=k)=(1-\eta)\eta^k,\qquad
 (|Z_1|^2,|Z_2|^2)\mid K=k
 \sim\operatorname{Gamma}(k+1,\text{ rate }(1-\eta)^{-1})^{\otimes2}.
\]
Here the coordinates are normalized to variance one. Indeed, the joint
density of their squared magnitudes is
\[
 \frac1{1-\eta}e^{-(u+v)/(1-\eta)}
 I_0\left(\frac{2\sqrt{\eta uv}}{1-\eta}\right),
\]
and the positive power series of $I_0$ gives exactly the mixture.
Since $F_{k+1}(x)=\Prob(\operatorname{Pois}(x)\ge k+1)$,
\[
 Q(s)=\E_K\Prob(\min(N_1,N_2)\le K)
 =\E_N\eta^{\min(N_1,N_2)}.
\]
Put $f=\eta^L$ and define
\[
 C=\sum_{i=1}^2x_i\E[f1_{\{N_i<N_{3-i}\}}],
 \qquad T=\E[fL1_{\{N_1=N_2\}}].
\]
A forward increment changes the minimum precisely at a unique minimizing
coordinate. Thus $f_i=\eta f$ there and $f_i=f$ elsewhere, and
\[
 -sQ'(s)=(1-\eta)C.
\]
Poisson integration by parts changes the strict index into a weak one:
\[
 \eta C
 =\sum_{i=1}^2\E[N_if1_{\{N_i\le N_{3-i}\}}]
 =\E[fL]+T.
\]
Therefore \eqref{eq:poisson-entropy} reads
\[
 \eta\log\eta\,C-(\log\eta)T-Q\log Q
 \le(\eta\log\eta-\eta+1)C.
\]
In fact, if $\mathcal E_{\mathrm P}(f)$ denotes the nonnegative difference
between the right and left sides of \eqref{eq:poisson-entropy}, cancellation
gives the exact identity
\begin{equation}
 -sQ'(s)+Q(s)\log Q(s)
 =-\log\eta\,T+\mathcal E_{\mathrm P}(f).
 \label{eq:pair-decomposition}
\end{equation}
This proves \eqref{eq:pair-remainder}. Its strictness follows
already from the event $N_1=N_2=1$. Summing the common Poisson values
gives the displayed Bessel expression. Division by $Q$ and integration
give \eqref{eq:pair-S}. Independence and perfect correlation follow by
continuity in $\eta$; a zero marginal reduces to a scalar Gaussian.
For strictness in the independent case, put
$u=e^{-sb_1}$, $v=e^{-sb_2}$ and $q=u+v-uv$. Its differential deficit is
\[
 D(u,v)=-u(1-v)\log u-v(1-u)\log v+q\log q.
\]
For fixed $v\in(0,1)$, its endpoint values at $u=0,1$ are zero and
$D_{uu}=-v(1-v)/(u q)<0$, so $D>0$ in the interior.
Finally, for rank-one covariance both coordinates are multiples of one
proper Gaussian scalar, making $R$ exactly a scaled Rayleigh variable.
\end{proof}

The same calculation applies to any number of Poisson variables with
$f=\eta^{\min_iN_i}$. If $J$ is the number attaining the minimum $L$, then
the remainder is $-\log\eta\,\E[fL(J-1)]$.
The associated common-geometric gamma mixture is generally not a Gaussian
squared-modulus law in three or more coordinates; the pair theorem
therefore supplies no automatic induction on the number of Gaussian
coordinates.

\begin{corollary}[Independent block transfer]\label{cor:independent-blocks}
Let $R_1,\ldots,R_L$ be independent positive variables with continuous
strictly increasing CDFs on $(0,\infty)$, each satisfying
\eqref{eq:tail}. For any Borel set $D\subset[0,\infty)^L$ closed under
decreasing coordinates, write
$p(r)=\Prob((R_1,\ldots,R_L)\in rD)$.
Then
\[
 1-p(tr)\le(1-p(r))^{t^2}\quad(t\ge1).
\]
Thus the proved matrix-norm laws and correlated-pair maxima can be
combined independently under arbitrary such constraints.
\end{corollary}
\begin{proof}
Set $S_j=R_j^2$ and
$h_j=F_{S_j}^{-1}\circ F_{\operatorname{Exp}(1)}$.
The tail inequality says $h_j(tx)\le th_j(x)$ for $t\ge1$.
For the coordinatewise square of $D$, pull back by the map $h$.
The inclusion used in Lemma~\ref{lem:gamma-product} transfers the
product-exponential S-inequality to $(S_j)_j$; taking square roots gives
the assertion.
\end{proof}

\section[Covariance and multivariate IFRA]{A covariance obstruction for the functional extension}
\label{sec:covariance-obstruction}

The functional class in Theorem~\ref{thm:entropy} is larger than complement indicators of convex bodies. This distinction becomes essential under a change of Gaussian covariance.

\begin{proposition}\label{prop:correlation-obstruction}
Let $(Z_1,Z_2)$ be centered proper complex Gaussian with covariance
$\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)$, and set
\[
 q(r)=\Prob\{\max(|Z_1|,|Z_2|)>r,\ |Z_1|+|Z_2|>7r/4\}.
\]
Then
\begin{equation}
 q(r)=6\sqrt{2/\pi}\,r^{-1}e^{-13r^2/12}(1+O(r^{-2})).
 \label{eq:correlation-tail}
\end{equation}
Consequently $-\log q(r)/r^2$ is not nondecreasing. The analogue of \eqref{eq:entropy} for arbitrary covariance and every weak-majorization-increasing invariant function is false, including for positive definite covariance on a full matrix space.
\end{proposition}
\begin{proof}
The general boundary Laplace calculation
\eqref{eq:mifra-pair-tail}--\eqref{eq:mifra-pair-constants} below, at
$\rho=1/2$ and $c=7/4$, gives \eqref{eq:correlation-tail}.

It follows that
\[
 \frac{-\log q(r)}{r^2}=\frac{13}{12}
 +\frac{\log r-\log(6\sqrt{2/\pi})}{r^2}+O(r^{-4}),
\]
which approaches its limit from above. For $D=\diag(Z_1,Z_2)$, the function
$F_r(A)=1_{\{\norm{A}_{\mathrm{op}}>r,\ \norm{A}_*>7r/4\}}$
is invariant and increases under weak majorization. The covariance-dependent dilation score on the Gaussian pair is $Z^*\Sigma^{-1}Z-2$, and its expectation against $F_r$ is $-rq'(r)/2$. If the proposed entropy inequality held for every $r$, it would imply precisely the excluded monotonicity.

Finally add $\sqrt\varepsilon$ times an independent isotropic complex Gaussian matrix to $D$. The full matrix covariance becomes positive definite. At any fixed threshold where the entropy inequality is strict, represent both distributions on one larger standard Gaussian source. The complement indicators converge almost surely because the limiting boundary has zero probability. Their products with the source energy converge by dominated convergence. Unused independent coordinates have zero centered-score contribution in the limit. Thus the strict failure persists for sufficiently small $\varepsilon>0$.
\end{proof}

The sublevel set here is the union of the operator-norm ball of radius one and the nuclear-norm ball of radius $7/4$. It is not convex: diagonal matrices with entries $(1,1)$ and $(7/4,0)$ belong to the union, while their midpoint has operator norm $11/8$ and nuclear norm $15/8$. Thus the full convex-body question retains an essential hypothesis absent from this failed functional extension.

\subsection{IFRA and the exact limit of multivariate IFRA}
\label{sec:mifra-classification}

For a nonnegative random variable with survival function $Q$, the condition
$s\mapsto-\log Q(s)/s$ nondecreasing is called \emph{increasing failure
rate average}, or IFRA. Thus the correlated maximum results assert that
$\max_i|Z_i|^2/b_i$ is IFRA. The following stronger multivariate condition
has a precise boundary for Gaussian squared moduli.

Following Block and Savits \cite{BlockSavits82}, a nonnegative vector $T$
is \emph{multivariate IFRA}, abbreviated MIFRA, if
\begin{equation}
 (\E h(T))^\alpha\le\E[h(T/\alpha)^\alpha]
 \qquad(0<\alpha\le1)
 \label{eq:mifra-definition}
\end{equation}
for every continuous nonnegative coordinatewise nondecreasing function $h$.
In particular, if $g$ is increasing and positively homogeneous of degree
one, approximation of $\mathbf1_{\{g>s\}}$ by increasing continuous
functions gives
\begin{equation}
 \Prob(g(T)>s)^\alpha\le\Prob(g(T)>\alpha s).
 \label{eq:mifra-homogeneous-test}
\end{equation}
Consequently $g(T)$ is IFRA whenever its positive-level boundaries have
zero probability.

\begin{theorem}[MIFRA classification for Gaussian squared moduli]
\label{thm:mifra-gaussian-classification}
Let $Z$ be a centered proper complex Gaussian vector, possibly singular.
Then $(|Z_1|^2,\ldots,|Z_m|^2)$ is MIFRA if and only if, after permuting
coordinates, its covariance is block diagonal with every nonzero block
of rank one. Zero-variance coordinates may be included. In particular,
for positive definite covariance the property holds exactly when the
Gaussian coordinates are independent.
\end{theorem}

\begin{proof}
We first exclude every pair with correlation modulus strictly between
zero and one. Positive coordinate scalings preserve
\eqref{eq:mifra-definition}, so normalize both variances to one.
A phase rotation makes the correlation a real number $0<\rho<1$.
Fix $1+\rho<c<2$ and define
\begin{equation}
 g(x,y)=\min\left\{\max(x,y),
                 \frac{(\sqrt x+\sqrt y)^2}{c^2}\right\}.
 \label{eq:mifra-pair-test}
\end{equation}
This function is continuous, coordinatewise nondecreasing and positively
homogeneous of degree one. Write
\[
 q_{\rho,c}(r)=\Prob\bigl(\max(|Z_1|,|Z_2|)>r,
                          \ |Z_1|+|Z_2|>cr\bigr).
\]
We claim that
\begin{equation}
 q_{\rho,c}(r)
 =C_{\rho,c}\,r^{-1}e^{-\kappa_{\rho,c}r^2}
       \bigl(1+O(r^{-2})\bigr),
 \label{eq:mifra-pair-tail}
\end{equation}
where
\begin{equation}
 \begin{split}
 \kappa_{\rho,c}
 &=\frac{1+(c-1)^2-2\rho(c-1)}{1-\rho^2},\\
 C_{\rho,c}
 &=\frac{\sqrt{c-1}(1-\rho)\sqrt{1-\rho^2}}
 {\sqrt{\pi\rho}(2-c)(c-1-\rho)}>0.
 \end{split}
 \label{eq:mifra-pair-constants}
\end{equation}

Here is the full calculation. Integration of the joint Gaussian density
over its two phases gives the amplitude density
\[
 p_\rho(x,y)=\frac{4xy}{1-\rho^2}
     e^{-(x^2+y^2)/(1-\rho^2)}
     I_0\!\left(\frac{2\rho xy}{1-\rho^2}\right),\qquad x,y>0,
\]
where
$I_0(t)=(2\pi)^{-1}\int_0^{2\pi}e^{t\cos\theta}\,d\theta$.
The elementary Laplace expansion at $\theta=0$ is
$I_0(t)=e^t(2\pi t)^{-1/2}(1+O(t^{-1}))$.
On the branch $x>r$, $x+y>cr$, the quadratic rate
\[
 E(x,y)=\frac{x^2+y^2-2\rho xy}{1-\rho^2}
\]
has its unique minimum at $(r,(c-1)r)$. To see both the location and the
constant, use
\[
 x=r+u/r,\qquad y=(c-1)r+(w-u)/r,\qquad u,w\ge0.
\]
The condition $y\ge0$ is retained outside a neighborhood of the corner.
The expansion is exact in the form
\[
 E(x,y)=\kappa_{\rho,c}r^2+A u+B w+\frac{R(u,w)}{r^2},
\]
where
\[
 A=\frac{2(2-c)}{1-\rho}>0,\qquad
 B=\frac{2(c-1-\rho)}{1-\rho^2}>0,
\quad
 R(u,w)=\frac{u^2+(w-u)^2-2\rho u(w-u)}{1-\rho^2}\ge0.
\]
The Jacobian is $r^{-2}$, while the Bessel prefactor at the corner is
$2r\sqrt{c-1}/\sqrt{\pi\rho(1-\rho^2)}$. Hence this branch contributes
\[
 \frac{2\sqrt{c-1}}{\sqrt{\pi\rho(1-\rho^2)}\,AB}
       r^{-1}e^{-\kappa_{\rho,c}r^2}
       \bigl(1+O(r^{-2})\bigr).
\]
For completeness, restrict first to a small fixed neighborhood in
$(x/r,y/r)$, where $xy$ is bounded below by a positive constant times
$r^2$. There the Bessel error is uniformly $O(r^{-2})$.
The errors from the smooth prefactor and from
$e^{-R(u,w)/r^2}$ are bounded by $r^{-2}$ times polynomials in $u,w$.
Their integrals against $e^{-Au-Bw}$ are finite. The complement of this
neighborhood has a strictly larger quadratic rate by coercivity and the
unique minimizing corner; the elementary bound $I_0(t)\le e^t$ makes its
contribution exponentially smaller. These observations justify both the
extension to the full positive $u,w$ quadrant and the displayed remainder.

The second branch contributes the same amount. Their overlap $x,y>r$
has minimum rate $2/(1+\rho)$, which exceeds $\kappa_{\rho,c}$ because
$\rho<c-1<1$. Adding the two branch contributions gives
\eqref{eq:mifra-pair-tail} and \eqref{eq:mifra-pair-constants}.

Now put $Q(s)=\Prob(g(|Z_1|^2,|Z_2|^2)>s)=q_{\rho,c}(\sqrt s)$.
Then
\begin{equation}
 \frac{-\log Q(s)}s
 =\kappa_{\rho,c}
  +\frac{\tfrac12\log s-\log C_{\rho,c}}s+O(s^{-2}).
 \label{eq:mifra-pair-failure}
\end{equation}
The left side approaches $\kappa_{\rho,c}$ from above, so it cannot be
nondecreasing. The positive-level boundary of $g$ is a finite union of
smooth curves and has zero probability under this pair. Thus
\eqref{eq:mifra-homogeneous-test} fails, excluding MIFRA for every
partially correlated pair.

Condition \eqref{eq:mifra-definition} passes to coordinate marginals.
Therefore every pair of positive-variance coordinates in an MIFRA
Gaussian squared-modulus vector has correlation modulus zero or one.
Represent the normalized covariance as a Gram matrix of unit vectors.
Correlation modulus one is equivalent to collinearity. The corresponding
collinearity classes are mutually orthogonal, since any other nonzero
inner product has been excluded. Hence the covariance splits into
rank-one blocks, with zero coordinates discarded. This proves necessity.

For sufficiency, we give a direct proof of
\eqref{eq:mifra-definition} for independent exponentials. If $E$ is a
standard exponential and $h$ is increasing and nonnegative, its
Stieltjes decomposition and the reverse Minkowski inequality for
nonnegative functions in $L^\alpha$, $0<\alpha<1$, give
\begin{align*}
 \left(\alpha\int_0^\infty h(x)^\alpha e^{-\alpha x}\,dx\right)^{1/\alpha}
 &\ge h(0)+\int_{(0,\infty)}e^{-t}\,dh(t)\\
 &=\int_0^\infty h(x)e^{-x}\,dx.
\end{align*}
Indeed the function $e^{-x}\mathbf1_{\{x\ge t\}}$ has
$L^\alpha(\alpha\,dx)$ quasi-norm $e^{-t}$, so the inequality follows
first for increasing step functions and then by monotone approximation.
This is precisely \eqref{eq:mifra-definition} for $E$.
The condition tensorizes: for independent $X,Y$ satisfying it, apply it
first to $x\mapsto\E_Yh(x,Y)$ and then to
$y\mapsto h(X/\alpha,y)$, obtaining
\[
 (\E h(X,Y))^\alpha
 \le\E_X\bigl[(\E_Yh(X/\alpha,Y))^\alpha\bigr]
 \le\E h(X/\alpha,Y/\alpha)^\alpha.
\]
Truncation includes unbounded $h$ and infinite expectations.
Finally, a rank-one proper Gaussian block has squared coordinates
$(a_iE)_i$ for fixed $a_i\ge0$. Different covariance blocks are
independent. The map that scales and duplicates exponential coordinates
is increasing and commutes with dilation; composition with this map
preserves \eqref{eq:mifra-definition}. This proves sufficiency.
\end{proof}

The theorem makes the scope of the classical MIFRA closure results
explicit. Their convolution property applies to a stronger functional
class, which already excludes every partially correlated proper
Gaussian pair. Gaussian maximum comparisons consequently require
structure retained by the convex sublevel set. The function
\eqref{eq:mifra-pair-test} has a nonconvex Gaussian sublevel set.

\section[Completely alternating tests]{Completely alternating tests and independent aggregation}
\label{eighth:gd:cone-section}

For a lower box $B\subset[0,\infty)^m$, put
$h_B=1-\mathbf1_B$. A lower box is a product of initial intervals,
whose endpoints may be open, closed, or infinite; the empty set and
the entire orthant are allowed. Let $\mathcal C_m$ be the cone generated
by these indicators and nonnegative constants, closed under positive
integrals, increasing pointwise limits, and pointwise limits with a
common finite bound. Every member is completely alternating on the
join semilattice $([0,\infty)^m,\vee)$, where $\vee$ denotes coordinatewise
maximum. Indeed, $\chi_B=\mathbf1_B$ satisfies
$\chi_B(x\vee y)=\chi_B(x)\chi_B(y)$, and, with
$\Delta_a f(x)=f(x)-f(x\vee a)$,
\[
 \Delta_{a_1}\cdots\Delta_{a_k}h_B(x)
 =-\chi_B(x)\prod_{j=1}^k(1-\chi_B(a_j))\le0.
\]
This is the standard terminology of completely alternating functions
and conditionally negative definite kernels on semilattices
\cite[Appendix B]{CS24}. The related IFRA scaled-minimum convolution
class was studied in \cite{ENS87}.

\begin{lemma}[Closure of the test cone]\label{eighth:gd:cone-closure}
Positive translations and positive diagonal dilations preserve
$\mathcal C_m$. If $f\in\mathcal C_m$ and $\varphi$ is a nonnegative
Bernstein function, then $\varphi\circ f\in\mathcal C_m$.
In particular, $f^p\in\mathcal C_m$ for $0<p\le1$.

For a Borel map $S:[0,\infty)^a\to[0,\infty)^b$, pullback by $S$
preserves the cones if and only if the inverse image of every lower
box is a lower box, possibly empty or the entire orthant.
\end{lemma}
\begin{proof}
Translations and diagonal dilations have the asserted property on
the generating boxes. For Bernstein composition, first take
$f=c+\sum_{j=1}^N c_jh_{B_j}$, with nonnegative coefficients, and set
$p_j=1-e^{-tc_j}$. The identity
\[
 e^{-tf(x)}=e^{-tc}\prod_{j=1}^N
 \bigl[(1-p_j)+p_j\chi_{B_j}(x)\bigr]
\]
expresses $1-e^{-tf}$ as a nonnegative constant plus a positive mixture
of $h_{\cap_{j\in J}B_j}$. The Bernstein representation
\[
 \varphi(u)=a+bu+\int_0^\infty(1-e^{-tu})\,\lambda(dt),
 \qquad a,b\ge0,\quad
 \int\min(1,t)\,\lambda(dt)<\infty,
\]
and the defining limits of the cone prove the assertion. This is also
the semilattice Bernstein composition theorem
\cite[Corollary B.7]{CS24}.

The box condition implies cone preservation on generators and then
under the cone operations. Conversely, a pulled-back box-complement
indicator is a $\{0,1\}$-valued completely alternating function $g$.
First-order alternation makes $g$ increasing. If $g(0)=1$, it is
constant. Otherwise second-order alternation gives
$g(x\vee y)\le g(x)+g(y)$, so its zero set is downward closed and
closed under finite joins. Such a subset of a finite product equals
the product of its coordinate projections: project each coordinate,
use downward closure to obtain its coordinate vector, and take their
join. Each projection is an initial interval.
\end{proof}

\begin{theorem}[Entropy and weighted maxima]
\label{eighth:gd:cone-entropy}
Let $X\in[0,\infty)^m$ be an arbitrary random vector and let $\kappa>0$.
The following properties are equivalent:
\begin{align}
 \Prob(X\notin[0,\alpha b])
 &\ge\Prob(X\notin[0,b])^{\alpha^\kappa}
 &&(b_i>0,\ 0<\alpha\le1),
 \label{eighth:gd:maximum-comparison}\\
 (\E f(X))^p
 &\le\E f(X/p^{1/\kappa})^p
 &&(f\in\mathcal C_m,\ 0<p\le1),
 \label{eighth:gd:cone-power}\\
 \kappa\Ent f(X)&\le\E[X\cdot\nabla f(X)].
 \label{eighth:gd:cone-entropy-bound}
\end{align}
In the last assertion it suffices to take $C^1$ tests in $\mathcal C_m$
that are bounded and bounded away from zero, with bounded gradient
and bounded Euler derivative. No independence among the coordinates
of $X$ and no moment assumption on $X$ are required.

For $\kappa=1$, \eqref{eighth:gd:maximum-comparison} says that every
positive weighted maximum of $X$ is IFRA. For arbitrary $\kappa$, it
says that $-\log\Prob(\max_iX_i/b_i>s)/s^\kappa$ is nondecreasing.
The constant in \eqref{eighth:gd:cone-entropy-bound} is optimal uniformly over this class of laws.
\end{theorem}
\begin{proof}
For nonnegative random variables and $0<p<1$, reverse Minkowski gives
\[
 \|U+V\|_p\ge\|U\|_p+\|V\|_p,
 \qquad \|U\|_p=(\E U^p)^{1/p}.
\]
To see this, normalize by $a=\|U\|_p$ and $b=\|V\|_p$, and apply
concavity of $u^p$ to
$(U+V)/(a+b)=\frac a{a+b}(U/a)+\frac b{a+b}(V/b)$.
The indicator comparison with $\alpha=p^{1/\kappa}$ gives
\[
 \|h_B(X/p^{1/\kappa})\|_p\ge\E h_B(X).
\]
Reverse Minkowski and the cone limits give
\eqref{eighth:gd:cone-power}. Conversely, take $f=h_B$.
Limits of thresholds give all permitted endpoints and inactive
coordinates.

For the smooth positive tests, differentiate at $p=1$ from the left
the nonnegative function
\[
 A(p)=\log\E f(X/p^{1/\kappa})^p-p\log\E f(X).
\]
Since $A(1)=0$, its left derivative is nonpositive, and
\[
 A'(1-)=
 \frac{\Ent f(X)-\kappa^{-1}\E[X\cdot\nabla f(X)]}{\E f(X)}.
\]
This proves \eqref{eighth:gd:cone-entropy-bound}.

For the converse, let
\[
 F_t(x)=f(e^{t/\kappa}x)^{e^{-t}},\qquad
 \Psi(t)=e^t\log\E F_t(X).
\]
Lemma~\ref{eighth:gd:cone-closure} keeps $F_t$ in the test class, and
differentiation gives
\begin{equation}
 \Psi'(t)=\frac{e^t}{\E F_t(X)}
 \left\{\kappa^{-1}\E[X\cdot\nabla F_t(X)]
       -\Ent F_t(X)\right\}\ge0.
 \label{eighth:gd:entropy-interpolation}
\end{equation}
Integration from $0$ to $-\log p$ proves
\eqref{eighth:gd:cone-power} for these tests. Smooth a box-complement
indicator by averaging thresholds in $b+(0,\varepsilon)^m$, and add
a positive constant tending to zero. These functions converge
pointwise to $\mathbf1_{\{x\notin[0,b]\}}$, including at its boundary.
Their Euler derivatives are bounded because differentiation in
coordinate $i$ is supported in a bounded interval about $b_i$.
Dominated convergence recovers \eqref{eighth:gd:maximum-comparison},
and the first part recovers the full cone assertion.

A scalar Weibull variable with survival $e^{-s^\kappa}$ has equality
in \eqref{eighth:gd:maximum-comparison} at every threshold. Smooth
indicator approximation therefore proves optimality of the entropy
constant.
\end{proof}

\begin{theorem}[Independent homogeneous aggregation]
\label{eighth:gd:aggregation}
Let $X^{(1)},\ldots,X^{(r)}$ be independent vectors in nonnegative
orthants. Suppose input $j$ satisfies
\eqref{eighth:gd:maximum-comparison} with exponent $\kappa_j>0$.
Let $T$ be a Borel map from their product orthant to $[0,\infty)^d$.
Assume that, with all but one input block fixed, the inverse image of
each output lower box is a lower box, possibly empty or the entire
orthant. Open and closed endpoints and infinite thresholds are allowed.
Equivalently, every frozen section has a cone-preserving pullback.

If $T$ is homogeneous of degree one under simultaneous dilation of
all inputs, then $T(X^{(1)},\ldots,X^{(r)})$ satisfies
\eqref{eighth:gd:maximum-comparison} with
$\kappa=\min_j\kappa_j$.

If instead $T$ is separately homogeneous with degrees $a_j\ge0$,
meaning that scaling input $j$ by $c>0$ scales every output coordinate
by $c^{a_j}$, then the output exponent is
\begin{equation}
 \kappa_{\rm out}=
 \left(\sum_{j=1}^r\frac{a_j}{\kappa_j}\right)^{-1},
 \qquad \sum_j a_j>0.
 \label{eighth:gd:aggregation-exponent}
\end{equation}
This exponent is optimal over the stated class.
\end{theorem}
\begin{proof}
An input with exponent $\kappa_j$ also has every smaller positive
exponent. For common exponent $\kappa$, apply
\eqref{eighth:gd:cone-power} successively to the independent blocks.
The section hypothesis and positive-integral closure make each
conditional test admissible. Thus, for $f\in\mathcal C_d$,
\[
 \bigl[\E f(T(X^{(1)},\ldots,X^{(r)}))\bigr]^p
 \le\E f\bigl(T(X^{(1)}/p^{1/\kappa},\ldots,
                   X^{(r)}/p^{1/\kappa})\bigr)^p.
\]
Joint homogeneity gives the first assertion. Applying the same
iteration with the individual $\kappa_j$ gives the second, since
the output scales by $p^{-\sum_j a_j/\kappa_j}$.

For sharpness of \eqref{eighth:gd:aggregation-exponent}, take scalar
independent Weibull inputs with $U_j=(X^{(j)})^{\kappa_j}$ independent
standard exponentials, omit zero degrees, and put
$T=\prod_j(X^{(j)})^{a_j}$. If $A=\sum_j a_j/\kappa_j$, the event
$U_j>s^{1/A}$ for every $j$ has probability $e^{-r s^{1/A}}$ and
implies $T>s$. A larger exponent in
\eqref{eighth:gd:maximum-comparison} would force a tail upper bound
$e^{-c s^{\kappa'}}$ with $\kappa'>1/A$, a contradiction.
\end{proof}

Coordinatewise continuous increasing homogeneous means meet the
section hypothesis. In particular, independent sums, minima, maxima,
and coordinatewise $\ell_q$ combinations, $q>0$, preserve the common
exponent. Max-times maps $T_i(x)=\max_j c_{ij}x_j$, $c_{ij}\ge0$,
preserve it on a single dependent block. Formula
\eqref{eighth:gd:aggregation-exponent} also applies to maxima of
monomials $c_{\ell,\boldsymbol i}\prod_j(x^{(j)}_{i_j})^{a_j}$,
with one coordinate per input block and the same degrees in every
monomial. Arbitrary linear combinations of dependent coordinates
need not have box sections.

For addition the proof reads
\[
 (\E f(X+Y))^p
 \le\E_X\bigl[\E_Yf(X/p^{1/\kappa}+Y)\bigr]^p
 \le\E f((X+Y)/p^{1/\kappa})^p.
\]
It uses the same constant for any number of independent sums, and
the comparison passes to distributional limits by approaching
thresholds through continuity points from above.

\begin{corollary}[Gamma mixtures and shifted count convolution]
\label{eighth:gd:shifted-count}
Suppose independent count vectors $N^{(j)}$ have the property that,
conditional on each count vector, independent gamma coordinates
of shapes $N_i^{(j)}+1$ and rates $b_i>0$ satisfy the maximum
comparison with exponent one. Then the same assertion holds for
\[
 N'=\sum_{j=1}^rN^{(j)}+(r-1)\mathbf1.
\]
In particular, independent sums of squared-modulus vectors with
arbitrary positive semidefinite covariances satisfy the comparison, including laws
with Laplace transform
$\prod_j\det(I+\Sigma_jD_t)^{-1}$.
\end{corollary}
\begin{proof}
Conditional gamma shapes add, so the sum has shape
$\sum_jN_i^{(j)}+r=N_i'+1$ in coordinate $i$. Apply
Theorem~\ref{eighth:gd:aggregation}. The transform assertion follows
by independence and Gaussian integration.
\end{proof}

\section[Entropy and a stronger lattice problem]{An entropy formulation and a stronger lattice problem}
\label{sec:open}

The full theorem has a complementary count-mixture formulation. A proper complex Gaussian vector is a complex linear image of independent standard proper Gaussian variables; its coordinates may be correlated, and its covariance may be singular.

\begin{proposition}[Equivalent correlated-coordinate formulation]\label{prop:equivalence}
The following two assertions are equivalent.
First, the complex Gaussian $S$-inequality holds for every finite-dimensional convex circular body and all its dilations. Second, for every nonzero centered proper complex Gaussian vector $Z=(Z_1,\ldots,Z_m)$,
\begin{equation}
 \Prob\left(\max_j|Z_j|>tr\right)
 \le\Prob\left(\max_j|Z_j|>r\right)^{t^2}
 \qquad(r>0,\ t\ge1).
 \label{eq:correlated-target}
\end{equation}
\end{proposition}
\begin{proof}
If the full $S$-inequality holds, express $Z=AG$ and take the complex linear preimage of a polydisc. This is a convex circular set, possibly a cylinder, and the assertion follows by restricting to its effective finite-dimensional span.

Conversely, the dual unit ball of any complex norm is compact. Choose finite increasingly fine nets of its complex linear functionals to get
\[
 \nu_m(z)=\max_{1\le j\le m}|\ell_j(z)|\longrightarrow\nu(z)
\]
uniformly on the Euclidean unit sphere. Adding a fixed spanning family makes each $\nu_m$ a norm. The vector $(\ell_j(G))_j$ is proper complex Gaussian, so \eqref{eq:correlated-target} applies. Norm spheres have zero Gaussian measure; hence the tail inequalities pass to the limit at every positive radius. General convex circular sets follow by closure and the usual cylinder or bounded-body approximation.
\end{proof}

\begin{proposition}[Exact gamma-mixture reduction]\label{prop:mixture}
Let $\Sigma>0$ be a covariance matrix of order $m$, choose
$a\ge\lambda_{\max}(\Sigma^{-1})$, and put
$M=I-a^{-1}\Sigma^{-1}$, so $0\preceq M\prec I$.
There is a probability law $w_M$ on $\mathbb N^m$ with generating function
\begin{equation}
 \E_{w_M}z^K=\frac{\det(I-M)}{\det(I-M\diag z)}.
 \label{eq:count-pgf}
\end{equation}
If $X_i$, conditional on $K$, are independent gamma variables of shapes
$K_i+1$ and rate $a$, then
$(X_i)_i\stackrel d=(|Z_i|^2)_i$ for $Z\sim\mathrm{CN}(0,\Sigma)$.

For positive squared radii $b_i$ and $s>0$, set
\begin{equation}
 q_k(s)=1-\prod_{i=1}^mF_{k_i+1}(asb_i),\qquad
 \delta_k(s)=-s q_k'(s)+q_k(s)\log q_k(s)\ge0.
 \label{eq:conditional-deficit}
\end{equation}
The full complex $S$-inequality is equivalent to
\begin{equation}
 \Ent_{w_M}(q_K(s))\le \E_{w_M}\delta_K(s)
 \label{eq:mixing-target}
\end{equation}
for every $m$, every $0\preceq M\prec I$, every positive $(b_i)_i$,
and every $s>0$. Theorem~\ref{eighth:gd:full-complex-s} therefore establishes this inequality. Singular $M$ alone already suffices for the equivalence.
The exact recurrence is
\begin{equation}
 -s q_k'(s)=\sum_i(k_i+1)(q_{k+e_i}(s)-q_k(s)).
 \label{eq:count-recurrence}
\end{equation}
\end{proposition}
\begin{proof}
Positivity of the count law has a direct construction. Let $W$ be a proper
complex Gaussian vector of covariance $C=a\Sigma-I\succeq0$.
Conditional on $W$, choose independent Poisson variables $K_i$ of means
$|W_i|^2$. Gaussian integration gives
\[
 \E z^K=\det(I+C(I-\diag z))^{-1}
 =\frac{\det(I-M)}{\det(I-M\diag z)}.
\]
This proves \eqref{eq:count-pgf} and normalization without a signed expansion.
For $u_i\ge0$, the conditional gamma Laplace transform and this generating
function give
\[
 \E e^{-\sum_i u_iX_i}
 =\prod_i\frac{a}{a+u_i}\,
 \frac{\det(I-M)}
 {\det(I-M\diag(a/(a+u_i)))}
 =\frac1{\det(I+\Sigma\diag u)}.
\]
This is the Gaussian Laplace transform of $(|Z_i|^2)_i$.

The shapes $k_i+1$ are at least one, so Lemma~\ref{lem:gamma-product}
gives the nonnegative conditional deficit in
\eqref{eq:conditional-deficit}. The gamma recurrence
$F_{n+1}(x)=F_n(x)-e^{-x}x^n/n!$ gives
\eqref{eq:count-recurrence}. In particular, its right side is nonnegative
and bounded by $\sum_i(k_i+1)$.
The count construction has finite first moment, so differentiation commutes
with its expectation. With $Q(s)=\E q_K(s)$, entropy decomposes exactly as
\begin{equation}
 -sQ'(s)+Q(s)\log Q(s)
 =\E\delta_K(s)-\Ent_{w_M}(q_K(s)).
 \label{eq:mixing-identity}
\end{equation}
The left side is the infinitesimal complex dilation inequality for the
polydisc with squared radii $sb_i$. Integration and
Proposition~\ref{prop:equivalence} prove the equivalence. Every strict
positive semidefinite contraction $M$ gives a positive definite covariance,
and singular covariances follow by adding $\varepsilon I$ and passing to
the limit at positive thresholds.
For the sufficiency of singular $M$, take
$a=\lambda_{\max}(\Sigma^{-1})$. Then $M$ has a zero eigenvalue,
and the scalar $a$ is absorbed into the positive radii. Equivalently,
the mixing covariance $C=a\Sigma-I$ can always have rank at most $m-1$.
\end{proof}

Thus the independent-gamma inequalities leave one precise dependence
term: their average deficits must dominate the entropy of the conditional
outside probabilities. The inequality is required only for the product
CDF sequences in \eqref{eq:conditional-deficit} and the count laws
\eqref{eq:count-pgf}. These restrictions retain the convex polydisc
geometry throughout the reduction.

\begin{proposition}[A sufficient lattice inequality]\label{prop:lattice}
For the count law in Proposition~\ref{prop:mixture}, define
\[
 H(n)=\Prob_{w_M}\{\text{some }K_i\ge n_i\},
 \qquad n\in\mathbb N^m.
\]
If some $n_i=0$, then $H(n)=1$. An alternative sufficient condition
for the full complex $S$-inequality is
\begin{equation}
 H(n)^{|n|-1}\le\prod_{i:n_i>0}H(n-e_i)^{n_i},
 \qquad |n|=\sum_i n_i,
 \label{eq:lattice-target}
\end{equation}
for every $0\preceq M\prec I$ and every $n$, with $0^0=1$.
More precisely, for independent $N_i\sim\operatorname{Pois}(asb_i)$
and $Q(s)=\E H(N)$,
\begin{equation}
\begin{split}
 -sQ'(s)+Q(s)\log Q(s)
 \ge \E\bigg[H(N)\bigg\{
 \log H(N)-\sum_{i:N_i>0}N_i
 \log\frac{H(N)}{H(N-e_i)}
 \bigg\}\bigg].
\end{split}
\label{eq:lattice-average}
\end{equation}
For the common-geometric count law, \eqref{eq:lattice-target} holds and
its contribution in \eqref{eq:lattice-average} is exactly the remainder
in Theorem~\ref{thm:pair}.
\end{proposition}
\begin{proof}
The gamma--Poisson identity gives
$Q(s)=\E_K[1-\prod_iF_{K_i+1}(asb_i)]=\E_N H(N)$.
Put $H_i(n)=H(n+e_i)$ and $x_i=asb_i$.
Poisson differentiation gives
$-sQ'(s)=\sum_i x_i\E(H-H_i)$.
Lemma~\ref{lem:poisson-entropy} and
$\Ent H=\E(H\log H)-Q\log Q$ therefore imply
\[
 -sQ'+Q\log Q
 \ge \E(H\log H)-\sum_i x_i\E[H_i\log(H_i/H)].
\]
Poisson integration by parts changes the last expectation to
$\E[N_iH(N)\log(H(N)/H(N-e_i))]$, proving
\eqref{eq:lattice-average}. Taking logarithms in
\eqref{eq:lattice-target} makes its integrand nonnegative.

For $M\ne0$, some marginal count is nondegenerate geometric, so
$H(n)$ is bounded below by $\rho^{n_j}$ for some fixed
$\rho\in(0,1)$. Thus all logarithmic terms are dominated by polynomials
in $N$ and are integrable. The case $M=0$ follows directly from the
product-exponential theorem, or by positive regularization with
$0\log0=0$.
For a common geometric count, $H(n)=\eta^{\min_i n_i}$.
Each coordinate attaining the minimum contributes that minimum to the
sum of backward logarithmic differences. If $J$ coordinates attain it,
the nonnegative integrand is
$-\log\eta\,H(n)(\min_i n_i)(J-1)$, as claimed.
\end{proof}

The pointwise inequality~\eqref{eq:lattice-target} remains a stronger
open statement. Theorem~\ref{eighth:gd:full-complex-s} establishes the
averaged entropy inequality~\eqref{eq:mixing-target} through the
positive differential-operator identity, without needing the pointwise assertion.

\section{Independent determinantal completion}
\label{eighth:gd:completion-section}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{determinantal_completion.pdf}
\caption{A two-coordinate instance of Theorem~\ref{eighth:gd:continuous-completion}. The covariance has diagonal one and correlation $3/5$, and the diagonal upper bound is $R=(8/5)I$. The determinantal subset is empty with probability $1/4$ and is either singleton with probability $3/8$. Adding an exponential mark of mean $8/5$ on the selected coordinate produces independent exponential coordinates. The panels display analytic density contours. The transform identity below them proves the complete product law, including all higher dependence, and holds for every covariance and every diagonal upper bound.}
\label{eighth:gd:completion-figure}
\end{figure}

\begin{theorem}[Completion to product exponentials]
\label{eighth:gd:continuous-completion}
Let $Z$ be centered proper complex Gaussian with arbitrary covariance
$\Sigma\succeq0$, and put $X_i=|Z_i|^2$. Let
$R=\diag(r_1,\ldots,r_m)$, with $r_i>0$, satisfy $\Sigma\preceq R$.
Set
\[
 K=I-R^{-1/2}\Sigma R^{-1/2},\qquad0\preceq K\preceq I.
\]
Choose a determinantal random subset $S$ with marginal kernel $K$,
and independent exponential marks $E_i$ with means $r_i$, all
independent of $X$. Define $Y_i=\mathbf1_{\{i\in S\}}E_i$. Then
\begin{equation}
 X+Y\stackrel d=(F_1,\ldots,F_m),
 \qquad F_i\text{ independent},\quad
 F_i\sim\operatorname{Exp}(\text{mean }r_i).
 \label{eighth:gd:continuous-factorization}
\end{equation}
In particular, $X$ is an independent convolution factor of a product
of exponential distributions and is dominated by that product in
coordinatewise stochastic order. Singular $\Sigma$ is allowed.
\end{theorem}
\begin{proof}
We first recall the finite determinantal construction, so the
existence and normalization used here are explicit. For
$0\preceq K\prec I$, put $L=K(I-K)^{-1}\succeq0$ and assign
\[
 \Prob(S=A)=\frac{\det L_A}{\det(I+L)},
 \qquad A\subseteq\{1,\ldots,m\}.
\]
The principal minors are nonnegative and sum to $\det(I+L)$.
Their generating function is
\begin{equation}
 \E\prod_{i\in S}z_i
 =\frac{\det(I+LD_z)}{\det(I+L)}
 =\det(I-K+KD_z).
 \label{eighth:gd:dpp-generating-function}
\end{equation}
Replacing $K$ by $(1-\varepsilon)K$ and taking limits on the finite
set of subsets constructs the law when $K$ has eigenvalue one.
Expansion about $z_i=1$ gives
$\Prob(A\subseteq S)=\det K_A$, the determinantal inclusion formula.
These are the standard finite determinantal-process formulas
\cite{HKPV06}.

For $T=\diag(t_i)$, $t_i\ge0$, Gaussian integration gives
$\E e^{-\sum_i t_iX_i}=\det(I+\Sigma T)^{-1}$. On the other hand,
\eqref{eighth:gd:dpp-generating-function} and the exponential marks
give
\begin{align}
 \E e^{-\sum_i t_iY_i}
 &=\det\bigl(I-K+K(I+RT)^{-1}\bigr)\notag\\
 &=\frac{\det\bigl((I-K)(I+RT)+K\bigr)}{\det(I+RT)}
 =\frac{\det(I+\Sigma T)}{\det(I+RT)}.
 \label{eighth:gd:increment-transform}
\end{align}
For the last equality, insert
$I-K=R^{-1/2}\Sigma R^{-1/2}$ and conjugate by $R^{1/2}$;
$R$ commutes with $T$. Multiplication of the transforms proves
\eqref{eighth:gd:continuous-factorization}. The coupling has
$X\le X+Y$ coordinatewise, proving stochastic domination.
\end{proof}

Such a diagonal $R$ always exists, for example $R=rI$ with
$r\ge\|\Sigma\|$ and $r>0$. If $r_i=0$ is allowed, positive
semidefiniteness forces the corresponding covariance row and column
to vanish; delete the coordinate and then restore a deterministic
zero. The construction also extends to countably many coordinates
whenever the finite principal covariances are dominated by a fixed
positive diagonal: finite determinantal laws are consistent, and
every finite completed vector has the product exponential law.

\begin{corollary}[Covariance cancellation and integer gamma shape]
\label{eighth:gd:completion-consequences}
The increment in Theorem~\ref{eighth:gd:continuous-completion} satisfies
\begin{align}
 \E Y_i&=r_i-\Sigma_{ii},&
 \Var Y_i&=r_i^2-\Sigma_{ii}^2,\notag\\
 \Cov(Y_i,Y_j)&=-|\Sigma_{ij}|^2\quad(i\ne j).
 \label{eighth:gd:covariance-cancellation}
\end{align}
For every positive integer $q$, the law with Laplace transform
$\det(I+\Sigma T)^{-q}$ is an independent convolution factor of
the product of $\Gamma(q,\text{ scale }r_i)$ distributions.
\end{corollary}
\begin{proof}
The determinantal formulas give
$\Prob(i\in S)=K_{ii}$ and
$\Prob(i,j\in S)=K_{ii}K_{jj}-|K_{ij}|^2$. Independent marks yield
\[
 \E Y_i=r_iK_{ii},\quad
 \Var Y_i=r_i^2(2K_{ii}-K_{ii}^2),\quad
 \Cov(Y_i,Y_j)=-r_ir_j|K_{ij}|^2.
\]
Substitution proves \eqref{eighth:gd:covariance-cancellation}.
The opposite Gaussian squared-modulus covariances are
$\Cov(X_i,X_j)=|\Sigma_{ij}|^2$, by Wick's identity. For integer
shape, add $q$ independent copies of
\eqref{eighth:gd:continuous-factorization}.
\end{proof}

\begin{remark}[Powers of the complementary transform]
\label{eighth:gd:completion-powers}
The powers that preserve complementary Laplace transforms uniformly
over all dimensions and covariances are precisely the nonnegative
integers. Integer powers correspond to independent sums. For a
noninteger $\beta>0$, take $m=\lfloor\beta\rfloor+2$, $R=I$,
$K=uu^*$, and $\Sigma=I-uu^*\succ0$, where
$p_i=|u_i|^2>0$ and $\sum_i p_i<1$. The complementary transform is
\[
 \psi(t)=p_0+\sum_{i=1}^m\frac{p_i}{1+t_i},
 \qquad p_0=1-\sum_i p_i>0.
\]
Since mixed derivatives of $\psi$ in distinct coordinates vanish,
\[
 (-1)^m\partial_1\cdots\partial_m\psi(t)^\beta
 =\beta(\beta-1)\cdots(\beta-m+1)\psi(t)^{\beta-m}
   \prod_i\frac{p_i}{(1+t_i)^2}<0.
\]
This violates the signed derivative condition for a Laplace
transform on a nonnegative orthant. The assertion concerns the
complementary transform alone and requires no existence statement
for a noninteger-shape input determinant law.
\end{remark}

\begin{proposition}[Completion to product geometric counts]
\label{eighth:gd:discrete-completion}
Let $0\preceq M\preceq C\prec I$, with $C=\diag(c_i)$, and let
$N_M$ have generating function
$G_M(z)=\det(I-M)/\det(I-MD_z)$. Put $A=C-M\succeq0$.
Choose a subset $S$ with probabilities
\begin{equation}
 \Prob(S=B)=\frac{\det(I-C)}{\det(I-M)}
 \det A_B\prod_{i\in B}(1-c_i)^{-1}.
 \label{eighth:gd:discrete-subset}
\end{equation}
Given $S$, put $J_i=0$ off $S$ and independently put
$J_i=1+G_i$ on $S$, where
$\Prob(G_i=k)=(1-c_i)c_i^k$, $k\ge0$. Take $J$ independent of $N_M$.
Then $N_M+J$ has independent geometric coordinates with parameters
$c_i$. The hypotheses permit every PSD contraction $M$, by taking
$C=cI$ with $\|M\|\le c<1$.
\end{proposition}
\begin{proof}
Formula \eqref{eighth:gd:discrete-subset} is the determinantal
$L$-ensemble for $L=(I-C)^{-1/2}A(I-C)^{-1/2}$, since
$\det(I+L)=\det(I-M)/\det(I-C)$. Hence its probabilities are
nonnegative and normalized. The marks give
\begin{align}
 \E z^J
 &=\frac{\det(I-C)}{\det(I-M)}
   \sum_B\det A_B\prod_{i\in B}\frac{z_i}{1-c_i z_i}\notag\\
 &=\frac{\det(I-C)}{\det(I-M)}
   \det\bigl(I+A D_z(I-CD_z)^{-1}\bigr)\notag\\
 &=\frac{\det(I-C)}{\det(I-M)}
   \frac{\det(I-MD_z)}{\det(I-CD_z)}.
 \label{eighth:gd:discrete-increment-transform}
\end{align}
Multiplication by $G_M$ proves the product geometric assertion.
\end{proof}

The continuous and discrete statements agree under gamma mixing.
Give the $N_M$ coordinates conditional shapes $N_{M,i}+1$, give
the $J$ coordinates conditional shapes $J_i$, and use rate one,
interpreting shape zero as an atom at zero. A selected shape
$1+\operatorname{Geom}(c_i)$ mixes to an exponential of mean
$(1-c_i)^{-1}$. The continuous covariance and diagonal are then
$\Sigma=(I-M)^{-1}$ and $R=(I-C)^{-1}$. The latter dominates the
former because $M\preceq C$.

\subsection{The entropy identity for the complementary factor}

Let $\mu$, $\nu$, and $\pi$ be the laws of $X$, $Y$, and $X+Y$
in Theorem~\ref{eighth:gd:continuous-completion}. Thus $\pi$ is a
product exponential law and $\mu*\nu=\pi$. For a smooth positive
test write
\[
 (P_\nu f)(x)=\E_Yf(x+Y),\qquad
 \mathcal D_\rho(f)=\E_\rho[x\cdot\nabla f(x)]-\Ent_\rho f.
\]
For bounded tests bounded away from zero, with bounded gradient and
Euler derivatives, the entropy chain rule gives
\begin{equation}
 \boxed{\mathcal D_\mu(P_\nu f)
 =\mathcal D_\pi(f)-\E_X\mathcal D_\nu(f(X+\cdot)).}
 \label{eighth:gd:entropy-deconvolution}
\end{equation}
Indeed,
\[
 \Ent_\pi f=\Ent_\mu(P_\nu f)
             +\E_X\Ent_\nu(f(X+\cdot)),
\]
and the Euler derivative of $f(X+Y)$ splits into its $X$ and $Y$
parts. The product-exponential entropy inequality controls the
first term on the right of \eqref{eighth:gd:entropy-deconvolution}.
Theorem~\ref{eighth:gd:full-complex-s} and
Theorem~\ref{eighth:gd:cone-entropy} establish the required nonnegative
entropy defect directly. The displayed factorization remains an
alternative decomposition; isolating a useful bound for the marked
determinantal term is a separate problem.

Independent divisibility alone does not provide such a bound.
For a scalar illustration, the probability generating function
\[
 G(z)=\frac47\frac{1-z^2/8}{1-z/2}
\]
has nonnegative coefficients. Its $\Gamma(N+1,1)$ mixture has tail
\[
 Q(s)=\frac47e^{-s/2}+\frac{3+s}{7}e^{-s}.
\]
At $s=4\log2$,
\[
 Q(2s)-Q(s)^2
 =\frac{108-96\log2-16(\log2)^2}{12544}>0.
\]
Nevertheless the quotient of the mean-two exponential Laplace
transform by this mixture's transform is
\[
 \frac78\left[1+\sum_{j\ge1}8^{-j}(1+t)^{-2j}\right],
\]
a probability mixture of an atom at zero and gamma transforms.
Thus it is an independent exponential convolution factor that
fails IFRA. Its complementary law is a general gamma mixture;
the marked determinantal law in
Theorem~\ref{eighth:gd:continuous-completion} retains additional
structure for \eqref{eighth:gd:entropy-deconvolution}.

\section[The determinant count law]{Universal structure of the determinant count law}
\label{eighth:gd:structure}

Throughout this section, $0\preceq M\prec I_m$ is Hermitian. Put
\[
 d=\det(I-M),\qquad
 A_M(z)=\frac1{\det(I-M\diag z)}=\sum_{k\in\mathbb N^m}a_kz^k,
 \qquad a_k=\frac{\operatorname{per}M[k]}{\prod_i k_i!}.
\]
The matrix $M[k]$ repeats row and column $i$ precisely $k_i$ times;
the empty permanent is one. Thus $\Prob(K=k)=da_k$. For positive integer
vectors $n$, write
\[
 P_n=\sum_{0\le k_i<n_i}a_k,\qquad H(n)=1-dP_n.
\]
We set $H(n)=1$ if any coordinate of $n$ is nonpositive, and set $a_k=0$
if any coordinate of $k$ is negative. The sufficient lattice criterion is
\begin{equation}
 H(n)^{|n|-1}\le\prod_i H(n-e_i)^{n_i}.
 \label{eighth:gd:lattice}
\end{equation}
The identities below hold without the spectral hypothesis of the binary-jump
theorem.

\begin{proposition}[Positive coefficient remainder]
\label{eighth:gd:remainder}
For every nonzero multi-index $k$,
\begin{equation}
 b_k:=\sum_i M_{ii}a_{k-e_i}-a_k\ge0.
 \label{eighth:gd:bk}
\end{equation}
With $b_0=0$, these coefficients satisfy
\begin{equation}
 1-\frac{1-\sum_iM_{ii}z_i}{\det(I-M\diag z)}
   =\sum_{k\ne0}b_kz^k.
 \label{eighth:gd:remainder-gf}
\end{equation}
Consequently, for every positive integer vector $n$,
\begin{equation}
 \sum_iM_{ii}H(n-e_i)-H(n)
   =d\sum_{k:\,\exists i,\,k_i\ge n_i}b_k\ge0.
 \label{eighth:gd:tail-remainder}
\end{equation}
\end{proposition}

\begin{proof}
Let $A$ be a positive semidefinite $N\times N$ matrix, where $N\ge2$,
and let $C_{ij}=\operatorname{per}A(i\mid j)$ denote the permanent after
deleting row $i$ and column $j$. If $A$ is the Gram matrix of
$v_1,\ldots,v_N$, then $C/(N-1)!$ is the Gram matrix of
$\operatorname{Sym}\bigotimes_{j\ne i}v_j$. Here $\operatorname{Sym}$
is orthogonal projection onto the symmetric tensor subspace. Thus $C$ is
positive semidefinite. The Schur product theorem makes $B=A\circ C$
positive semidefinite as well. Permanent expansion gives
\[
 B\mathbf1=(\operatorname{per}A)\mathbf1,
\]
so
\[
 \operatorname{per}A\le\operatorname{tr}B
   =\sum_{j=1}^N A_{jj}\operatorname{per}A_{\widehat j}.
\]
The same inequality is an identity for $N=1$. Apply it to $A=M[k]$,
group repeated rows, and divide by $\prod_i k_i!$ to obtain
\eqref{eighth:gd:bk}. Multiplication of the power series gives
\eqref{eighth:gd:remainder-gf}. Summing outside the lower box gives
\eqref{eighth:gd:tail-remainder}, because
\[
 d\sum_{k:\,\exists j,\,k_j\ge n_j}a_{k-e_i}=H(n-e_i).
\]
All these series converge absolutely at $z=\mathbf1$ since $M\prec I$.
\end{proof}

\begin{proposition}[Pair-energy decomposition]
\label{eighth:gd:pair-energy}
Choose a Gram representation $M_{ij}=\langle v_i,v_j\rangle$. For
$N=|k|\ge2$ and $k_i k_j>0$, let $R_{ij}(k)$ be the symmetric tensor
containing $k_i-1$ copies of $v_i$, $k_j-1$ copies of $v_j$, and $k_\ell$
copies of every other $v_\ell$. Then
\begin{align}
 b_k={}&\frac{(N-1)!}{N\prod_i k_i!}\sum_{i<j}k_i k_j
 \big\|v_i\otimes\operatorname{Sym}(v_j\otimes R_{ij}(k))
 \nonumber\\[-2pt]
 &\hspace{42mm}
       -v_j\otimes\operatorname{Sym}(v_i\otimes R_{ij}(k))\big\|^2.
 \label{eighth:gd:pair-sum}
\end{align}
Terms with $k_i k_j=0$ are omitted. In particular all $b_k$ vanish when
$M$ has rank at most one. If $M$ has rank at most two, then
\begin{equation}
 b_k=\sum_{i<j}\det M_{\{i,j\}}\,a_{k-e_i-e_j},
 \label{eighth:gd:rank-two-coeff}
\end{equation}
and hence
\begin{equation}
 H(n)=\sum_iM_{ii}H(n-e_i)
       -\sum_{i<j}\det M_{\{i,j\}}H(n-e_i-e_j).
 \label{eighth:gd:rank-two-tail}
\end{equation}
\end{proposition}

\begin{proof}
For the matrix $A$ in the preceding proof, put
\[
 w_j=v_j\otimes\operatorname{Sym}\bigotimes_{\ell\ne j}v_\ell.
\]
Then $B/(N-1)!$ is the Gram matrix of the $w_j$, and its row sums equal
$\operatorname{per}A/(N-1)!$. The Hilbert space variance identity gives
\begin{align*}
 \operatorname{tr}B-\operatorname{per}A
 &= (N-1)!\left\{\sum_j\|w_j\|^2
             -\frac1N\left\|\sum_jw_j\right\|^2\right\}\\
 &=\frac{(N-1)!}{N}\sum_{j<\ell}\|w_j-w_\ell\|^2.
\end{align*}
Grouping equal rows of $A=M[k]$ proves \eqref{eighth:gd:pair-sum}.
Each difference in that formula is the image of
$(v_i\otimes v_j-v_j\otimes v_i)\otimes R_{ij}(k)$ under
symmetrization in the last $N-1$ factors, so it vanishes for collinear
vectors. For rank at most two, the determinant expansion stops after
the two-by-two principal minors. Substitute that expansion in
\eqref{eighth:gd:remainder-gf} to obtain
\eqref{eighth:gd:rank-two-coeff}, and then sum outside the box.
\end{proof}

The pair energies retain information that is lost in a signed
principal-minor recurrence. They identify a positive correction to the
rank-one first-step identity. Formula \eqref{eighth:gd:rank-two-tail}
includes $M=r(I-\mathbf1\mathbf1^*/3)$; its negative pair term remains
unsuitable as a transition probability in the binary-walk argument.

If $t=\operatorname{tr}M<1$, let $v_i=\sqrt{M_{ii}}$ and let
$H^{(1)}$ be the upper-box probability for the rank-one kernel $vv^*$.
Its recurrence and the boundary value one are
\[
 H^{(1)}(n)=\sum_iM_{ii}H^{(1)}(n-e_i).
\]
Induction on $|n|$ in \eqref{eighth:gd:tail-remainder} yields
\begin{equation}
 H_M(n)\le H^{(1)}(n)\le t^{\min_i n_i}.
 \label{eighth:gd:rank-one-envelope}
\end{equation}
The last inequality follows because exit requires at least
$\min_i n_i$ categorical jumps before geometric killing. This is an
upper-box comparison; it does not establish
\eqref{eighth:gd:lattice} at higher thresholds.

\begin{corollary}[An independent increment to a rank-one law]
\label{eighth:gd:rank-one-completion}
Assume $t=\operatorname{tr}M<1$, put $u_i=M_{ii}$, and let $b_k$ be the coefficients in Proposition~\ref{eighth:gd:remainder}. Define $B(z)=\sum_{k\ne0}b_kz^k$. Then
\[
 B(\mathbf1)=1-\frac{1-t}{\det(I-M)}\in[0,1),
 \qquad
 \frac{1-t}{1-\sum_i u_i z_i}
 =G_M(z)\frac{1-B(\mathbf1)}{1-B(z)}.
\]
Consequently, the rank-one determinant count law with matrix $vv^*$, $v_i=\sqrt{u_i}$, is the sum of the count vector for $M$ and an independent geometric sum of jumps. Its jump weights are the positive $b_k$, normalized by $B(\mathbf1)$ when this number is nonzero. All nonzero jumps have total size at least two. This gives coordinatewise stochastic domination for every increasing test.
\end{corollary}
\begin{proof}
The generating-function identity follows by rearranging \eqref{eighth:gd:remainder-gf}. The determinant bound $\det(I-M)\ge1-t$ gives the stated range. The quotient $(1-B(\mathbf1))/(1-B(z))$ is the generating function of the asserted geometric sum, and the degree-one coefficients vanish. If $B(\mathbf1)=0$, use the zero increment.
\end{proof}

\begin{lemma}[Repeated-coordinate moments]
\label{eighth:gd:repeated}
Fix all multiplicities except that of coordinate $i$, and put $u=M_{ii}>0$.
There are coefficients $c_\ell\ge0$, independent of $k$, such that
\begin{equation}
 a_{(k,k_{-i})}
   =u^k\sum_{\ell=0}^{\sum_{j\ne i}k_j}
       c_\ell\frac{(k+\ell)!}{k!}.
 \label{eighth:gd:moment-polynomial}
\end{equation}
In particular $a_k\ge M_{ii}a_{k-e_i}$ when $k_i>0$. For
$S_j(u)=1+u+\cdots+u^j$ and $n_i\ge2$,
\begin{equation}
 \frac{P_{n-e_i}}{P_n}
   \le\frac{S_{n_i-2}(u)}{S_{n_i-1}(u)}.
 \label{eighth:gd:box-ratio}
\end{equation}
The latter inequality is interpreted by continuity when $M_{ii}=0$.
\end{lemma}

\begin{proof}
For a proper complex Gaussian vector $Y$ with covariance $M$, write
$Y_i=\sqrt u\,g$ and $Y_j=v_jg+W_j$ for $j\ne i$, where $g$ is standard
and $W$ is independent of $g$. Expand the holomorphic monomial
\[
 \prod_{j\ne i}Y_j^{k_j}=\sum_\ell g^\ell R_\ell(W).
\]
Integration over the argument of $g$ removes unequal powers. The Gaussian
moment-permanent identity then gives \eqref{eighth:gd:moment-polynomial}
with $c_\ell=\E|R_\ell(W)|^2/\prod_{j\ne i}k_j!$. Each factor
$(k+\ell)!/k!$ is nondecreasing in $k$, which proves the coefficient
ratio. After summing the other coordinates over their lower box, the
coefficient sequence $b_j$ in coordinate $i$ still has $b_j/u^j$
nondecreasing. Consequently
\[
 \sum_{j=0}^{n_i-2}b_j
 \le b_{n_i-1}\sum_{j=0}^{n_i-2}u^{j-(n_i-1)},
\]
which gives \eqref{eighth:gd:box-ratio}. If $M_{ii}=0$, positive
semidefiniteness makes the corresponding row and column zero.
\end{proof}

\begin{theorem}[Universal threshold-two lattice inequality]
\label{eighth:gd:threshold-two}
For every Hermitian $0\preceq M\prec I_m$, inequality
\eqref{eighth:gd:lattice} holds at $n=(2,\ldots,2)$.
\end{theorem}

\begin{proof}
Put
\[
 P=\operatorname{per}(I+M),\qquad
 P_i=\operatorname{per}((I+M)_{\widehat i}),\qquad
 H=1-dP,
 \qquad t=\operatorname{tr}M.
\]
Expanding in the identity entries gives $P=P_n$ and $P_i=P_{n-e_i}$.
The Gaussian argument in Lemma~\ref{eighth:gd:repeated}, with one copy
of each other coordinate, also proves for every positive semidefinite $A$
that
\[
 \operatorname{per}A\ge A_{ii}\operatorname{per}A_{\widehat i}:
\]
conditioning on $X_i=\sqrt{A_{ii}}g$ changes the nonnegative sum
$\sum_\ell\ell!\E|R_\ell|^2$ into
$A_{ii}\sum_\ell(\ell+1)!\E|R_\ell|^2$. Applying this to $I+M$ yields
\begin{equation}
 H(n-e_i)\ge\frac{H+M_{ii}}{1+M_{ii}}.
 \label{eighth:gd:threshold-two-face}
\end{equation}
If $t\le1$, then $d\ge1-t$ by the eigenvalue product, while $P\ge1+t$
by nonnegativity of principal permanents. Hence $H\le t^2$. If $t\ge1$,
the conclusion $t\ge\sqrt H$ holds as well.

Assume $M\ne0$, so $0<H<1$. The function
\[
 g(x)=\log(H+x)-\log(1+x),\qquad x\ge0,
\]
is increasing and concave. Its decreasing derivative gives
$g(x)+g(y)\ge g(x+y)+g(0)$. Therefore
\begin{align*}
 \sum_i\log H(n-e_i)
 &\ge\sum_i g(M_{ii})\\
 &\ge(m-1)\log H+\log\frac{H+t}{1+t}
 \ge\left(m-\frac12\right)\log H.
\end{align*}
The final inequality uses
$(H+t)-(1+t)\sqrt H=(1-\sqrt H)(t-\sqrt H)\ge0$.
This proves the theorem. For $M=0$, the probabilities involved are zero
and the assertion follows directly.
\end{proof}

The proof also gives
\begin{equation}
 \log H(n)+2\sum_i\log\frac{H(n-e_i)}{H(n)}
 \ge2\log\frac{H(n)+\operatorname{tr}M}
 {(1+\operatorname{tr}M)\sqrt{H(n)}}\ge0.
 \label{eighth:gd:threshold-two-remainder}
\end{equation}
If any $n_i=1$, the lattice inequality already holds for every count law:
the corresponding factor $H(n-e_i)$ equals one, the other factors are
at least $H(n)$, and their total exponent is at most $|n|-1$. Thus
Theorem~\ref{eighth:gd:threshold-two} settles the first nontrivial common
threshold for every covariance. In \eqref{eighth:gd:box-ratio}, however,
the boundary contribution has order $u^{n_i-1}$ at zero. For $n_i>2$
the concavity argument above no longer applies. The positive pair energies
and the Poisson entropy remainder retain the terms available for the
stronger pointwise lattice problem.

\section[The Gaussian boundary matrix inequality]{A universal Gaussian boundary matrix inequality}
\label{eighth:gd:boundary-section}

The next inequality holds for every proper complex Gaussian law with
positive definite covariance and arbitrary mean. Its determinant-count consequence makes diagonal geometric
completion available at the ratios of adjacent upper-box probabilities.

The planar input is the weighted-curvature inequality of Fusco and
La Manna \cite[Proposition~3.1 and Remark~3.5]{eighthFuscoLaManna}.
We give a normal-angle proof that includes corners directly.

\begin{figure}[ht]
\centering
\includegraphics[width=.75\textwidth]{planar-support-disc-inflation.pdf}
\caption{An intersection $K$ of two shifted discs.  For a unit direction
$u$, the support point $x_K(u)$ satisfies
$|x_K(u)|\ge h_K(u)\ge\rho_+(u)$, where $\rho_+(u)u$ is the farthest
point of $K$ on the positive ray in direction $u$.  This comparison
bounds the Gaussian weight at the support point by the Gaussian mass
beyond the radial exit.  On an active circular arc of radius $r_1$,
increasing the squared radius at unit speed gives normal velocity
$1/(2r_1)=\kappa/2$.}
\label{fig:eighth:gd:planar-support}
\end{figure}

\begin{lemma}[Planar weighted curvature]
\label{eighth:gd:curvature}
Let $\gamma$ have density $\pi^{-1}e^{-|z|^2}$ on $\mathbb C$, and let
$K\subset\mathbb C$ be a compact convex set with nonempty interior.
If $x_K(\theta)$ is the support point with exterior normal $e^{i\theta}$,
defined almost everywhere, then
\begin{equation}
 \frac1{2\pi}\int_0^{2\pi}e^{-|x_K(\theta)|^2}\,d\theta
 \le\gamma(K^c).
 \label{eighth:gd:curvature-bound}
\end{equation}
At corners, the same support point is used throughout its interval of
normal directions. For a smooth strictly convex boundary, the integral
is $(2\pi)^{-1}\int_{\partial K}\kappa e^{-|z|^2}\,ds$.
\end{lemma}

\begin{proof}
If the positive ray in direction $e^{i\theta}$ meets $K$, let
$\rho_+(\theta)$ be its farthest radial point in $K$. Then
\[
 |x_K(\theta)|\ge x_K(\theta)\cdot e^{i\theta}
 =h_K(e^{i\theta})\ge\rho_+(\theta)\ge0.
\]
The Gaussian radial mass outside $K$ on this ray is at least
$e^{-\rho_+(\theta)^2}$. If the ray misses $K$, that radial mass is one.
In either case it is at least $e^{-|x_K(\theta)|^2}$. Integrate over
$\theta$. The argument does not require $0\in K$.
\end{proof}

\begin{lemma}[Inflating squared disc radii]
\label{eighth:gd:disc-inflation}
For finitely many centers $c_j\in\mathbb C$ and radii $r_j>0$, put
\[
 K_s=\bigcap_j\{z:|z-c_j|^2\le r_j^2+s\},\qquad
 q(s)=\gamma(K_s^c),\qquad s\ge0.
\]
Then $q(s+h)\ge e^{-h}q(s)$ for $s,h\ge0$.
\end{lemma}

\begin{proof}
Write $D_j(s)=\{z:|z-c_j|^2\le r_j^2+s\}$ and
$p(s)=\gamma(K_s)$. For $t>s$, monotonicity gives
\[
 K_t\setminus K_s\subseteq\bigcup_j(D_j(t)\setminus D_j(s)).
\]
Each annulus has Euclidean area $\pi(t-s)$, and the Gaussian density
is at most $1/\pi$. Hence $0\le p(t)-p(s)\le N(t-s)$, where $N$
is the number of discs. Thus $p$ is locally absolutely continuous
without a general-position assumption.

Put $\phi(z)=\max_j(|z-c_j|^2-r_j^2)$. Differences of the defining
quadratics are affine, so their active regions form fixed polygonal
cells. Identical quadratics can be identified. Coarea, or polar
integration in each cell, therefore gives, for almost every $s\ge0$,
\[
 p'(s)=\frac1{2\pi}\sum_{\mathrm{arcs}}
       \int_{\mathrm{arc}}\kappa(z)e^{-|z|^2}\,d\ell(z).
\]
Here the active circle has radius $\sqrt{r_j^2+s}$, so its normal
speed is $1/(2\sqrt{r_j^2+s})=\kappa/2$. Cell edges meet the active
circles in finitely many points and contribute no arc length. If an
intersection is empty, its derivative is zero at every parameter in
the interior of that interval. The first nonempty intersection is
handled by the already proved absolute continuity.

The omitted corner curvature is nonnegative, and
Lemma~\ref{eighth:gd:curvature} consequently gives
\[
 p'(s)\le\frac1{2\pi}\int_0^{2\pi}
       e^{-|x_{K_s}(\theta)|^2}\,d\theta\le1-p(s).
\]
Thus $q=1-p$ satisfies $q'\ge-q$ almost everywhere. Integration
proves $q(s+h)\ge e^{-h}q(s)$. The empty and whole-plane sections
satisfy the conclusion directly.
\end{proof}

\begin{theorem}[Gaussian boundary matrix inequality]
\label{eighth:gd:boundary-matrix}
Let $Y\sim CN(\mu,C)$, where $\mu\in\mathbb C^m$ is arbitrary and $C>0$.
For positive thresholds $a_i$, write
\[
 p(a)=\Prob(|Y_i|^2\le a_i\text{ for every }i),\qquad q(a)=1-p(a).
\]
Then
\begin{equation}
 \diag\bigl(\partial_{a_i}p(a)\bigr)\preceq q(a)C^{-1}.
 \label{eighth:gd:boundary-matrix-ineq}
\end{equation}
For every $u\in\mathbb C^m$ and $h\ge0$, the integrated form is
\begin{equation}
 q\bigl(a+h(|u_i|^2)_i\bigr)
 \ge e^{-h u^*C^{-1}u}q(a).
 \label{eighth:gd:boundary-integrated}
\end{equation}
The constant one is sharp.
\end{theorem}

\begin{proof}
First normalize $u^*C^{-1}u=1$. Then $C-uu^*\succeq0$, and we may write
$Y=ug+W$, where $g$ is standard proper complex Gaussian and $W$ is
independent, with mean $\mu$ and covariance $C-uu^*$. Conditional on
$W=w$, each coordinate with $u_i\ne0$ imposes the disc
\[
 \left|g+\frac{w_i}{u_i}\right|^2
 \le\frac{a_i}{|u_i|^2}+s.
\]
A coordinate with $u_i=0$ imposes a fixed condition; if it fails, the
section is empty, and otherwise it can be discarded. Thus
Lemma~\ref{eighth:gd:disc-inflation} applies to every section. Averaging
proves \eqref{eighth:gd:boundary-integrated} for normalized $u$; rescaling
proves the general case. The positive Gaussian density makes $p$
continuously differentiable at positive thresholds. Differentiation at
$h=0$ gives
\[
 \sum_i|u_i|^2\partial_{a_i}p(a)
 \le q(a)u^*C^{-1}u,
\]
which is \eqref{eighth:gd:boundary-matrix-ineq}. A centered scalar Gaussian
and one disc give equality in the integrated bound.
\end{proof}

\begin{theorem}[Derivative control on completely alternating tests]
\label{eighth:gd:cone-matrix-derivative}
Let $Y\sim CN(\mu,C)$ with arbitrary mean and $C>0$, and put
$X=(|Y_i|^2)_i$. For every $f\in\mathcal C_m$, every
$u\in\C^m$, and every $h\ge0$,
\begin{equation}
 \E f\bigl((X-h(|u_i|^2)_i)_+\bigr)
 \ge e^{-h u^*C^{-1}u}\E f(X),
 \label{eighth:gd:cone-backward-shift}
\end{equation}
where the positive part is coordinatewise. More generally, for
$A\succeq0$ and $a=(A_{ii})_i$,
\begin{equation}
 \E f((X-ha)_+)
 \ge e^{-h\operatorname{tr}(C^{-1}A)}\E f(X).
 \label{eighth:gd:cone-psd-shift}
\end{equation}
If $f$ is continuously differentiable on the open positive orthant
and $\E f(X)<\infty$, then
\begin{equation}
 \boxed{\diag\bigl(\E\partial_i f(X)\bigr)
       \preceq(\E f(X))C^{-1}.}
 \label{eighth:gd:cone-derivative-matrix}
\end{equation}
The constant one is optimal.
\end{theorem}
\begin{proof}
For a closed lower box $[0,b]$, evaluating its complement indicator
at $(X-h(|u_i|^2)_i)_+$ gives the outside probability with squared
thresholds $b_i+h|u_i|^2$. Thus
\eqref{eighth:gd:boundary-integrated} proves
\eqref{eighth:gd:cone-backward-shift} on these generators.
Gaussian coordinate squares have continuous distributions and are
positive almost surely, so threshold limits give open endpoints,
zero thresholds, and inactive coordinates. Constants also satisfy
the inequality. Positive integrals and the defining limits of
$\mathcal C_m$ prove it for the whole cone.

The map $x\mapsto(x-v)_+$ pulls lower boxes back to lower boxes,
so it preserves the cone. Decompose $A=\sum_j u_ju_j^*$, apply
\eqref{eighth:gd:cone-backward-shift} successively to these shifted
tests, and use
$((x-v)_+-w)_+=(x-v-w)_+$ for $v,w\ge0$. This gives
\eqref{eighth:gd:cone-psd-shift}.

Every cone function is increasing. For $v_i=|u_i|^2$, the
nonnegative difference quotients therefore obey
\[
 \E\frac{f(X)-f((X-hv)_+)}h
 \le\frac{1-e^{-h u^*C^{-1}u}}h\E f(X).
\]
Since $X_i>0$ almost surely, their pointwise limit as $h\downarrow0$
is $\sum_i v_i\partial_i f(X)$. Fatou's lemma proves
\[
 \sum_i|u_i|^2\E\partial_i f(X)
 \le u^*C^{-1}u\,\E f(X).
\]
This is \eqref{eighth:gd:cone-derivative-matrix}; it also proves the
required derivative integrability. Centered scalar exponential
tails give equality in the shift comparison. For the derivative
comparison, the smooth test $f(x)=1-e^{-sx}$, $s>0$, gives equality
under a scalar exponential law. Both constants are optimal.
\end{proof}

\begin{theorem}[Universal determinant-count face bound]
\label{eighth:gd:face-matrix}
Let $K$ have the determinant count law for $0\preceq M\prec I$, and let
$n$ have positive integer coordinates. Write
\[
 H=H(n),\qquad
 B_i=H(n-e_i)-H(n)
 =\Prob(K_i=n_i-1,\ K_j<n_j\text{ for }j\ne i).
\]
If $H>0$, then
\begin{equation}
 M^{1/2}\diag\left(\frac{H(n-e_i)}{H(n)}\right)M^{1/2}\preceq I.
 \label{eighth:gd:face-matrix-ineq}
\end{equation}
Equivalently,
\begin{equation}
 M\preceq C_0:=\diag\left(\frac{H(n)}{H(n-e_i)}\right).
 \label{eighth:gd:calibrated-diagonal}
\end{equation}
The unnormalized inequality
$M^{1/2}\diag(H(n-e_i))M^{1/2}\preceq H(n)I$ also covers $H=0$.
\end{theorem}

\begin{proof}
First take $M>0$ and put $C=M(I-M)^{-1}$. Generate the count vector by
$Y\sim CN(0,C)$ and conditionally independent
$K_i\sim\operatorname{Pois}(|Y_i|^2)$. Independently take
$T_i\sim\Gamma(n_i,1)$. Gamma--Poisson duality gives
$H=\E_Tq(T)$ for the function in
Theorem~\ref{eighth:gd:boundary-matrix}. Moreover, Fubini's theorem gives
\begin{align*}
 \E_T\partial_{a_i}p(T)
 =\E_Y\bigg[
 &e^{-|Y_i|^2}\frac{|Y_i|^{2(n_i-1)}}{(n_i-1)!}\\[-2pt]
 &\quad\times\prod_{j\ne i}
   \left(e^{-|Y_j|^2}\sum_{k=0}^{n_j-1}\frac{|Y_j|^{2k}}{k!}\right)
 \bigg]=B_i.
\end{align*}
Averaging \eqref{eighth:gd:boundary-matrix-ineq} therefore yields
\[
 \diag(B_i)\preceq H C^{-1}=H(M^{-1}-I).
\]
Rearrangement and congruence prove
\eqref{eighth:gd:face-matrix-ineq}. Singular $M$ follows by approximation
with positive definite contractions: each lower-box probability is a
finite permanent sum times $\det(I-M)$ and is therefore continuous.
The unnormalized form follows by the same limit. Congruence by the
positive diagonal matrix proves \eqref{eighth:gd:calibrated-diagonal}.
\end{proof}

For $M>0$, every $B_i>0$, so every entry of $C_0$ is strictly below one.
The diagonal geometric completion is consequently admissible with these
ratios. The desired lattice inequality is
\[
 H(n)\ge\prod_i(C_0)_{ii}^{n_i}.
\]
If $C_0-M$ is singular, its determinantal subset cannot select every
coordinate. The event that every coordinate of $K+L$ reaches its
threshold then forces at least one coordinate of $K$ to reach its
threshold, proving the displayed inequality. In general the full subset
has positive probability, and its contribution remains to be controlled.
The face bound also holds for Poisson mixing with a noncentral proper
complex Gaussian intensity, with $M=C(I+C)^{-1}$; its proof uses
Gamma-threshold averaging and does not require a determinant generating
function for that noncentral count law.

\begin{theorem}[Addition of a complex ellipsoid]
\label{eighth:gd:firey-addition}
Let $K\subset\mathbb C^r$ be a compact circled convex body with nonempty
interior, let $Z\sim CN(\mu,C)$ with $C>0$, and write
$q_C(K)=\Prob(Z\notin K)$. For $u\in\mathbb C^r$, put
$D_u=\{\zeta u:|\zeta|\le1\}$. Firey $L_2$ addition, defined by
$h_{K+_2L}^2=h_K^2+h_L^2$, satisfies
\begin{equation}
 q_C(K+_2\sqrt h\,D_u)
   \ge e^{-h u^*C^{-1}u}q_C(K),\qquad h\ge0.
 \label{eighth:gd:firey-disc}
\end{equation}
For every Hermitian $A\succeq0$ and the possibly degenerate complex
ellipsoid $E_A=A^{1/2}B_2$,
\begin{equation}
 q_C(K+_2E_A)\ge e^{-\operatorname{tr}(C^{-1}A)}q_C(K).
 \label{eighth:gd:firey-ellipsoid}
\end{equation}
The constant one is sharp.
\end{theorem}

\begin{proof}
For a circled body, the support function is
$h_K(v)=\sup_{z\in K}|\langle z,v\rangle|$. Approximate $K$ from outside
by intersections of complex supporting cylinders in a dense sequence of
directions $v_j$, beginning with a finite family that bounds the
intersection. Increase their squared thresholds $h_K(v_j)^2$ by
$h|\langle u,v_j\rangle|^2$. Conditioning the source Gaussian along
$u$, as in Theorem~\ref{eighth:gd:boundary-matrix}, proves
\eqref{eighth:gd:firey-disc} for each finite intersection and its
enlargement. This conditioning does not require the vector of linear
forms to have nonsingular covariance. The enlarged intersections
decrease to the body with support function
\[
 \bigl(h_K(v)^2+h|\langle u,v\rangle|^2\bigr)^{1/2},
\]
namely $K+_2\sqrt h\,D_u$. Continuity of Gaussian measure on decreasing
sets proves \eqref{eighth:gd:firey-disc}. If $A=\sum_j u_ju_j^*$, then
$E_A=D_{u_1}+_2\cdots+_2D_{u_s}$; iteration proves
\eqref{eighth:gd:firey-ellipsoid}. Centered scalar discs show sharpness.
\end{proof}

The last theorem gives a lower bound on the outside probability under
$L_2$ addition. The full complex $S$-inequality asks for an upper bound
under dilation, proved in Theorem~\ref{eighth:gd:full-complex-s}; the two statements have different directions and scopes.

\section[A spectral covariance criterion]{A spectral criterion for correlated coordinates}
\label{sec:spectral-covariance}

The sufficient lattice inequality can be proved in every dimension for
geometric sums of binary jumps. The resulting covariance class has an
exact spectral characterization, which also identifies the full reach
of this particular positive-count representation.

\begin{theorem}[A count inequality for geometric sums of binary jumps]
\label{thm:binary-count}
Let $p_S\ge0$ be indexed by the nonempty subsets of $\{1,\ldots,m\}$,
with $0<p:=\sum_Sp_S<1$, and let $K$ have generating function
\begin{equation}
 \E z^K=\frac{1-p}{1-\sum_{S\ne\varnothing}p_S z^S},
 \qquad z^S=\prod_{i\in S}z_i.
 \label{eq:binary-count-pgf}
\end{equation}
Then $H(n)=\Prob\{\text{some }K_i\ge n_i\}$ satisfies
\eqref{eq:lattice-target}. Consequently independent gamma variables
of shapes $K_i+1$, conditional on $K$, and arbitrary positive coordinate
rates have the exponential $S$-comparison for their rectangular
sublevel sets.
\end{theorem}
\begin{proof}
At each independent step, kill a walk with probability $1-p$, or add
$1_S$ with probability $p_S$. Its total count before killing has
\eqref{eq:binary-count-pgf}. Suppose first that every $n_i\ge1$.
The probability of exiting the box before killing obeys
\[
 H(n)=\sum_Sp_SH(n-1_S).
\]
Define fixed probabilities and logarithmic increments
\[
 q_S=p_S\frac{H(n-1_S)}{H(n)},\qquad
 \ell_i=\log\frac{H(n-e_i)}{H(n)}\ge0.
\]
The $q_S$ sum to one; zero $p_S$ are omitted. Lowering all thresholds
in $S$ adds a union of the events added by lowering them individually.
The union bound and the product expansion therefore give
\[
 \frac{H(n-1_S)}{H(n)}
 \le1+\sum_{i\in S}(e^{\ell_i}-1)
 \le\prod_{i\in S}e^{\ell_i}.
\]
Under independent jumps with probabilities $q_S$, stop at the first
box exit. This occurs within $1+\sum_i(n_i-1)$ steps. Since the jumps
are binary, its total counts satisfy $C_i\le n_i$. Its path likelihood
cost is consequently bounded by
\[
 \sum_{\text{jumps }S}\log(q_S/p_S)
 \le\sum_i C_i\ell_i\le\sum_i n_i\ell_i.
\]
Changing probabilities on this finite family of first-exit paths yields
\[
 H(n)=\E_q\exp\left(-\sum_{\text{jumps }S}\log(q_S/p_S)\right)
 \ge\exp\left(-\sum_i n_i\ell_i\right).
\]
This is the logarithmic form of \eqref{eq:lattice-target}.
If some $n_i=0$, then $H(n)=1$ and the inequality is immediate.
Coordinates absent from every jump cause no difficulty: their backward
increments are nonnegative and can be omitted from the path bound.
For any active $S$, repeating that jump gives
$H(n)\ge p_S^{\min_{i\in S}n_i}$, so the logarithmic terms are
integrable under every product Poisson law.
The entropy calculation in Proposition~\ref{prop:lattice} therefore
applies and proves the final assertion after absorbing coordinate
rates into the Poisson means.
\end{proof}

\begin{corollary}[Diagonal plus rank-one Gaussian covariance]
\label{cor:one-factor}
Let $Z$ be a nonzero centered proper complex Gaussian vector with
\[
 \Sigma=D+uu^*,\qquad D\succeq0\ \text{diagonal}.
\]
For arbitrary $c_i>0$, put $R=\max_i|Z_i|/c_i$ and
$Q(s)=\Prob(R^2>s)$. For every $s>0$,
\begin{equation}
 Q(ts)\le Q(s)^t\quad(t\ge1),\qquad
 Q(ts)\ge Q(s)^t\quad(0<t\le1).
 \label{eq:one-factor-S}
\end{equation}
Both comparisons are strict for $t\ne1$ if $\operatorname{rank}\Sigma\ge2$;
rank one gives equality throughout. All moment and convex-order
conclusions of Theorem~\ref{thm:moments} apply to $R$.
\end{corollary}
\begin{proof}
Assume first that $D>0$. Rescale coordinate $i$ by $\sqrt{D_{ii}}$
and put $v=D^{-1/2}u$. The covariance becomes $I+vv^*$ and the
positive squared thresholds become $b_i=c_i^2/D_{ii}$.
In Proposition~\ref{prop:mixture} use $a=1$. Then
\[
 M=I-(I+vv^*)^{-1}=\frac{vv^*}{1+\norm{v}^2},\qquad
 p_i=\frac{|v_i|^2}{1+\norm{v}^2},\qquad
 p_0=\frac1{1+\norm{v}^2}.
\]
The determinant lemma gives the shape-one negative multinomial law
\[
 \E z^K=\frac{p_0}{1-\sum_i p_i z_i},\qquad
 \Prob(K=k)=p_0\frac{|k|!}{\prod_i k_i!}\prod_i p_i^{k_i}.
\]
It is the singleton-jump case of Theorem~\ref{thm:binary-count}.
If all $p_i=0$, the coordinates are independent and the
product-exponential theorem applies directly. Thus
\eqref{eq:one-factor-S} holds when $D>0$.

For $D\succeq0$, write on one probability space
$Z_i=\sqrt{D_{ii}}g_i+u_i g_0$, with independent standard proper
Gaussian scalars, and replace $D$ by $D+\varepsilon I$.
The maxima converge almost surely. Every positive level has zero
boundary probability, because each nonzero coordinate has a continuous
magnitude and a zero coordinate cannot reach a positive level.
Tail probabilities therefore converge at each positive scale, proving
the general comparison.

For strictness, let $r=\operatorname{rank}\Sigma$. On its effective Gaussian source
$\C^r$, the maximum is a norm with bounded unit ball $B$ of positive
volume. Its squared-scale CDF is
\[
 1-Q(s)=\pi^{-r}s^r\int_Be^{-s\norm{z}^2}\,dz
 =A s^r+O(s^{r+1}),\qquad A>0.
\]
Hence the nonnegative differential deficit is real analytic for $s>0$
and equals $(r-1)A s^r+O(s^{r+1})$ near zero. For $r\ge2$ it cannot
vanish on any nonempty interval, so integration between distinct
positive scales is strict. For $r=1$, the maximum is exactly a fixed
multiple of one Gaussian modulus.
\end{proof}

In the rank-one count case there is a positive quantitative refinement.
Let $I=\{i:p_i>0\}$ and suppose every $n_i\ge1$.
At a first exit by singleton jumps, one coordinate reaches its threshold,
while every other active coordinate has count at most $n_i-1$.
The preceding path bound thus gives
\begin{equation}
 \log H(n)+\sum_i n_i\log\frac{H(n-e_i)}{H(n)}
 \ge\sum_{i\in I}\ell_i-\max_{i\in I}\ell_i.
 \label{eq:rank-one-lattice-remainder}
\end{equation}
This is strictly positive if at least two $p_i$ are positive.
Set this right side to zero when a threshold is zero. Substitution into
\eqref{eq:lattice-average} gives the corresponding explicit positive
Poisson-averaged lower bound on the Gaussian differential deficit.

\begin{corollary}[A determinant criterion using binary jumps]
\label{cor:binary-determinant}
Let $\Sigma>0$, put $P=\Sigma^{-1}$, and choose a positive diagonal
matrix $A$ such that
\[
 M=I-A^{-1/2}P A^{-1/2},\qquad
 \det(I-M\diag z)=1-\sum_{S\ne\varnothing}p_S z^S
\]
has $p_S\ge0$ for every nonempty $S$.
Then all rectangular Gaussian comparisons
\eqref{eq:one-factor-S} hold for covariance $\Sigma$.
The matrix $M$ need not be positive semidefinite.

In particular, for $m=3$ it suffices that
\begin{equation}
 \operatorname{Re}(P_{12}P_{23}P_{31})\le0.
 \label{eq:precision-triangle}
\end{equation}
\end{corollary}
\begin{proof}
Positive definiteness of $I-M$ gives
$1-\sum_Sp_S=\det(I-M)>0$. Theorem~\ref{thm:binary-count}
therefore applies to the positive count generating function
$\det(I-M)/\det(I-M\diag z)$; if all weights vanish,
the independent case applies directly. Given these counts, take
independent gamma variables of shapes $K_i+1$ and rates $A_{ii}$.
For $U=\diag(u_i)$ with $u_i\ge0$, their Laplace transform is
\[
 \prod_i\frac{A_{ii}}{A_{ii}+u_i}\,
 \frac{\det(I-M)}
 {\det(I-M\diag(A_{ii}/(A_{ii}+u_i)))}
 =\frac{\det P}{\det(P+U)}
 =\frac1{\det(I+\Sigma U)}.
\]
Thus they are the Gaussian squared magnitudes, and the count theorem
proves the comparison without requiring $M\succeq0$.

For $m=3$, take $A=\diag(P_{11},P_{22},P_{33})$. Then $M$ has zero
diagonal and
\[
 \det(I-M\diag z)
 =1-\sum_{i<j}|M_{ij}|^2z_i z_j
   -2\operatorname{Re}(M_{12}M_{23}M_{31})z_1z_2z_3.
\]
Here $M_{12}M_{23}M_{31}=-P_{12}P_{23}P_{31}/(P_{11}P_{22}P_{33})$,
so \eqref{eq:precision-triangle} makes all displayed jump weights
nonnegative. This proves the stated three-coordinate case.
\end{proof}

\begin{theorem}[A spectral condition on the precision matrix]
\label{thm:precision-spectral}
Let $\Sigma>0$, $P=\Sigma^{-1}$, and $A_0=\diag(P_{11},\ldots,P_{mm})$.
If $A_0^{-1/2}P A_0^{-1/2}$ has at most one eigenvalue below one,
then the full rectangular complex Gaussian comparison
\eqref{eq:one-factor-S} holds for covariance $\Sigma$.
The comparisons are strict at distinct positive scales when $m\ge2$,
and all conclusions of Theorem~\ref{thm:moments} apply.

The spectral hypothesis is equivalent to existence of any positive
diagonal rate matrix $A$ satisfying the binary-denominator condition
in Corollary~\ref{cor:binary-determinant}.
\end{theorem}
\begin{proof}
For a Hermitian matrix $M$, the conditions
\[
 \alpha_S:=(-1)^{|S|+1}\det M_S\ge0
 \quad(\varnothing\ne S\subset\{1,\ldots,m\})
\]
are equivalent to $M_{ii}\ge0$ and $M$ having at most one positive
eigenvalue. For sufficiency, each principal submatrix has at most
one positive eigenvalue by interlacing. If it is nonsingular,
its nonnegative diagonal excludes negative definiteness, so it has
exactly one positive eigenvalue and the required determinant sign.
Singular principal submatrices give zero determinants.
Conversely, the singleton conditions give the nonnegative diagonal,
and the characteristic polynomial is
\[
 \det(tI-M)=t^m-\sum_{k=1}^m
 \left(\sum_{|S|=k}\alpha_S\right)t^{m-k}.
\]
Descartes' rule of signs gives at most one positive root, counted with
multiplicity; all roots are real because $M$ is Hermitian.

Take $M_0=I-A_0^{-1/2}P A_0^{-1/2}$. Its diagonal is zero,
and the stated spectral condition gives at most one positive
eigenvalue. The principal-minor expansion therefore puts its
determinant in the binary form of
Corollary~\ref{cor:binary-determinant}. That corollary proves the
comparison. The analytic strictness argument in
Corollary~\ref{cor:one-factor} applies to every proved Gaussian
comparison, and here the covariance has full rank $m$.

Finally, any rate matrix $A$ satisfying the binary condition has
$M=I-A^{-1/2}P A^{-1/2}$ with nonnegative diagonal, which forces
$A\succeq A_0$. The matrix $M$ is congruent to $A-P$, so $A-P$
has at most one positive eigenvalue. Since
$A_0-P\preceq A-P$, the same holds for $A_0-P$, and hence for
$M_0$. Thus the canonical rate matrix is sufficient whenever any
diagonal rate matrix is, proving the equivalence.
\end{proof}

\section{Real gamma shapes at most one}

\begin{theorem}[Subunit gamma shapes]
\label{eighth:gd:subunit-shape}
Let $0<\beta\le1$, and let $P$ be multiaffine with $P(0)=1$.
Suppose both $P^{-1}$ and $P^{-\beta}$ are Laplace transforms of
probability laws on $[0,\infty)^m$. If $X$ has transform $P^{-\beta}$,
then every $b_i>0$ gives
\begin{equation}
 Q(s)=\Prob(\exists i:X_i>sb_i)
 \quad\Longrightarrow\quad
 Q(ts)\le Q(s)^{t^\beta}\ (t\ge1),\qquad
 Q(ts)\ge Q(s)^{t^\beta}\ (0<t\le1).
 \label{eighth:gd:subunit-tail}
\end{equation}
No density assumption is required. The exponent $\beta$ is optimal
uniformly over this class.
\end{theorem}

\begin{proof}
Write $P(t)=\sum_Sc_St^S$ with $c_\varnothing=1$ and $c_S\ge0$,
as justified in Theorem~\ref{eighth:gd:reciprocal-law}. We first give a
regularization that preserves both hypotheses and the same polynomial.
For a law of shape $\alpha>0$, conditionally on its vector $X$, take
independent variables
\[
 N_i\mid X\sim\operatorname{Pois}(X_i/\varepsilon),\qquad
 Y_i^\varepsilon\mid(X,N_i)
     \sim\operatorname{Gamma}(\alpha+N_i,\text{scale }\varepsilon).
\]
Their transform is $P_\varepsilon^{-\alpha}$, where
\[
 P_\varepsilon(t)=\prod_i(1+\varepsilon t_i)
 P\left(\left(\frac{t_i}{1+\varepsilon t_i}\right)_i\right)
 =\sum_Sc_St^S\prod_{i\notin S}(1+\varepsilon t_i).
\]
Apply this construction separately at shapes one and $\beta$. The full
coefficient of $P_\varepsilon$ is at least $\varepsilon^m$, and both
regularized probability laws exist. Also
\[
 \E(Y_i^\varepsilon-X_i)^2
 =2\varepsilon\E X_i+(\alpha+\alpha^2)\varepsilon^2\longrightarrow0.
\]
The marginals of $X$ are gamma distributions of shape $\alpha$, or are
zero. Thus positive thresholds are continuity points, and it suffices
to prove the comparison after regularization.

The conditional one-coordinate kernel is
\begin{equation}
 k_{\varepsilon,\alpha}(x,y)
 =\varepsilon^{-\alpha}y^{\alpha-1}e^{-(x+y)/\varepsilon}
   \sum_{n\ge0}\frac{(xy/\varepsilon^2)^n}{n!\,\Gamma(n+\alpha)}.
 \label{eighth:gd:gamma-regularization-kernel}
\end{equation}
After removing $y^{\alpha-1}$, the remaining factor is entire in $y$.
On compact complex sets, this factor and all its derivatives are bounded by a
polynomial in $x$ times $e^{-x/(2\varepsilon)+C}$. To obtain this bound,
use the Bessel-series estimate by a polynomial times
$e^{2\sqrt{|y|x}/\varepsilon}$ and then Young's inequality. Averaging
and integrating the product kernels therefore give, at every finite
coordinate face,
\begin{equation}
 g_\varepsilon(a)=\left(\prod_i a_i^{\alpha-1}\right)F_\varepsilon(a),
 \qquad
 p_\varepsilon(a)=\left(\prod_i a_i^\alpha\right)H_\varepsilon(a),
 \label{eighth:gd:gamma-face-form}
\end{equation}
with analytic $F_\varepsilon,H_\varepsilon$.

We also need the limit of the cumulative derivatives along a ray. The
kernel in \eqref{eighth:gd:gamma-regularization-kernel} is bounded
uniformly in $x\ge0$ and $y\ge1$. Its count-zero gamma density is
bounded on $[1,\infty)$; each count-$n$ density for $n\ge1$ is the
convolution of the bounded $\operatorname{Gamma}(\alpha+1,\varepsilon)$
density with $\operatorname{Gamma}(n-1,\varepsilon)$, including the
point mass at zero for $n=1$. For $\theta>0$ small, put
$v=1-\varepsilon\theta>0$ and $\varepsilon'=\varepsilon/v$. Direct
substitution gives
\[
 e^{\theta y}k_{\varepsilon,\alpha}(x,y)
 =v^{-\alpha}e^{\theta x/v}
       k_{\varepsilon',\alpha}(x/v^2,y).
\]
The gamma marginals and H\"older's inequality imply
$\E e^{(\theta/v)\sum_iX_i}<\infty$ when $\theta$ is small enough.
Thus every regularized joint marginal density obeys
\[
 g_{\varepsilon,S}(a_S)\le C e^{-\theta\sum_{i\in S}a_i}
 \quad(a_i\ge1).
\]
Since $0\le\partial_Sp_\varepsilon(a)\le
 g_{\varepsilon,S}(a_S)$ for nonempty $S$, these cumulative derivatives
tend to zero exponentially on every positive ray.

Suppress $\varepsilon$ in the regularized polynomial and CDF, and use
$L=P(\partial)$, $D=\sum_i a_i\partial_i$, $p=p_\beta$, and $q=1-p$.
Put
\[
 r=Lp,\qquad A=\sum_{S\ne\varnothing}c_Sp_S=r-p,
 \qquad B=\sum_{S\ne\varnothing}|S|c_Sp_S,
 \qquad p_S=\partial_Sp\ge0.
\]
The transforms $\widehat p=P^{-\beta}/\prod_i t_i$ and
$\widehat r=P^{1-\beta}/\prod_i t_i$ give
\begin{equation}
 a_i\partial_i r=(\beta-1)\sum_{S\ni i}c_Sp_S,
 \qquad Dr=(\beta-1)B,
 \qquad L(Dp)=\beta B.
 \label{eighth:gd:shape-euler-identities}
\end{equation}
For example, the transform of the first left side is
$-\widehat r-t_i\partial_{t_i}\widehat r$.
Formula~\eqref{eighth:gd:gamma-face-form} ensures $a_i r\to0$ at the
face $a_i=0$, so this integration by parts has no boundary term even
when $r$ itself diverges there. The final identity also follows from
$LD=DL+\sum_S|S|c_S\partial_S$.
The ray-decay bound gives $r(sb)\to1$ as $s\to\infty$. Because
$Dr\le0$, it follows that $r\ge1$.

Let
\[
 R=\sum_Sc_S
 \sum_{\substack{\pi\in\Pi(S)\\|\pi|\ge2}}
 (|\pi|-2)!\,q^{1-|\pi|}\prod_{C\in\pi}p_C\ge0
\]
be the partition sum from Proposition~\ref{eighth:gd:positive-deficit}.
The same chain rule, now with $Lq=1-r$, gives
\[
 L(q\log q)=-A+(1-r)\log q+R.
\]
For $U=Dp+\beta q\log q$, equation
\eqref{eighth:gd:shape-euler-identities} therefore yields
\begin{equation}
 LU=\beta\bigl[(B-A)+(1-r)\log q+R\bigr]\ge0.
 \label{eighth:gd:subunit-source}
\end{equation}
Indeed $B-A\ge0$, $r\ge1$, and $\log q\le0$.

To apply the positive inverse, weak face traces suffice. On each fixed
finite box, \eqref{eighth:gd:gamma-face-form} and the distinct-coordinate
chain rule show that $U$ is continuous, vanishes on every face, and
\[
 |\partial_SU(a)|\le C\prod_{i\in S}a_i^{\beta-1}
                       \prod_{i\notin S}a_i^\beta.
\]
In the nonlinear term, a partition with $k$ blocks has exponents at
least $k\beta-1$ in differentiated coordinates and $k\beta$ in the
others; $q$ is bounded away from zero on this box. All these derivatives
are locally integrable, and every tangential face trace is zero.
Repeated one-dimensional integration and Fubini give
$I_{[m]}\partial_SU=I_{[m]\setminus S}U$, where $I_T$ integrates from
zero in the coordinates of $T$. Hence the zero-boundary convolution
identity of Lemma~\ref{eighth:gd:causal-inverse} applies. Its kernel is
the regularized probability density $g_1$ with transform $P^{-1}$.
We obtain the nonnegative remainder
\[
 U=g_1*\left(\beta[(B-A)+(1-r)\log q+R]\right)\ge0.
\]
Consequently
\[
 \frac d{ds}\frac{-\log Q(s)}{s^\beta}
 =\frac{U(sb)}{s^{\beta+1}Q(s)}\ge0.
\]
Integrate and pass to the regularization limit to prove
\eqref{eighth:gd:subunit-tail}. Finally, a scalar
$\operatorname{Gamma}(\beta,1)$ variable satisfies
$-\log Q(s)\sim s^\beta/\Gamma(1+\beta)$ near zero. Any exponent greater
than $\beta$ would make the normalized log tail diverge there, so it
could not be nondecreasing.
\end{proof}

\begin{remark}
For any positive shape $\beta$, the same identities give, with
$U_\kappa=Dp+\kappa q\log q$,
\[
 LU_\kappa=\beta B-\kappa A+\kappa(1-r)\log q+\kappa R.
\]
When $\beta>1$, the regularized law has $0\le r\le1$, and the desired
exponent-one source is
\[
 LU_1=(\beta-1)B+(B-A)+(1-r)\log q+R.
\]
Its logarithmic term is nonpositive. Whenever the shape-one law also
exists, proving that this source has nonnegative convolution with
that law would extend the exponent-one theorem to the given real shape.
Pointwise nonnegativity is sufficient and remains unproved. The final
question also includes polynomials for which existence is assumed only
at the stated shape.
\end{remark}

\section[Gamma laws of noninteger shape]{Multivariate gamma laws of noninteger shape}

\begin{remark}[The full covariance problem]
\label{que:full}
Theorem~\ref{eighth:gd:full-complex-s} proves the convex formulation
of the complex Gaussian $S$-conjecture posed in \cite{Tkocz11}
and attributed to Pe\l czy\'nski in \cite{NT13}. In particular,
\eqref{eq:correlated-target} and \eqref{eq:mixing-target} hold for every
covariance. The pointwise count inequality~\eqref{eq:lattice-target}
remains open; its sufficiency does not make it a consequence of the
continuous theorem.
\end{remark}

\begin{question}
\label{eighth:gd:gamma-shape-question}
Let $P$ be multiaffine with $P(0)=1$, and suppose $P^{-\beta}$ is
the Laplace transform of a nonzero probability law on $[0,\infty)^m$
for a real $\beta>0$. Does every positive weighted maximum $Y$ satisfy
\[
 Y\le_*\operatorname{Gamma}(\beta,1)?
\]
\end{question}

At $\beta=1$, Theorem~\ref{eighth:gd:reciprocal-law} proves the assertion.
For $\beta\ge1$, the proposed gamma comparison implies IFRA.
Independent aggregation proves that weaker IFRA assertion at positive
integer shapes when the shape-one law exists. The Lorentz theorems
prove the stronger gamma comparison at the stated real shapes without
requiring a shape-one inverse. For a fixed spatial dimension $d$,
the Lorentz interval $(d-1)/2<\beta<d/2$ remains outside the present
proof. A sufficient angular estimate can be stated on the unit ball in $\R^d$.
Let $w$ be the probability density proportional to
$(1-|x|^2)^{\beta-(d+1)/2}$ and let $g$ be its first-coordinate density.
For a polytope intersected with the ball, write $K$ for the intersection
and choose $c$ so that $\int_K w=\int_{-1}^c g$. The desired estimate is
\[
 \int_{\partial K\cap\{|x|<1\}} (1+x\cdot\nu)w(x)\,
         d\mathcal H^{d-1}(x)\ge (1+c)g(c),
\]
where $\nu$ is the outer normal. Indeed, for the moving constraints
$a_i(1+v_i\cdot x)\le y$ with $a_i>0$ and $|v_i|=1$, a face of
offset $c_i=y/a_i-1$ has speed $(1+c_i)/y$. Thus the left side is
$y$ times the derivative of the sublevel mass at regular $y$, and
the right side is the corresponding expression for $1+x_1$ at the
matching quantile. Positive forms with $0<|v_i|<1$ have at least this
face speed. The radial Gamma factor can then be treated as in
Theorem~\ref{ninth:gd:lorentz-interior}.

At positive integer determinant shape $k$, comparison with
$\operatorname{Gamma}(k,1)$ would follow from a
$\chi_{2k}$ comparison for Gaussian operator norms from $\C^k$ into
arbitrary complex Banach spaces. The full complex $S$-theorem gives the
$\chi_2$ comparison in that setting.
Corollary~\ref{ninth:gd:all-two-row-norms} proves the proposed
$\chi_{2k}$ comparison for every right-unitarily invariant seminorm
when the effective row dimension is at most two. Arbitrary row
dimension remains open. Theorems~\ref{tenth:gd:all-row-superharmonicity}
and~\ref{tenth:gd:all-row-variance} establish the exact translated
inverse-power range and the sharp $1/k$ variance coefficient for
that entire class. Corollary~\ref{eleventh:gd:gaussian-stein} also gives
$\tau_{N(G)^2}(s)\le(\E N(G)^2/k)s$ for row rank at most two and
for $k=1$ at arbitrary rank, with exact equality classification.
Theorem~\ref{eleventh:gd:star-stein} makes this kernel inequality a
necessary consequence of the full star-order target. Its arbitrary-row
form for $k>1$, as well as the mean-matched gamma convex comparison,
remains open. The fractional nuclear obstruction concerns
nonconvex Gram-matrix sublevels and does not refute the convex
cone-lower or weighted-maximum target.

\end{document}